\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\U}{\mathcal U}

\title[Isogenies in the Dwork pencil]{Isogenies between the auxiliary surfaces\\ of the Dwork pencil}
\hypersetup{pdftitle={Isogenies between the auxiliary surfaces of the Dwork pencil},pdfauthor={Santiago Pineda Montoya}}
\begin{document}
\begin{abstract}
We study geometric homomorphisms between the abelian surfaces
attached to the Dwork pencil. We give an argument using three
inertia operators at conjugate places for the following assertion.
At every rational parameter other than $0,1,-1$ both surfaces
are simple and nonisogenous, with endomorphism ring the integers
of $\Q(\sqrt5)$. The second surface at $-1$ is an elliptic
square up to isogeny. For independent rational parameters we
give a one-sided radical criterion that applies outside
$O_\epsilon(B^{4/3+\epsilon})$ labels of height at most $B$,
without any height conjecture. We recover a single rational square
class for contact ratios in the presence of a common primitive
contact and sharpen the equal-type radical bound to twice the square
of the maximum height. We deduce a separation law for
lists of growing length. Reduction at two constrains mixed
isogenies by a rational map of degree six. A sieve excludes
them whenever the second label has height at most $10^{23}$,
with no bound on the first. We give explicit height bounds using Lean-checked rational $abc$
inputs and a sharper conditional two-row Witt estimate. We reduce the
latter to polynomial membership and an arithmetic vanishing
statement. A different small-contact test
above the finite search range assumes two spectral estimates.
The reciprocal
isomorphism of the second family is retained.
An explicit Thue--Mahler calculation isolates $25$ rational
parameters from the entire complement without a conjectural
height bound. We also determine generic isogenies over curves
by comparing projective period maps. Over a fixed number field
the truncated Vojta inequality and specialization give finiteness
of exceptional pairs, with a separate effective procedure under
the corresponding effective hypothesis. The new simultaneous
comparison of inertia actions is included for mathematical review.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
\subsection*{The separation question}
The middle cohomology of the threefold
$\sum_{j=0}^4 X_j^5=5t\prod_{j=0}^4 X_j$ leads to two auxiliary curves.
Candelas, de la Ossa and Rodriguez-Villegas
\cite[\S11, especially (11.7)--(11.8)]{CdORV} found both the curves
and their changes of parameter. Their formulas already warn against
expecting two distinct quintics to have disjoint auxiliary factors.
Here the question concerns all geometric homomorphisms between the
associated surfaces, with no prescribed degree or polarization
condition. It is separate from the monodromy of the rank-four
mirror summands.

We work in characteristic zero. For abelian varieties $P,Q$ we
write $\Hom(P,Q)$ for homomorphisms of group varieties and
$\End^0(P)=\End(P)\otimes_{\Z}\Q$. We write $\mu_5$ for the
group of fifth roots of unity and $\Jac$ for the Jacobian.
Put $\U=\mathbb A^1\setminus(\{0\}\cup\mu_5)$ and $E=\Q(\sqrt5)$.
For $t\in\U$ set $s=t^5$. For $v=3,4$ use the smooth projective
model $C_{v,t}$, its involution and the quotient defined by
\begin{align}
 C_{v,t}:\quad y^5&=f_{v,s}(x)=x^2(1-x)^v(1-x/s)^{5-v},\label{eq:curves}\\
 \iota_{v,t}(x,y)&=\left(s/x,\frac{r_{v,t}(x)}{y}\right),
 & r_{v,t}(x)&=-t^{v+2}\frac{(1-x)(1-x/s)}{x},\notag\\
 Z_{v,t}&=C_{v,t}/\langle\iota_{v,t}\rangle,
 &P_{v,t}&=\Jac(Z_{v,t}).\notag
\end{align}
We write $A$ for type $3$ and $B$ for type $4$.
Unless a field is specified, all homomorphisms, endomorphisms
and isogenies are geometric. We use $\sim$ for isogeny. For two
surfaces in these families a nonzero homomorphism exists precisely
when they are isogenous. Indeed, the $E$-action proved in
Section~\ref{sec:inv} forces every nonsimple surface to be isogenous
to a square of an elliptic curve. Otherwise $E$ would embed in the
endomorphism algebra of each of two nonisogenous elliptic factors,
which in characteristic zero is $\Q$ or imaginary quadratic.
The assertion now follows by complete reducibility. A superscript $0$ denotes tensoring with $\Q$.
A list is \emph{separated} if every surface in the list has endomorphism
algebra $E$ and every two distinct positions have zero Hom. The first
condition implies geometric simplicity by complete reducibility.

\subsection{Main results}
The first result treats a single moving parameter. Throughout the
paper, a number field is fixed before asserting finiteness.
\begin{introtheorem}[Specialization on a curve]\label{thm:one}
Let $L$ be a number field, $X/L$ a smooth geometrically connected
curve and $t_1,\ldots,t_r$ nonconstant rational functions on $X$.
Set $F_i=t_i^5$. Partition the $2r$ positions $(v,i)$ according
to the following rules in $\overline L(X)$, keeping the two types separate.
\[
 \begin{array}{c|c}
  \text{type} &\text{condition for }i,j\text{ in the same block}\\ \midrule
  3 & F_j\in\{F_i,F_i/(F_i-1)\}\\
  4 & F_j\in\{F_i,1/F_i\}.
 \end{array}
\]
Write $m_1,\ldots,m_k$ for the block sizes.
These are precisely the geometric isogeny classes at the generic
point. For each $d\ge1$, at all but finitely many closed points $x$ of
degree at most $d$ over $L$, all values are defined and admissible,
the same partition gives the geometric isogeny classes, and
\[
 \End^0\!\left(\prod_{i=1}^r(P_{3,t_i(x)}\times P_{4,t_i(x)})\right)
                   \simeq\prod_{j=1}^k M_{m_j}(E).
\]
At each such point the $2r$ positions are separated if and only
if every block is a singleton.
Singleton blocks occur for a single parameter and for distinct
nonconstant rational affine functions of one variable over $\Q$.
\end{introtheorem}
\noindent\hyperref[proof:one]{Proof in Section~\ref*{sec:curve}.}
The isogeny in the nontrivial type $3$ case has a representative
of degree five. In type $4$ we obtain an isomorphism. The rational
fixed point $-1$ requires separate treatment.

The next assertion uses precisely the height inequality recorded in
Hypothesis~\ref{hyp:V}, from OpenAI \cite[Theorem A]{Vojta}.
We use it here only on the product of two projective lines.
The related work of Alp\"oge, Anonymous and Claude
\cite{AAC}, including the formulations \texttt{vojtaExplicit}
and \texttt{vojtaBothDegrees}, is also relevant. Sutherland
reports verification of the proofs against their Lean statements.
Our input is the specific inequality below in the conventions
of \cite{Vojta}. We do not assume an identification of the
formal height data with those conventions.
\begin{introtheorem}[Two independently chosen parameters]\label{thm:two}
Assume Hypothesis~\ref{hyp:V} over the number field $L$. There is a
finite set $\mathcal F_L\subset\U(L)^2$ such that for
$(t,u)\notin\mathcal F_L$ with $t^5\ne u^5$ and $v,w\in\{3,4\}$,
\[
 \Hom(P_{v,t},P_{w,u})\ne0
       \quad\Longleftrightarrow\quad
              v=w=4\quad\text{and}\quad(tu)^5=1 .
\]
The reverse implication holds everywhere. For $t\in\U(L)$ there
is an isomorphism $P_{4,t}\simeq_L P_{4,1/t}$.
\end{introtheorem}
\noindent\hyperref[proof:two]{Proof in Section~\ref*{sec:height}.}
For rational $t,u$ the two parameter conditions become $t\ne u$ and
$tu=1$. The finite set of further pairs is not computed here.

For the count, let $H(a/b)=\max(|a|,b)$ for coprime integers with
$b>0$. Write $N_B=\#\{t\in\U(\Q):H(t)\le B\}$. Let $e$ be the
number of rational parameters in $\U$ whose own pair of surfaces
fails separation. For each fixed $r\ge1$ denote by $p_r(B)$ the
proportion of ordered $r$-tuples of distinct elements of $\U(\Q)$
of height at most $B$ for which the $2r$ surfaces fail separation.
\begin{introcorollary}[Counting the exceptions]\label{thm:count}
One has $e=1$. For any $\epsilon>0$,
\[
 p_r(B)\ll_{r,\epsilon} B^{-2+\epsilon}.
\]
Under Hypothesis~\ref{hyp:V} over $\Q$, as $B\longrightarrow\infty$,
\[
 p_r(B)=\frac{r+\binom r2}{N_B}+O_r(N_B^{-2}),
                 \qquad N_B\sim \frac{12}{\pi^2}B^2 .
\]
\end{introcorollary}
\noindent\hyperref[proof:count]{Proof in Section~\ref*{sec:count}.}
The coefficient counts bad single labels and reciprocal pairs.
It refers to failure of a sufficient hypothesis on abelian surfaces.
It measures no failure of an integral cycle map.

\begin{introtheorem}[Effective determination]\label{thm:effective}
Assume the effective rational-point case of OpenAI
\cite[Theorem A]{Vojta} over number fields. For each specified
number field $L$ there is a terminating procedure to compute both
of the following sets, where $v,w\in\{3,4\}$ and $t,u\in\U(L)$.
\[
\begin{aligned}
 \mathcal E_1(L)&=\{t:(P_{3,t},P_{4,t})\text{ fails separation}\},\\
 \mathcal E_2(L)&=\{(v,w,t,u): t^5\ne u^5,\ \Hom(P_{v,t},P_{w,u})\ne0,\\
 &\hspace{42mm} (v,w,(tu)^5)\ne(4,4,1)\}.
\end{aligned}
\]
The second set lists exactly the failures of the equivalence in
Theorem~\ref{thm:two}, since the reverse implication always holds.
\end{introtheorem}
\noindent\hyperref[proof:effective]{Proof in Section~\ref*{sec:effective}.}
The assertion gives no practical bound on the search.

\begin{introtheorem}[The reciprocal fixed point]\label{thm:minus}
At $t=-1$, the first surface is geometrically simple. Over
$E=\Q(\sqrt5)$ the second is isomorphic as an unpolarized abelian
variety to a product of two nonisomorphic elliptic curves linked
by a cyclic isogeny of degree five. The geometric rings are
\[
  \End(P_{3,-1})=\mathcal O_E,\qquad
  \End(P_{4,-1})\simeq
     \begin{pmatrix}\Z&\Z\\5\Z&\Z\end{pmatrix}.
\]
Neither surface has a nonzero geometric homomorphism to any
surface of either type at any other admissible rational parameter.
\end{introtheorem}
\noindent\hyperref[proof:minus]{Proof in Section~\ref*{sec:minus}.}
The calculation uses a single reduction and the equality of the
sets of places of potential toric reduction.

\begin{introtheorem}[Descent and a finite classification]\label{thm:box}
For all $t,u\in\U(\Q)$ and $v,w\in\{3,4\}$ one has
\[
 \Hom_{\Q(\mu_5)}(P_{v,t},P_{w,u})=\Hom(P_{v,t},P_{w,u}).
\]
For $\max(H(t),H(u))\le 10000$ with $(v,t)\ne(w,u)$ the relation
$P_{v,t}\sim P_{w,u}$ holds precisely when $v=w=4$ and $tu=1$.
The only nonsimple position in this range is $(4,-1)$.
\end{introtheorem}
\noindent See Propositions~\ref{prop:desc} and~\ref{prop:box}.
The first assertion is uniform. The last two use exact finite
computations with twelve split primes.

Two further conclusions concern rational parameters of unrestricted
height. Throughout, a split prime means a rational prime congruent
to one modulo five. The first result prescribes the support of just
one parameter.

\begin{introtheorem}[A finite set closed under isogenies]\label{thm:closed}
Let $v\in\{3,4\}$, $t=a/b\in\U(\Q)$ in lowest terms.
The following conditions are equivalent.
\begin{enumerate}
\item Every prime other than five dividing
$a^4+a^3b+a^2b^2+ab^3+b^4$ belongs to $\{11,31,41\}$.
\item Every split prime of potential toric reduction of $P_{v,t}$
belongs to $\{11,31,41\}$.
\item The parameter belongs to the set $\mathcal L$ of $25$ rational
numbers in \eqref{eq:L25}, including their reciprocals.
\end{enumerate}
For $t\in\mathcal L$ and arbitrary $u\in\U(\Q)$ at a distinct
position $(w,u)$,
\[
 \Hom(P_{v,t},P_{w,u})\ne0
   \quad\Longleftrightarrow\quad v=w=4,\quad tu=1.
\]
\end{introtheorem}
The proof in Section~\ref{sec:split} uses an explicit
Thue--Mahler bound and a finite lattice calculation.
It does not use a conjectural height estimate.

\begin{introtheorem}[Inertia at the rational parameters]\label{thm:inert}
For every $t\in\U(\Q)\setminus\{-1\}$, the two surfaces are
geometrically simple and nonisogenous, with integral geometric
endomorphism rings $\mathcal O_E$. Suppose in addition that $F\ge1$
and for every $H(a/b)\ge F$ in this family
\[
 \operatorname{rad}\big(ab(a^5-b^5)\big)>H(a/b)^{5(1-\delta)}
 \qquad (0<\delta\le4/35).
\]
Then every exceptional rational pair, meaning distinct isogenous
positions other than reciprocals of type $4$, satisfies
\[
 \max(H(t),H(u))\le\max\{10^{1000},F^2\}.
\]
\end{introtheorem}
The proof is in Proposition~\ref{pp:single}, Theorem~\ref{pp:main}
and Proposition~\ref{pp:j9}. The first assertion is independent
of the radical hypothesis. The key comparison, Lemma~\ref{pp:local},
places the inertia operators in one fibre using geometric paths.
This new local argument is presented for independent review.

The following bounds refine the last assertion without changing
the individual simplicity statement. Write
\[
 R(t)=\prod_{\substack{p\mid a^5-b^5\\p\ne2,5}}p,\qquad
 Q(t)=\operatorname{rad}|ab(a^5-b^5)|,\qquad
 C(t)=\max(|a|^5,b^5,|a^5-b^5|).
\]
The residual representation at two separates the two types of
covers. In particular a mixed isogeny constrains the parameter of
type $4$ even when the other parameter has unbounded height.

\begin{introtheorem}[Residual restrictions and heights]\label{intro:res}
For an exceptional pair put $M=\max(H(t),H(u))$.
If the types agree, $\max(R(t),R(u))\le2M^2$.
If a primitive fifth-root contact is shared at any rational prime away from $2,5$, all common multiplicity ratios $e_p(u)/e_p(t)$ lie in one rational square class, by Proposition~\ref{pp:congruence} and Lemma~\ref{pp:sqclass}.
For a mixed pair, writing $u$ for the label of type $4$, one has
\[
 u=\frac{z(2-z^5)}{1+2z^5},\qquad z\in\Q,\qquad
 \max(R(t),R(u))\le\max(40M^{5/3},4M^{13/6}).
\]
In particular there are $O(B^{1/3})$ possible type $4$ labels of
height at most $B$ in mixed pairs. Moreover
\[
 H(u)\le10^{23}\quad\Longrightarrow\quad
     \Hom(P_{3,t},P_{4,u})=0\quad\text{for every }t\in\U(\Q).
\]
Under the radical hypothesis
of Theorem~\ref{thm:inert} extended to $0<\delta<1/5$,
\[
 M\le\max\{10^{20},100^{1/(1-5\delta)},F^{9/8}\}.
\]
With $T_0(x)=x$, $T_{i+1}(x)=2^{T_i(x)}$, the formally proved
logarithmic radical inequality of Alp\"oge, Anonymous and Claude
\cite{abcQ}, in the form verified in \cite{WittLean}, gives
\[
                         M<T_3(138.5)^{1/5}.
\]
The rational product inequality of \cite{abcQ} also gives
$M<T_3(139)^{1/5}$. The separate
two-row Witt Hypothesis~\ref{sw:hyp} suffices for
$M<T_3(107.684)^{1/5}$.
\end{introtheorem}
The pointwise inequality $C(x)\le 8409Q(x)(\log Q(x))^3$
at just one label $x$ attaining $M$ excludes every exceptional pair once $M\ge 2^{38}$, by the \hyperref[cor:direct30]{direct test in Section~\ref*{sec:height-parity}}. This implication uses no universal height statement.

The proof uses Propositions~\ref{prop:resmixed},
\ref{prop:resbound} and \ref{prop:resmixedheight},
Corollary~\ref{cor:resheight}, Theorem~\ref{thm:onesidemixed} and
Theorem~\ref{thm:calib28}. The two-row hypothesis concerns an
arbitrary restricted set of exponent coordinates. The \hyperref[sw:bridge]{two-input reduction} proves it from
full-system polynomial membership and arithmetic vanishing with the
reduced coordinate count. The scalar computation checks the numerical inequalities.
The closed H16 height bound and the closed Campana bound in the
Lean companion \cite{WittLean} supply separate arithmetic inputs.
Their precise applicability is recorded in Sections~\ref{sec:Witt}
and~\ref{sec:hotta-contacts}. They do not establish the two-row
arithmetic vanishing hypothesis.

\begin{introcorollary}[A fixed set and a growing sample]\label{intro:sample}
The classification in Theorem~\ref{thm:box} holds on the infinite
set
\[
 \mathcal G=\{t\in\U(\Q): H(t)\le10000\ \text{or}\
 \prod_{p\mid\Phi_5(a,b),\ p\ne5}p>2H(t)^3\},
 \qquad\Phi_5(a,b)=\frac{a^5-b^5}{a-b}.
\]
At most $O_\epsilon(B^{4/3+\epsilon})$ labels of height at most $B$
lie outside $\mathcal G$. Without any height conjecture, for
$r/\sqrt{N_B}\to c<\infty$ and distinct labels drawn uniformly,
\[
                     1-p_r(B)\ \longrightarrow\ e^{-c^2/2}.
\]
\end{introcorollary}
See Section~\ref{sec:thinlabels}. The limit concerns simultaneous
separation. It does not assert failure of a cycle conjecture when
the sample contains both members of a reciprocal pair.

\subsection*{Related results}
The significance of auxiliary isogenies for the cycle maps on products
of original quintics is explained in \cite[Theorem~D]{Series03}.
The same surfaces occur in \cite[Theorems~F and I]{Series06}.
For $v=3,4$ our $P_{v,t}$ is the $A_{v,t}$ of that paper,
since both constructions use the quotient in \eqref{eq:curves}
with the same involution. They correspond to $P_{A,t},P_{B,t}$,
respectively, in \cite[Theorem~A]{Series03}. These comparisons
identify the applications of our separation results. Neither
the cycle conjectures nor a period-orbit hypothesis enters
the calculation of the auxiliary isogenies.

\section{Proof strategy and dependencies}
At a given parameter the two embeddings of $E$ give two different
differential equations. An isogeny in a family must respect both
projective period maps, allowing a permutation. The possible pullbacks
are restricted by the two lists of exponent differences. This part
uses the description of cyclic-cover periods in Wright
\cite[Proposition 6.3]{Wright} and the Gauss equation
\cite[\S\S1.13, 15.6 and 15.10]{DLMF}. The specialization theorem of
Orr, Skorobogatov and Zarhin \cite[Theorem A.2]{OSZ}, based on
Cadoret and Tamagawa \cite[Theorem 1.1]{CT}, turns a generic
calculation on a curve into finiteness in bounded degree.

For two independent parameters we first cut the surface of parameters
down to curves. Potential toric rank detects the same set of primes
on both sides of any nonzero homomorphism. The resulting saving comes
from counting a prime only once at a crossing. The analysis of curves
then applies to every component of the exceptional set.
To obtain a stopping rule we separately detect jumps by finite
covers recording Galois orbits of maps on torsion. Their genera
are controlled by monodromy above the five roots of unity.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=47mm,y=16mm,every node/.style={font=\footnotesize}]
\node[outside] (s) at (0,0) {Cyclic covers\\\cite{CdORV,Wright,DLMF}};
\node[outside] (c) at (1,0) {Specialization\\\cite{OSZ,CT}};
\node[assume] (v) at (2,0) {Hypothesis~\ref{hyp:V}\\\cite{Vojta}};
\node[inside] (a) at (0,-1.2) {Period comparison\\Lemma~\ref{lem:gap}, Proposition~\ref{prop:geom}};
\node[inside] (b) at (1,-1.2) {Endomorphisms\\Lemma~\ref{lem:spec}};
\node[inside] (h) at (2,-1.2) {Common contacts\\Lemmas~\ref{lem:tor} and~\ref{lem:height}};
\node[result] (m) at (0,-2.4) {Theorem~\ref{thm:one}\\One parameter};
\node[result] (n) at (1,-2.4) {Theorem~\ref{thm:two}\\Two parameters};
\node[result] (o) at (2,-2.4) {Corollary~\ref{thm:count}\\Asymptotic formula};
\draw[arr] (s)--(a);\draw[arr] (c)--(b);\draw[arr] (v)--(h);
\draw[arr] (a)--(m);\draw[arr] (b)--(m);\draw[arr] (b)--(n);
\draw[arr] (a)--(n);\draw[arr] (h)--(n);\draw[arr] (n)--(o);
\draw[arr] (m.south)--++(0,-0.36)-|(o.south);
\node[outside] (in) at (0,-3.9) {Effective inequality\\\cite{Vojta}};
\node[inside] (geno) at (1,-3.9) {Genus estimate\\Lemma~\ref{lem:gen}};
\node[result] (eff) at (2,-3.9) {Theorem~\ref{thm:effective}\\Determination};
\draw[arr] (geno)--(eff);
\draw[arr] (in.south)--++(0,-0.3)-|(eff.south);
\draw[arr,preaction={draw=white,line width=2.5pt,-}] (n.south east)--++(0.1,-0.62)-|(eff.north);
\node[inside] (tor) at (0,-5.25) {Toric places\\Lemma~\ref{lem:rat}};
\node[inside] (rec) at (1,-5.25) {Reciprocity\\Proposition~\ref{prop:rec}};
\node[result] (fix) at (2,-5.25) {Theorem~\ref{thm:minus}\\Fixed point};
\draw[arr] (rec)--(fix);
\draw[arr] (tor.south)--++(0,-0.3)-|(fix.south);
\node[inside] (fd) at (0,-6.6) {Trace congruence\\Proposition~\ref{prop:desc}};
\node[inside] (test) at (1,-6.6) {Twelve primes\\Proposition~\ref{prop:box}};
\node[result] (fin) at (2,-6.6) {Theorem~\ref{thm:box}\\Descent and height};
\draw[arr] (tor)--(fd);\draw[arr] (fd)--(test);\draw[arr] (test)--(fin);
\draw[arr] (fix)--(fin);
\end{tikzpicture}
\caption{Theorem~\ref{thm:two} also uses the reciprocal map of Proposition~\ref{prop:rec}
and finiteness on the Fermat curve. The weaker bound in
Corollary~\ref{thm:count}, with $e$ left unspecified, uses Theorem~\ref{thm:one}, Lemma~\ref{lem:tor}
and Thue--Mahler alone. Theorem~\ref{thm:one} uses both
Propositions~\ref{prop:rec} and~\ref{prop:five} for sufficiency.
The fixed-point calculation also uses reduction at $31$ and the uniqueness of
the principal polarization on a non-CM elliptic square.}
\figlegend
\end{figure}

For the rational argument it is important to distinguish the two
different uses of inertia. Three increments detect the field of
traces on one surface. Two increments on corresponding planes
recover the indices of contact and the relative multiplicities.
These are the inputs to a separate elimination with polynomials
of bidegrees $(5,7)$ and $(7,5)$. The following diagram records
the extra dependencies. The lattice computation has a separate
starting point and does not require either height hypothesis.
\begin{figure}[H]\centering
\begin{tikzpicture}[x=47mm,y=17mm,every node/.style={font=\footnotesize}]
\node[outside] (t) at (0,0) {Explicit Thue--Mahler\\\cite[Theorem 4]{BG96}};
\node[inside] (c) at (1,0) {Compatible inertia\\Lemma~\ref{pp:local}};
\node[assume] (a) at (2,0) {Radical bound\\Theorem~\ref{thm:inert}};
\node[inside] (q) at (0,-1.2) {Lattice certificate\\Section~\ref{sec:split}};
\node[inside] (r) at (1,-1.2) {Three increments\\Section~\ref{sec:three}};
\node[inside] (s) at (2,-1.2) {Two increments\\Proposition~\ref{pp:congruence}};
\node[result] (l) at (0,-2.4) {Closed list\\Theorem~\ref{thm:closed}};
\node[result] (e) at (1,-2.4) {Exactly one bad label\\Proposition~\ref{pp:single}};
\node[result] (p) at (2,-2.4) {Exceptional pairs\\Proposition~\ref{pp:j9}};
\draw[arr] (t)--(q);\draw[arr] (q)--(l);\draw[arr] (c)--(r);\draw[arr] (r)--(e);
\draw[arr] (c.south east)--(s.north west);\draw[arr] (s)--(p);
\draw[arr] (a.east)--++(.10,0)|-(p.east);
\end{tikzpicture}
\caption{The rational arguments. The last arrow from the comparison
of two increments includes the square-class test of
Lemma~\ref{pp:sqclass}. The first column also uses toric ranks and
the trace test in Section~\ref{sec:box}.}
\figlegend
\end{figure}
\begin{figure}[H]
\centering
\begin{tikzpicture}
\node[inside] (a) at (-4.65,0) {Local comparison\\Lemma~\ref{pp:local}};
\node[inside] (b) at (0,0) {Descent at two\\Proposition~\ref{prop:desc}};
\node[outside] (c) at (4.65,0) {Lean height inputs\\\cite{WittLean,abcQ}};
\node[assume] (i) at (4.65,-3.65) {Two-row input\\Hypothesis~\ref{sw:hyp}};
\node[inside] (d) at (-4.65,-1.8) {One label\\Proposition~\ref{prop:oneend28}};
\node[inside] (e) at (0,-1.8) {Residual restrictions\\Section~\ref{sec:res28}};
\node[result] (f) at (4.65,-1.8) {Height bounds\\Theorem~\ref{thm:calib28}};
\node[outside] (g) at (0,-3.65) {Heights on twists\\and Thue--Mahler};
\node[result] (h) at (-4.65,-3.65) {Growing samples\\Theorem~\ref{thm:dense28}};
\foreach \x/\y in {a/d,a/e,b/e,c/f,e/f,g/h,d/h,i/f} \draw[arr] (\x)--(\y);
\end{tikzpicture}
\caption{Arithmetic and counting consequences of the local comparison.}
\figlegend
\end{figure}

\section{The involutions and the reciprocal isomorphism}\label{sec:inv}
We first check that the curves used to detect the parameter have the
same weight-one factors as their quotients, up to multiplicity. Work
over a characteristic-zero field and allow passage to the algebraic
closure. On the marked projective line with ordered points
$(0,1,s,\infty)$ the four orders of $f_{v,s}$ are
$(2,v,5-v,-7)$. They are all prime to five. The cover is connected
since the function is not a fifth power. Riemann--Hurwitz gives
$2g(C_{v,t})-2=-10+4\cdot4=6$. On the function field,
\[
 f_{v,s}(x)f_{v,s}(s/x)=r_{v,t}(x)^5,\qquad
 r_{v,t}(s/x)=r_{v,t}(x).
\]
Indeed $1-s/x=-s(1-x/s)/x$ and $1-1/x=-(1-x)/x$.
These identities show that $\iota=\iota_{v,t}$ is an involution.
Its only possible fixed points are over $x^2=s$. Each such fibre
is unramified and the involution acts on the five sheets by
$j\mapsto b-j$ modulo five for some $b$, fixing one point.
Thus $6=2(2g(Z_{v,t})-2)+2$ and $g(Z_{v,t})=2$.
These models vary in smooth proper families on $\U$. Indeed the
branch sections are disjoint and the local normalized maps at them
are fifth powers in a relative parameter after extracting a root of
a unit. The involution extends to the normalization, since the base
map permutes the sections. Its fixed locus is relatively \'etale
by the fixed-point description, and in a relative parameter $z$
anti-invariant under the involution the quotient has parameter $z^2$.
Such a parameter is obtained by subtracting the involute and dividing
by two, since the action on the normal line of the fixed locus is $-1$.
In particular the quotient Jacobians give abelian schemes.

Fix a primitive fifth root $\zeta$ and write $d(x,y)=(x,\zeta y)$.
The quotient by $d$ is rational, so $1+d^*+\cdots+(d^*)^4=0$ on
$H^1$ by pullback of the trace. Here and below we use rational
Betti cohomology after a complex embedding. Since $\iota d\iota=d^{-1}$,
\[
 T=d^*+(d^{-1})^*,\quad T^2+T-1=0,\qquad
 U=d^*-(d^{-1})^*,\quad U\iota^*=-\iota^*U .
\]
The relation for $T$ is the preceding norm identity. The eigenvalues
of $U$ are nonzero because $1$ is absent from the spectrum of $d^*$.
Pullback by the quotient identifies $H^1(Z_{v,t})$ with the plus
space of $\iota^*$, with inverse half-trace. For maps of Jacobians write $D=d_*$ and $I=\iota_*$,
and denote the quotient morphism by $q$. The hyperelliptic
involution of the quotient is not involved. We have
\[
 q_*q^*=[2],\qquad q^*q_*=1+I,\qquad ID=D^{-1}I.
\]
Here $q^*$ is pullback of divisor classes and $q_*$ is norm.
Thus the action of $T$ on the quotient is already integral. In
fact with $T_P=q_*Dq^*$ one has
\[
 q^*T_P=(D+D^{-1})q^*,\qquad
 T_P=q_*D^{-1}q^*,\qquad T_P^2+T_P-1=0.
\]
We can cancel $q^*$ on maps of abelian varieties by the first
identity and torsion-freeness of Hom. The two conventions for
the deck action, pullback and pushforward, exchange $D$ and
$D^{-1}$ and give the same sum. We abbreviate $T_P$ to $T$.
Its polynomial is irreducible with discriminant five, so
$\Z[T]=\mathcal O_E$. This action is flat over each connected
base where the deck maps are defined.

The splitting of the Jacobian of the cover can be made integral
away from five, even at two. Over a field containing $\mu_5$ put
\begin{equation}\label{eq:square}
 \begin{aligned}
  \Psi:P_{v,t}^2&\longrightarrow\Jac(C_{v,t}),
         &(a,b)&\longmapsto q^*a+Dq^*b,\\
  \Psi^\dagger\Psi&=\begin{pmatrix}2&T\\ T&2\end{pmatrix},
         &\deg\Psi&=5 .
 \end{aligned}
\end{equation}
Here $\dagger$ denotes the adjoint under the canonical principal
polarizations. Pushforward and pullback are adjoint by the
projection formula, and $D^\dagger=D^{-1}$. This gives the
matrix. Each embedding of $E$ occurs twice on rational first
homology after scalar extension, since this homology is
two-dimensional over $E$. Thus the determinant of the matrix on
first homology is
\[
 N_{E/\Q}(4-T^2)^2=N_{E/\Q}(3+T)^2=25.
\]
The dimensions agree, and a nonzero determinant gives an isogeny
of degree the absolute determinant on integral homology. Since
an isogeny and its dual have equal degree, the assertion follows.
Inverting the matrix uses $(4-T^2)^{-1}=(2-T)/5$.

\begin{prop}[Descent of reciprocity]\label{prop:rec}
For $v=4$, the isomorphism between the covers at $t$ and $1/t$
can be chosen to commute with the quotient involutions. At $t=-1$
there is an elliptic curve $J$ over $\overline\Q$ with
\[
     P_{4,-1}\sim J^2,\qquad \End^0(P_{4,-1})\supseteq M_2(\Q).
\]
\end{prop}
\begin{proof}\label{proof:loc1}\phantomsection\label{idx:st101}
The parameter change on the cover occurs in \cite[(11.8)]{CdORV}.
To check the quotient over the original field put
\[
 h_t(x)=\frac{1-x/s}{1-x},\qquad c_t(x)=\frac{1-s}{t^4(1-x)^3},
 \qquad \Phi_t(x,y)=(h_t(x),c_t(x)y^2).
\]
Writing $h=h_t(x)$ gives $1-h=x(1-s)/(s(1-x))$ and
$1-sh=(1-s)/(1-x)$. Consequently
\[
 f_{4,1/s}(h)=
 \frac{(1-s)^5x^4(1-x/s)^2}{s^4(1-x)^7}
             =c_t(x)^5 f_{4,s}(x)^2 .
\]
The first component is invertible and $y=(y^2)^3/f_{4,s}(x)$
recovers the second. Thus the map is birational, hence an isomorphism
on smooth projective curves. In fact
\[
 h_{1/t}(h_t(x))=\frac{s}{x},\qquad
 c_{1/t}(h_t(x))c_t(x)^2 f_{4,s}(x)
       =-t^6\frac{(1-x)(1-x/s)}x.
\]
This gives $\Phi_{1/t}\Phi_t=\iota_{4,t}$, and interchanging $t$ and
$1/t$ gives the other composite. Associativity now gives
$\Phi_t\iota_{4,t}=\iota_{4,1/t}\Phi_t$, proving descent.

At $t=-1$ the induced map $\sigma$ on the quotient squares to the
identity. Since $\Phi_t d=d^2\Phi_t$, the action on the plus space
conjugates $T$ to $(d^*)^2+(d^*)^{-2}=-1-T$ at this parameter.
Using the inverse conjugation gives the same sum since $2^{-1}=3$
modulo five. Write $R=2T+1$. Then $R^2=5$ and
$\sigma^*R=-R\sigma^*$. Thus $R$ exchanges the two eigenspaces of
$\sigma^*$ isomorphically. Each has dimension two in $H^1$.
The complementary idempotents $(1\pm\sigma^*)/2$ cut out elliptic
subvarieties up to isogeny, and $R$ induces an isogeny between them.
This proves both claims.
\label{idx:en101}\end{proof}

\subsection{The other parameter change}
For type $3$, the involution on the cover depends only on $s$,
since $t^{3+2}=s$. The parameter change of \cite[(11.8)]{CdORV}
exchanges two different involution quotients in this case.
The resulting degree on the abelian surfaces is relevant to
integral comparisons.

\begin{prop}\label{prop:five}
If $s=t^5$ and $s'=u^5=s/(s-1)$, there is an $E$-linear
isogeny of degree five from $P_{3,t}$ to $P_{3,u}$ over the
field of the parameters with $\mu_5$ adjoined. At $s=2$ one has
$\End^0(P_{3,t})=\Q(\zeta)$.
\end{prop}
\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st102}
Write $h(x)=x/(x-1)$. The identity
$f_{3,s'}(h(x))=f_{3,s}(x)/(1-x)^{10}$ gives an isomorphism
\[
              H(x,y)=\big(h(x),y/(1-x)^2\big)
\]
which commutes with the deck generator. Its inverse has the same
formula with the parameters exchanged. Put $\rho=H\iota_{3,t}H^{-1}$
and $\iota'=\iota_{3,u}$. On the target line the two maps are
$z\mapsto s'(z-1)/(z-s')$ and $z\mapsto s'/z$, respectively.
Their product $j=\rho\iota'$ covers $z\mapsto(z-s')/(z-1)$.
It commutes with the deck action. Its square is a deck transformation,
trivial since the formulas over the indeterminate $s$ are rational
over $\Q(s)$ and no nonidentity deck transformation is rational
there. The identity specializes to every admissible parameter,
as the formulas give maps on the open families.

The two roots of $z^2-2z+s'=0$ are distinct and unbranched.
Above either root $j$ commutes with a five-cycle and has order
dividing two, hence fixes all five points. There are ten fixed
points in total. Riemann--Hurwitz gives a rational quotient,
so $j_*=-1$ on the Jacobian by the norm relation. Consequently
$\rho_*=-\iota'_*$ and $H_*q^*$ takes values in the minus space
for $\iota'_*$. With primes on the target maps, define
\[
    \phi=q'_*D'H_*q^*,\qquad
    q'^*\phi=(D'-D'^{-1})H_*q^* .
\]
The second identity follows by applying $1+\iota'_*$.
It proves $E$-linearity and, by taking adjoints,
\[
 2\phi^\dagger\phi
   =q_*H_*^{-1}\big(4-(D'+D'^{-1})^2\big)H_*q^*
   =2(4-T^2).
\]
The same determinant calculation as in \eqref{eq:square} gives
$\deg\phi=5$. In particular these isogenies have inverses over
$\Z[1/5]$ obtained by composing $\phi^\dagger$ with $(2-T)/5$.

At $s=2$ we may take $u=t$. Then $H^2=1$ and
$q^*\phi^2=(D-D^{-1})^2q^*=q^*(T^2-4)$. Thus
$(T+\phi)/2$ satisfies $X^2-TX+1=0$. This polynomial has
negative discriminant in both real embeddings and its roots
are primitive fifth roots of unity by $T^2+T-1=0$.
Hence $\Q(\zeta)$ embeds in the endomorphism algebra.
If the surface were an elliptic square up to isogeny, this
field would embed in $M_2(F)$ for $F=\Q$ or an imaginary
quadratic field. In either case its compositum with the scalar
field $F$ has degree four over $F$, since $E$ is its unique
quadratic subfield. The tensor product is a field and would
act on the two-dimensional $F$-space, an impossibility.
The surface is therefore simple. Its division algebra acts on
four-dimensional rational homology, so has dimension at most
four and coincides with the displayed field.
\label{idx:en102}\end{proof}

\section{Comparing both projective period maps}\label{sec:projective}
The exponent calculation and the necessity argument below also
appear in \cite[Lemma~7.2 and Proposition~7.3]{Series06}. We give
both directions of the classification here. Sufficiency uses the
maps in Section~\ref{sec:inv}, whereas exclusion of additional
generic homomorphisms is a question about two moving Hodge lines.

We need to detect a generic homomorphism even when it is defined
only after a finite change of base and need not respect a chosen
embedding of $E$. The two eigenspaces of $T$ provide exactly two
local period coordinates. We record how both change under pullback.

\begin{lem}[Exponent differences]\label{lem:gap}
In a flat local basis for the $k$th real multiplication plane of
$H^1(P_{v,t})$, $k=1,2$, the holomorphic line has a projective
coordinate $\tau_{v,k}$ given by a ratio of independent solutions
of a Gauss equation in $s=t^5$. The planes are ordered by the
eigenvalues $\zeta^k+\zeta^{-k}$. The absolute exponent differences
are as follows. For the two rows of type $A$ one has
\begin{equation}\label{eq:sch}
 \{\tau_{3,1},s\}-\{\tau_{3,2},s\}=\frac{4}{25s^2(1-s)} ,
\end{equation}
where $\{f,s\}=f'''/f'-\tfrac32(f''/f')^2$.
\[
\begin{array}{cc|ccc|ccc}
 v&k&a&b&c&\delta_0&\delta_1&\delta_\infty\\\midrule
 3&1&3/5&3/5&6/5&1/5&0&0\\
 3&2&1/5&1/5&2/5&3/5&0&0\\
 4&1&4/5&3/5&7/5&2/5&0&1/5\\
 4&2&3/5&1/5&4/5&1/5&0&2/5
\end{array}
\]
\end{lem}
\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st103}
We give the period calculation to fix both the coordinate and the
ordering of the embeddings. Write $\langle u\rangle$ for fractional
part and set
\[
 \alpha_0=\langle 2k/5\rangle,\quad \alpha_1=\langle vk/5\rangle,
 \quad\alpha_s=1-\alpha_1,\quad\alpha_\infty=1-\alpha_0.
\]
For $1\le k\le4$ a differential of deck eigenvalue $\zeta^{-k}$
is, up to a scalar depending on $s$,
\[
         \omega_k=x^{-\alpha_0}(1-x)^{-\alpha_1}
                           (s-x)^{-\alpha_s}\,dx .
\]
This is $dx/y^k$ multiplied by integer powers of the three linear
factors and a scalar. At a finite mark of weight $\alpha$ the order
in a fifth-root parameter is $4-5\alpha\ge0$. At infinity the same
calculation applies since the four weights sum to two. The four
nonzero forms of distinct characters exhaust the genus. Complex
conjugation gives one antiholomorphic line in each nontrivial
character as well. As $\iota^*$ exchanges opposite characters,
$1+\iota^*$ on the $-k$ character identifies that plane with the
$k$th plane on the quotient. Projection back to the character is its
inverse. These maps are flat and respect the holomorphic lines.

For real $0<s<1$, lift the interval from $0$ to $s$ and subtract
its deck translate. Both endpoints are fixed, and the period is
a nonzero constant times the integral on the interval. Setting
$x=sz$ gives, up to a common scalar,
\[
 s^{1-\alpha_0-\alpha_s}\int_0^1
 z^{-\alpha_0}(1-z)^{-\alpha_s}(1-sz)^{-\alpha_1}\,dz.
\]
Euler's integral formula \cite[(15.6.1)]{DLMF} gives the parameters
$a=\alpha_1$, $b=1-\alpha_0$, $c=2-\alpha_0-\alpha_s=a+b$.
In particular $c>b>0$, and the branch on $0<s<1$ satisfies
the argument condition in Euler's formula. The scalar and
common power do not change a projective coordinate.
The integral diverges as $s\uparrow1$ by monotone convergence, since
$\alpha_1+\alpha_s=1$. The indicial equation at $1$ has a double
root zero. The logarithmic coefficient is therefore nonzero by the
regular singular expansion. Continuation around $1$ adds a nonzero
multiple of a bounded local solution and gives an independent period.
The two periods exhaust the two-dimensional space of possible period
functions for this differential. This also follows from the
triangle-map construction of \cite[Proposition 6.3]{Wright}.
The calculations can be made first on the $s$-line of the covers
and then pulled back to the $t$-line of the quotients.

In the notation of \cite[(15.10.1)]{DLMF}, the equation is
$y''+p y'+q y=0$, where
\[
 p=\frac{c-(a+b+1)s}{s(1-s)},\qquad q=-\frac{ab}{s(1-s)} .
\]
Thus $(\delta_0,\delta_1,\delta_\infty)=(|1-c|,0,|a-b|)$,
giving the table. A ratio of independent solutions is locally
univalent away from the singularities, by the Wronskian identity
$W'=-pW$. For the ratio $\tau=y_1/y_2$, logarithmic differentiation
of $\tau'=W/y_2^2$ gives $\tau''/\tau'=-p-2y_2'/y_2$.
Differentiating once and subtracting half the square gives
$\{\tau,s\}=2q-p'-p^2/2$. For the four successive rows its
numerator over $50s^2(s-1)^2$ is respectively
\[
 \begin{array}{ll}
 25s^2-24s+24,&25s^2-16s+16,\\
 24s^2-20s+21,&21s^2-20s+24 .
 \end{array}
\]
Subtracting the first two gives \eqref{eq:sch}.
\label{idx:en103}\end{proof}

\subsection{How a homomorphism constrains ramification}
A single differential equation could allow extra changes of variable.
The second one records a different order at the same point. Their
ratio of orders eliminates the ramification index of the base change.

\begin{prop}[Geometric generic comparison]\label{prop:geom}
Let $X$ be a smooth complex curve, let $t,u$ be nonconstant rational
functions on $X$, and set $F=t^5$, $G=u^5$. Work over an algebraic
closure of the function field. Then $\End^0(P_{v,t})=E$.
One has $\Hom(P_{v,t},P_{w,u})\ne0$ precisely in these cases
\begin{equation}\label{eq:possibilities}
 \begin{array}{c|c}
 (v,w)& \text{identities}\\ \midrule
 (3,3)& G=F\ \text{or}\ G=F/(F-1)\\
 (4,4)& G=F\ \text{or}\ G=1/F .
 \end{array}
\end{equation}
If exactly one parameter is constant in $\U$, there is no nonzero
homomorphism.
\end{prop}
\begin{proof}\label{proof:loc4}\phantomsection\label{idx:st104}
\emph{Step 1. The two flat blocks.}
A geometric generic homomorphism is defined over a finite extension
of the function field. Normalize the base in that extension, take
its smooth projective completion, and restrict to an open set where
the map extends between the abelian schemes. This is possible by
spreading out the morphism and the group law. The induced map on
rational first cohomology is flat and respects the Hodge filtration.
It is faithful on homomorphisms, since a homomorphism of complex
abelian varieties is determined by its map on the period lattice.
We may reverse direction by dualizing with the polarizations. In
particular, in the case of one constant family we can take the source
of the cohomology map to be constant. Its fixed holomorphic subspace
must land in a varying line on each target plane. The intersection
of each such family of lines is zero by Lemma~\ref{lem:gap}.
Complex conjugation then gives zero on the whole source.

For nonconstant parameters, project the flat map into its four blocks
using the two idempotents of $T$ on each side. In rational flat
bases the projector on an eigenvalue $\lambda$ of $T$ is
$(T-\lambda' I)/(\lambda-\lambda')$ for the other eigenvalue
$\lambda'$. The entries belong to $E$. Conjugation of their
coefficients by the nonidentity automorphism of $E$ interchanges
the two projectors on both sides. Since the initial map is rational,
if the $(i,j)$ block is nonzero then so is the $(3-i,3-j)$ block.
This argument conjugates the matrices only, without acting on any
period value.

A nonzero constant block between two planes must have rank two.
For a rank-one block, the varying source line avoids its fixed kernel
on an open set. Its image would be a fixed line there, contradicting
variation of the target line. Thus for one permutation $\pi$ of
$\{1,2\}$ both pairs of projective coordinates are related by
constant fractional linear transformations. This reasoning allows
additional nonzero blocks. We use only the two associated with one
permutation.

\emph{Step 2. Local comparisons.}
For a local parameter $z$ at any point of the completed covering
curve the chain rule \cite[(1.13.21)]{DLMF} gives
\begin{equation}\label{eq:chain}
 \{\tau_{v,k}\circ F,z\}
  =\{\tau_{v,k},F\}(F')^2+\{F,z\}
  =\{\tau_{w,\pi(k)}\circ G,z\}.
\end{equation}
The second equality follows because a fractional linear map has
zero Schwarzian. The expressions are meromorphic, so equality on
the smooth open set extends over the omitted points. At infinity
one can use the inverse coordinate by the same chain rule.

At an ordinary value set $\delta=1$. At every value the coefficient
of the inverse square in the Schwarzian is $(1-\delta^2)/2$ by
Lemma~\ref{lem:gap}. If the local degree of $F$ is $m$, a coordinate
on the target pulls back as $az^m(1+O(z))$, $a\ne0$. Its Schwarzian
has leading coefficient $(1-m^2)/2$ at $z^{-2}$. The other term in
\eqref{eq:chain} adds $m^2(1-\delta^2)/2$. Accordingly at each point
of the covering curve, with $n$ the local degree of $G$, one has
\[
 m(\delta_{v,1}(F),\delta_{v,2}(F))
   =n(\delta_{w,\pi(1)}(G),\delta_{w,\pi(2)}(G)).
\]
Taking nonnegative square roots is justified because the exponent
differences are absolute values. Multiplying the two coordinates
by five, the complete list is
\[
 \begin{array}{c|cccc}
     &0&1&\infty&\text{ordinary}\\ \midrule
   A &(1,3)&(0,0)&(0,0)&(5,5)\\
   B &(2,1)&(0,0)&(1,2)&(5,5).
 \end{array}
\]
No positive multiple of $(1,3)$ can equal a positive multiple of
a type $B$ pair in either order. Every nonconstant map from the completed curve
assumes zero, so a mixed comparison is impossible.

For an endomorphism of a single generic surface $F=G$.
Above zero even one off-diagonal block is impossible. Each
diagonal block preserves a nonconstant family of lines, so it is
scalar, as a nonscalar matrix has at most two eigenlines.
For a dimension count take any finite independent collection of
rational endomorphisms on one common cover. Evaluation on a smooth
fibre is injective on their rational span by flatness and faithfulness.
Rational matrices independent over $\Q$ remain independent over
$\C$, and the space of pairs of scalar blocks has complex dimension
two. The existing action of $E$ therefore accounts for every
endomorphism.

\emph{Step 3. Type $B$.}
If $\pi$ is the identity, the zero and pole divisors of $F$ and $G$
agree, including multiplicity, by the two distinct ordered ratios.
If $\pi$ is the transposition, the divisors are interchanged.
Thus $G=cF$ or $G=c/F$ for a constant $c\ne0$. The preimages of
$1$ coincide because only $1$ has both differences zero. Evaluating
there gives $c=1$.

\emph{Step 4. Type $A$.}
At zero the order forces $\pi$ to be the identity. The inverse
images of the set $\{1,\infty\}$ agree, but the table alone does
not distinguish the two values. Subtract the two equations
\eqref{eq:chain}. The terms $\{F,z\}$ and $\{G,z\}$ cancel on their
respective sides, and \eqref{eq:sch} yields
\[
        \frac{(dF)^2}{F^2(1-F)}
          =\frac{(dG)^2}{G^2(1-G)}.
\]
Adjoin both square roots on a further connected finite cover and put
\[
 W_F=\frac{1+\sqrt{1-F}}{1-\sqrt{1-F}},\qquad
 F=\frac{4W_F}{(1+W_F)^2},\qquad
 \frac{dW_F}{W_F}=-\frac{dF}{F\sqrt{1-F}} .
\]
Define $W_G$ in the same way. Equality of squares of the logarithmic
differentials implies equality up to a single sign in the function
field. Hence $W_G=cW_F$ or $W_G=c/W_F$ with $c\in\C^\times$.
The preimages of $\{1,-1\}$ under $W_F,W_G$ coincide since those
values lie over $\{1,\infty\}$ in the displayed rational formula.
At a point with $W_F=1$ this forces $c=\pm1$. Replacing $W_F$
by its inverse fixes $F$, and replacing it by $-W_F$ gives
$F/(F-1)$. The identities descend since $F,G$ were functions
on the original curve and pullback of its function field is
injective. This proves necessity in \eqref{eq:possibilities}.

\emph{Step 5. Converse.} For $u=\eta t$ with $\eta^5=1$,
the cover equations agree and $r_{v,u}=\eta^{v+2}r_{v,t}$.
Multiplication of $y$ by $\eta^{3(v+2)}$ carries the source
involution to the target involution, since $2\cdot3\equiv1\pmod5$.
This deals with equal fifth powers. The remaining identifications
are Proposition~\ref{prop:rec} followed if necessary by this
rescaling, and Proposition~\ref{prop:five}.
\label{idx:en104}\end{proof}

\section{Specialization on curves}\label{sec:curve}
A homomorphism at an individual point need not extend to a family.
The arithmetic result used here controls precisely this issue at
points of bounded degree.

\begin{lem}[Specialization of blocks]\label{lem:spec}
Let $\mathcal A_1,\ldots,\mathcal A_m$ be abelian schemes over a
smooth geometrically connected curve over a number field $L$.
For each $d$ the geometric rational endomorphism algebra of their
product agrees by specialization with that of its geometric generic
fibre at all but finitely many closed points of degree at most $d$.
In particular every zero generic Hom block stays zero there.
\end{lem}
\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st105}
Apply \cite[Theorem A.2]{OSZ} to the single abelian scheme
$\mathcal A=\prod_i\mathcal A_i$. The theorem is for geometric
endomorphism rings and closed points of bounded degree. It applies
since $L$ is finitely generated over $\Q$ and the base is a curve.
Tensor the specialization with $\Q$. For the factor projectors $e_i$
the block $e_j\End^0(\mathcal A)e_i$ on any fibre equals
$\Hom^0(\mathcal A_i,\mathcal A_j)$ on that fibre. Specialization
respects these projectors because the projections and inclusions
are defined on the base. Finally a homomorphism killed by a
positive integer has finite image and connected source, hence is
zero. This passes from rational Hom to Hom.
\label{idx:en105}\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]\label{proof:loc6}\phantomsection\label{idx:st106}\phantomsection\label{proof:one}
Delete poles, zeros and fifth roots of unity in the arguments.
This removes finitely many points. The product of the $2r$ quotient
Jacobians is an abelian scheme on the remaining open curve.
After embedding the ground field in $\C$, Proposition~\ref{prop:geom}
excludes all geometric generic maps between different blocks, and
bounds the endomorphism algebra of each individual entry by $E$.
Base extension is faithful on maps. In the other direction, the
$E$-action and all isogenies in Step 5 of that proof are defined
over the geometric generic field. Each of the two parameter changes
is an involution, so the blocks define equivalence relations. Inside
a block use the isogenies to a representative and their inverses
up to isogeny to identify the endomorphism algebra with a matrix
algebra over $E$. Now apply Lemma~\ref{lem:spec} to the product.
It gives the same algebra and the same vanishing of blocks on
specialization outside a finite set. At all these points each
individual endomorphism ring equals $\mathcal O_E$, since it
contains $\Z[T]$ and consists of algebraic integers by its action
on integral homology. A proper nonzero abelian subvariety would
give a nontrivial rational idempotent by complete reducibility.
This proves the simplicity assertion.

Distinct nonconstant rational affine functions cannot agree up to
a fifth root of unity since the only rational such root is $1$.
Their product is nonconstant, and $F_i/(F_i-1)$ has a finite pole
where a polynomial $F_j$ has none. This verifies all the hypotheses
in the affine case.
\label{idx:en106}\end{proof}

\section{Two independent parameters}\label{sec:height}
The specialization theorem just used concerns a curve. To apply it
to two freely chosen parameters we first construct a proper closed
subset of their product containing all pairs with a common factor.
This is the only step involving a new height inequality.

\subsection{Detecting the same primes}
On $\PP^1$ define reduced divisors and degrees
\[
 D_3=\mu_5+\{\infty\},\qquad D_4=\mu_5,\qquad
 d_3=6,\quad d_4=5.
\]
For a finite place $\mathfrak p\nmid5$ of $L$ use reduction of
projective coordinates. Write $T_v(t)$ for the set of such places
where the reduction of $t$ belongs to $D_v$.

\begin{lem}[Toric rank test]\label{lem:tor}
For $t\in\U(L)$, the toric rank of $P_{v,t}$ after semistable
extension at $\mathfrak p\nmid5$ equals
$2\mathbf 1_{\mathfrak p\in T_v(t)}$. Consequently
\[
 \Hom(P_{v,t},P_{w,u})\ne0\ \Longrightarrow\ T_v(t)=T_w(u).
\]
\end{lem}
\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st107}
Compute on the degree-five cover using \eqref{eq:square}. This avoids
taking an involution quotient in residue characteristic two.
The reduction of $s=t^5$ can meet only one of $0,1,\infty$.
If it meets none of them, the tame normalization has smooth reduction after
adjoining the required constants. At a collision the stable marked
line has two components meeting in one node with two marks on each.
For collision at zero the two coordinates are $x$ and $x/s$.
Translation by one or inversion reduces the other cases to this
description. Use the tame normalization of Bouw and Wewers
\cite[Theorem 3.4, Remark 3.5 and Proposition 4.5]{BW}.
The branch points are split, the degree is prime to the residue
characteristic and we may adjoin $\mu_5$ and make a further ramified
extension of degree divisible by five. The component valuations can
then be removed by fifth powers.

Each component cover is connected because at a marked point its order
is prime to five. Modulo five the order at the node is the sum of the
orders of the colliding marks on the opposite side. To see the
normalization locally use $ab=\pi^m$, with $\pi$ a uniformizer and
$5\mid m$ after extension. Up to constants the colliding factors are
$a$ and $a-\pi^m=a(1-b)$ in this chart. Units admit fifth roots
in the strict henselization. The equation is therefore
$Y^5=a^j$ up to fifth powers, with $j$ the indicated sum up to sign.
For $5\mid j$ the normalization has five branches over the node,
one copy of the chart on each. Otherwise a fifth root $A$ of $a$
is generated by $Y$ and $a$ by B\'ezout. Put $B=\pi^{m/5}/A$.
The finite chart $AB=\pi^{m/5}$ with $A^5=a$, $B^5=b$ is normal
by the hypersurface criterion, since its possible singularity has
codimension two. It gives one node above the original node.
Resolving thickness subdivides edges without changing the first
Betti number.

The toric rank of the semistable Jacobian is this Betti number
\cite[Chapter 9]{BLR}. Indeed gluing degree-zero line bundles
contributes one multiplicative parameter per edge modulo vertex
scalings and the common scalar acts trivially. With two vertices
and $b$ edges the rank is $b-1$. The branch orders
$(2,v,5-v,3)$ give
\[
\begin{array}{c|ccc}
 \text{limit of }s&j\pmod5&\rk_{\rm tor}P_{3,t}&\rk_{\rm tor}P_{4,t}\\\midrule
 0&7-v&0&0\\
 1&5&2&2\\
 \infty&8-v&2&0
\end{array}
\]
by dividing the rank for $C_{v,t}$ by two. As a check, on each
component the cover has $r=2$ or $3$ branch points, according as
the node splits or ramifies. The formula $2g-2=-10+4r$ gives
genera zero or two. The component genera together with the
graph rank thus recover genus four in either case.
Here we use additivity
and invariance under isogeny of the potential toric rank. The latter
follows by extending an isogeny and its inverse up to multiplication
to the N\'eron models over a common semistable field and passing to
rational cocharacters of the tori. A nonzero homomorphism would
give a positive-dimensional common factor up to isogeny, namely
its image. Such a factor cannot simultaneously have rank zero and
rank equal to its dimension. This proves the implication.
\label{idx:en107}\end{proof}

\subsection{A height inequality with three boundary choices}
Take $Y=\PP^1_L\times\PP^1_L$ and let $\mathrm{pr}_1,\mathrm{pr}_2$
be its projections. Put $D_{vw}=\mathrm{pr}_1^*D_v+\mathrm{pr}_2^*D_w$.
For $z=(t,u)$ away from the boundary define
\[
 N_{vw}(z)=\frac{1}{[L:\Q]}
       \sum_{\mathfrak p\in T_v(t)\cup T_w(u)}\log \#\kappa(\mathfrak p).
\]
Here $h$ is the absolute logarithmic height on the projective line.
\begin{hyp}[Rational-point truncated inequality]\label{hyp:V}
For $(v,w)=(3,3),(3,4),(4,4)$ there are a proper closed subset
$Z_{vw}\subset Y$ and a constant $C_{vw}$ such that every
$(t,u)\in\U(L)^2\setminus Z_{vw}$ satisfies
\begin{equation}\label{eq:vojta}
 (d_v-2)h(t)+(d_w-2)h(u)
 \le N_{vw}(t,u)+\tfrac14\big(h(t)+h(u)\big)+C_{vw}.
\end{equation}
\end{hyp}
OpenAI \cite[Theorem A and \S1.1]{Vojta} gives precisely this
instance with degree bound one, $\epsilon=1/4$, $A=\mathcal O(1,1)$,
and the archimedean places and those over five excluded. Indeed $Y$
is smooth, proper and geometrically integral, $A$ is ample, the
boundary consists geometrically of distinct horizontal and vertical
fibres with transverse crossings, and
$K_Y+D_{vw}$ has bidegree $(d_v-2,d_w-2)$. Use the projective
coordinate model away from five. A finite enlargement of the set
of excluded places changes the estimate by a bounded constant.
The logarithmic root discriminant is constant for $L$-rational
points. Importantly the truncated sum counts each place once
even when the point specializes to a crossing. The proof below
uses this stated theorem as input, without relying on its effectivity.

\begin{lem}[Reduction to curves]\label{lem:height}
Under Hypothesis~\ref{hyp:V} all pairs in $\U(L)^2$ with
$T_v(t)=T_w(u)$ lie in a proper closed subset of $Y$.
\end{lem}
\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st108}
In projective coordinates $[a:b]$ the homogeneous forms for $D_v$
are $b(a^5-b^5)$ and $a^5-b^5$ respectively. Denote them by $B_v$.
For a finite place, put
\[
 n_{\mathfrak p}=\operatorname{ord}_{\mathfrak p}B_v(a,b)
       -d_v\min(\operatorname{ord}_{\mathfrak p}a,
                \operatorname{ord}_{\mathfrak p}b).
\]
It is nonnegative and is at least one at a contact. By the product
formula,
\[
 \frac{\sum_{\mathfrak p} n_{\mathfrak p}\log\#\kappa(\mathfrak p)}
      {[L:\Q]}
 =d_v h(t)+\frac1{[L:\Q]}\sum_{\sigma:L\hookrightarrow\C}
   \log\frac{|B_v(\sigma a,\sigma b)|}
              {\max(|\sigma a|,|\sigma b|)^{d_v}}
 \le d_v h(t)+\log 2.
\]
When the two contact sets agree, their union is either one of them.
Thus
\[
 N_{vw}(t,u)\le\min(d_v h(t),d_w h(u))+\log 2
       \le \tfrac12(d_v h(t)+d_w h(u))+\log 2.
\]
Substituting into \eqref{eq:vojta} gives
\[
 \left(\tfrac{d_v}2-\tfrac94\right)h(t)
 +\left(\tfrac{d_w}2-\tfrac94\right)h(u)
 \le C_{vw}+\log 2 .
\]
Both coefficients are at least $1/4$. Northcott finiteness gives
only finitely many pairs off $Z_{vw}$. Add them to $Z_{vw}$ and
interchange the two factors for the fourth ordered case.
\label{idx:en108}\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]\label{proof:loc9}\phantomsection\label{idx:st109}\phantomsection\label{proof:two}
Fix the ordered pair of types. By Lemmas~\ref{lem:tor} and
\ref{lem:height}, the pairs of interest lie on a finite union
of points and curves. Discard components contained in the excluded
boundary of the parameter space. Pass to a number field splitting
the remaining geometric components. Normalizing each curve and
discarding its finitely many singular points in the image loses
only finitely many pairs. Every remaining $L$-point on the smooth
part lifts to a rational point over this fixed larger field.

Apply Lemma~\ref{lem:spec} with $d=1$ to the product of the two
abelian schemes on each normalized open curve. Outside finitely
many points, a nonzero specialized Hom forces a nonzero geometric
generic Hom. If one coordinate is constant, Proposition~\ref{prop:geom}
rules this out. If both vary, that proposition gives
\eqref{eq:possibilities}. The equality of fifth powers is excluded
by assumption. In the second type $A$ case the identity
$u^5=t^5/(t^5-1)$ gives
\[
                       (t/u)^5+1=t^5.
\]
The assignment $(t,u)\mapsto[t/u:1:t]$ is injective on this open
set. The smooth plane Fermat quintic has genus six by adjunction,
so it has only finitely many $L$-points by Faltings
\cite{Faltings}. This leaves only the reciprocal case of type $B$
outside finitely many pairs.

Conversely, when $(tu)^5=1$ put $\eta=tu\in\mu_5(L)$. In addition
to Proposition~\ref{prop:rec}, one uses the isomorphism between
parameters $a$ and $\eta a$ for type $4$. Their cover equations
agree and $r_{4,\eta a}=\eta r_{4,a}$. Multiplication of $y$ by
$\eta^3$ intertwines the involutions, since $(\eta^3)^2=\eta$.
It descends over $L$ and establishes the converse with $a=1/t$.
The union of the finitely many exceptions for the four ordered
types is the required finite set.
\label{idx:en109}\end{proof}

\section{Rational endomorphisms and the fixed point}\label{sec:minus}

For a rational parameter the condition on the endomorphism
algebra in the definition of separation reduces to simplicity.
The argument also isolates the two surfaces at the reciprocal
fixed point from the entire rest of the rational family.

\begin{lem}\label{lem:rat}
For every admissible rational $t$ both surfaces have a place of
potential totally toric reduction away from five. Their individual
geometric endomorphism algebras are $E$ in the simple case and
$M_2(\Q)$ otherwise. For $t\ne-1$ neither surface has a common
simple factor with either surface at $-1$.
\end{lem}
\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st110}
Write $t=a/b$ in lowest terms with $b>0$ and set $m=H(t)$.
For $m\ge2$ the cyclotomic factor satisfies
\[
 \Phi_5(a,b)=\frac{a^5-b^5}{a-b}
       =a^4+a^3b+a^2b^2+ab^3+b^4\ge\tfrac12m^4>5.
\]
For $a>0$ all terms in the sum are positive and one is $m^4$.
For $a<0$ use $(|a|^5+b^5)/(|a|+b)$. The sum is odd in
each possible parity pattern of the coprime pair. If five
divides it then $a\equiv b\not\equiv0\pmod5$ by
$\Phi_5(a,b)\equiv(a-b)^4\pmod5$, and expansion in $a-b$ gives
$\Phi_5(a,b)\equiv5b^4\pmod{25}$. Thus a prime other than two
and five divides $\Phi_5(a,b)$ and does not divide $b$. It belongs
to both contact sets of $t$. For $m=1$ the only parameter is
$-1$ and both contact sets are $\{2\}$. The claims about
places and disjointness follow from Lemma~\ref{lem:tor} and
complete reducibility.

Extend the field to realize all endomorphisms and the semistable
model at one of these places. A simple surface has a division
algebra of rational endomorphisms. Its action on the rational
cocharacter space of the torus is unital, hence injective and
makes this two-dimensional space a module over the division
algebra. Its dimension over $\Q$ is therefore divisible by the
dimension of that algebra. The existing action of $E$ gives
equality. In the nonsimple case the surface is isogenous to an
elliptic square. Each elliptic factor has potential toric rank
one by additivity, and the same division algebra argument in
dimension one excludes complex multiplication.
\label{idx:en110}\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minus}]\label{proof:loc11}\phantomsection\label{idx:st111}\phantomsection\label{proof:minus}
\emph{Step 1. The first surface at $-1$.}
We show simplicity by one good reduction. At $p=31$ the four
marks $0,1,-1,\infty$ are distinct, the degree-five cover is
tame and the involution has order prime to $p$.
The local descriptions in Section~\ref{sec:inv} apply in this
residue characteristic, giving smooth reductions. Since
$31\equiv1\pmod5$, the splitting \eqref{eq:square} is defined
over $\F_{31}$ on the special fibre.

Here are the point counts including the four ramification points.
In $\F_{31^2}=\F_{31}[w]/(w^2-3)$ put $f(x)=x^2(1-x)^3(1+x)^2$.
Indeed $3^{15}\equiv-1\pmod{31}$. At each remaining $x$ the
number of points over $x$ in $\F_q$ is five if
$f(x)^{(q-1)/5}=1$, and zero otherwise. In $\F_{31}$ the six
successful values are $2,3,7,10,15,22$. In $\F_{31^2}$ the
numbers of $a\in\F_{31}$ satisfying $f(a+bw)^{192}=1$ for
$b=0,1,\ldots,15$ are respectively
\[
     6,8,5,13,7,3,7,7,9,10,6,8,5,4,6,7 .
\]
For a direct evaluation represent each element by a pair, use
$(a,b)(c,d)=(ac+3bd,ad+bc)$ modulo $31$, square six
times, then cube. The negative values of $b$ give the same counts
by conjugation. Thus
\[
 \#C_{3,-1}(\F_{31})=4+5\cdot6=34,\qquad
 \#C_{3,-1}(\F_{31^2})=4+5\cdot216=1084.
\]
The curve trace formula, with numerator given by its Jacobian
\cite[Zeta functions and $L$-functions]{Suth},
gives Frobenius power sums $(31+1-34)/2=-1$ and
$(31^2+1-1084)/2=-61$ on the surface. The second elementary
symmetric function is $(1+61)/2=31$. Duality supplies the other
coefficients, giving the polynomial
\[
 X^4+X^3+31X^2+31X+961
       =\prod_{i=1}^2(X^2-c_i X+31),\qquad c_i^2+c_i-31=0 .
\]

No two of the four Frobenius eigenvalues coincide after any
positive power. Indeed write the pairs as $\alpha,31/\alpha$
and $\beta,31/\beta$. Within one pair the ratio plus its
inverse is $c_i^2/31-2=-1-c_i/31$, of nonintegral trace
$-2+1/31$ from $\Q(\sqrt5)$. Across pairs the two possible
sums are
\[
  \frac{\alpha}{\beta}+\frac{\beta}{\alpha},
  \qquad \frac{\alpha\beta}{31}+\frac{31}{\alpha\beta}.
\]
Their sum is $c_1c_2/31=-1$ and their product is
$(c_1^2+c_2^2)/31-4=-61/31$. Their quadratic has discriminant
$275/31$, a nonsquare, so neither is an algebraic integer.
A root of unity plus its inverse is always an algebraic integer.
If the original surface were geometrically an elliptic square
up to isogeny, that isogeny would be defined over a finite
extension. On a Tate module away from $31$ a positive power of
a Frobenius lift would then act on two equal summands. Good
reduction identifies its eigenvalues, up to the choice of
Frobenius convention, with the corresponding powers just
excluded. Lemma~\ref{lem:rat} now gives the algebra $E$ and
$\Z[T]=\mathcal O_E$ gives the integral ring.

\emph{Step 2. The integral order of the second surface.}
Put $P=P_{4,-1}$ and write $S=\sigma^*$ for the rational
involution of Proposition~\ref{prop:rec}. By Lemma~\ref{lem:rat}
the geometric algebra is $M_2(\Q)$. The relations
$S^2=1$, $ST=(-1-T)S$ identify the order $\Z[T,S]$ with
the order generated on $\mathcal O_E$ by multiplication by
$T$ and conjugation. Indeed $1,S$ are independent over $E$
since $S$ does not commute with $T$. On the basis $1,T$ the
generators act by
\[
   T\longleftrightarrow\begin{pmatrix}0&1\\1&-1\end{pmatrix},
   \qquad
   S\longleftrightarrow\begin{pmatrix}1&-1\\0&-1\end{pmatrix}.
\]
The determinant of the four flattened matrices $1,T,S,TS$ has
absolute value five. The order preserves the line generated by
$1+2T$ modulo five, since $(1+2T)^2=5$ and conjugation negates
this element. The full subring preserving that line also has
index five in $M_2(\Z)$, so the two orders agree. In the integral
basis $1+2T,T$ the lower left entry is divisible by five.

To exclude a larger order, put $\mathcal R=\End(P)$ in this
rational matrix representation. The lattice
$\Lambda=\mathcal R\Z^2$ has rank two, since the ring is a
finitely generated abelian group, and is stable under
$\mathcal R$. The index of $\Z[T,S]$ in $\End_\Z(\Lambda)$
is five. Indeed the latter is conjugate to $M_2(\Z)$ and
conjugation on $M_2(\Q)$ has determinant one. If the order
were larger it would therefore be a full matrix ring. Its
matrix units would split $P$ as an actual square of a non-CM
elliptic curve. By Lange \cite[Corollary 4.2]{Lange} such a
square admits only the product principal polarization up to
isomorphism. Its theta divisor is reducible, whereas the
canonical theta divisor on a genus-two Jacobian is a translate
of the Abel image of the curve, hence irreducible. This
contradiction proves the order claim.

\emph{Step 3. Fields of definition.}
The matrix order just obtained contains $e_{11},e_{22}$,
$e_{12},5e_{21}$, where $e_{ij}$ are the matrix units.
All belong to $\Z[T,S]$ and are defined over $E$, since $T$
is fixed by inversion of $\zeta$ and $S$ is rational. The
complementary idempotents give an actual product
of elliptic curves by addition, with inverse given by the two
projectors. The two off-diagonal maps between the curves have composites
equal to multiplication by five. Neither can be an isomorphism,
by the exclusion of a square above. Their degrees multiply to
$25$, so both degrees are five. This proves the asserted
decomposition. The final disjointness was proved in
Lemma~\ref{lem:rat}.
\label{idx:en111}\end{proof}

Over $\Q$ a different description holds up to isogeny. The
images $J_\pm$ of $1\pm S$ are elliptic curves over $\Q$.
The nontrivial automorphism of $E$ sends $T$ to $-1-T$ and
$R=2T+1$ to $-R$. The map $R:J_+\to J_-$ is an isogeny
by Proposition~\ref{prop:rec}. Its sign under Galois is the
quadratic character of $E$, so precomposing with the
isomorphism from the quadratic twist of $J_+$ by five gives
a rational isogeny. Consequently
\[
           P_{4,-1}\sim_\Q J_+\times J_+^{(5)}.
\]
This is compatible with the integral order calculation, since
the two decompositions use different projectors.

\section{Counting, and the role of repeated factors}\label{sec:count}
We first bound the number of possible partners of a fixed parameter
without using the truncated inequality. The point is that matching
toric ranks puts every other parameter into one fixed binary form
equation with a controlled set of allowed primes.

\begin{proof}[Proof of Corollary~\ref{thm:count}]\label{proof:loc12}\phantomsection\label{idx:st112}\phantomsection\label{proof:count}
Theorem~\ref{thm:one} applied to $X=\U$ and $t_1=t$ gives finiteness
of $e$. Proposition~\ref{prop:rec} shows that $-1$ contributes.
For $n=\lfloor B\rfloor$, counting coprime positive pairs up to $n$
by M\"obius inversion and allowing both signs gives
\[
 N_B=2\sum_{m\le n}\mu(m)\lfloor n/m\rfloor^2-1
      =\frac{2n^2}{\zeta(2)}+O(n\log(2n)).
\]
Here the subtraction removes $1$, and zero was omitted at the start.
The error follows by summing $O(n/m)$ and bounding the tail of the
absolutely convergent series by $\sum_{m>n}m^{-2}$.

Fix an admissible $t=a/b$ in lowest terms with $H(t)\le B$.
For $u=c/d$ in lowest terms, a necessary condition for any nonzero
cross homomorphism is
\begin{equation}\label{eq:TM}
 \operatorname{Supp}\!\left(c^4+c^3d+c^2d^2+cd^3+d^4\right)
      \subseteq \operatorname{Supp}\!\left(5b(a^5-b^5)\right),
\end{equation}
where $\operatorname{Supp}$ denotes prime divisors. Indeed a prime
on the left cannot divide $d$ and must divide $c^5-d^5$.
Unless it is five, it belongs to both possible contact sets of
$u$. Lemma~\ref{lem:tor} places it in the contact set for one type
at $t$, which proves \eqref{eq:TM}. The left form is irreducible
by the cyclotomic polynomial $\Phi_5$ (translate by one and use
Eisenstein at five). It has degree four. The Thue--Mahler bound
in \cite[Corollary 2.2]{EGS} therefore gives at most $C^{k+1}$
such primitive pairs $(c,d)$, without a height restriction, where
$C$ depends only on this form and $k$ is the number of primes on
the right. Since $k!\le |5b(a^5-b^5)|\le10B^6$,
\[
 k=O(\log B/\log\log B),\qquad C^{k+1}=B^{o(1)}.
\]
For the first estimate one can use $k!\ge(k/2)^{\lfloor k/2\rfloor}$.
For fixed $r\ge2$, a designated pair of positions thus contributes
at most $N_B^{r-1}B^{o(1)}$ tuples, by first choosing $t$ and
then the $r-2$ free entries. A bad individual label contributes
at most $r e N_B^{r-1}$ tuples for all $r\ge1$. Divide by the
falling factorial $(N_B)_r$ and sum over the finitely many choices.
This proves the first bound.

The equality $e=1$ is proved independently in Proposition~\ref{pp:single} below.
For the asymptotic assume Hypothesis~\ref{hyp:V}. All $e$ bad labels
occur in the height set once $B$ is large enough. For a given
position its probability of being bad is $e/N_B$. Inversion
preserves the height set and its only fixed point there is $-1$.
For two distinct prescribed positions the probability that the
entries are reciprocal equals
\[
              \frac{N_B-1}{N_B(N_B-1)}=\frac{1}{N_B}.
\]
Every such pair fails separation by Proposition~\ref{prop:rec}.
Two different bad-position events fix two entries in finite sets.
A bad entry and a reciprocal pair either constrain disjoint positions
or determine both members of the pair up to finitely many choices.
Two distinct reciprocal pairs are disjoint or incompatible because
entries are distinct. Each of these intersections has probability
$O_r(N_B^{-2})$. All remaining bad pairs belong to the finite set
of Theorem~\ref{thm:two}, so they contribute $O_r(N_B^{-2})$ as
well. The first two inclusion--exclusion bounds give the formula.
For $r=1$ the probability is exactly $e/N_B$ for large $B$.
\label{idx:en112}\end{proof}

\subsection{A consequence for the trace calculation}
Let $[P]$ denote a geometric isogeny class and $e_{[P]}$ the
corresponding vector in the free rational vector space on these
classes. For every rational parameter define the row
\[
                  R_t=20e_{[P_{3,t}]}+30e_{[P_{4,t}]}.
\]
The coefficients are the multiplicities obtained from ten and
fifteen copies of the genus-four factors by \eqref{eq:square}.
A shared second surface does not in itself create dependent rows.

\begin{cor}[A finite set of rows to test]\label{cor:rows}
Under Hypothesis~\ref{hyp:V} over $\Q$ there is a fixed finite set
$S_0\subset\U(\Q)$ such that for every finite $S\subset\U(\Q)$,
\[
 \dim_\Q\langle R_t:t\in S\rangle=
 |S\setminus S_0|+\dim_\Q\langle R_t:t\in S\cap S_0\rangle .
\]
\end{cor}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st113}
Include in $S_0$ the $e$ bad individual labels and both coordinates
of every exceptional pair of Theorem~\ref{thm:two}. For each
$t\notin S_0$ the first surface is not isogenous to its second
surface or to any surface at any other rational label. The column
indexed by $[P_{3,t}]$ therefore has exactly one entry $20$ in
the matrix for a list containing $t$. Taking this coordinate in a
linear relation forces its coefficient at $t$ to vanish. Deleting
these rows proves the formula. In fact one may also delete the
row of $-1$ from the exceptional set and count it among the
independent rows by Theorem~\ref{thm:minus}.
\label{idx:en113}\end{proof}

\section{Effective determination under the stronger height input}\label{sec:effective}

Finiteness of the exceptional set in Lemma~\ref{lem:spec} gives no
stopping rule for a search by height. We give a separate argument for
the rational points of a fixed number field. It uses effectivity in
OpenAI \cite[Theorem A]{Vojta} twice, on the surface of parameters
and on curves with empty boundary. No complexity bound is intended.

\par\noindent\phantomsection\label{proof:effective}\emph{First reduction in the proof of Theorem~\ref{thm:effective}.}
On the surface choose the Segre and Veronese height presentations
for $\mathcal O(1,1)$ and $\mathcal O(d_v-2,d_w-2)$.
The monomials give exactly the sums of the indicated multiples of
the two heights. Use the homogeneous equations for the contact
test. The set and the constant in Lemma~\ref{lem:height} are
then computable by the effective input. Points off that set of
bounded height are enumerable, for a bound on logarithmic height
bounds the coefficients of the primitive minimal polynomial in
bounded degree by the elementary symmetric function formulas.

For a smooth projective curve $C$ of genus at least two over a
number field $K$, set $D=0$, $A=K_C$ and $\epsilon=1/2$.
The effective inequality bounds $h_{K_C}$ away from a computable
finite set for $K$-points. Use the same canonical sections to present both heights.
The canonical system is base point free by Riemann--Roch, and
the canonical morphism has finite fibres since it is nonconstant.
Enumerate the image points of bounded height and their finite
fibres and add the points of the exceptional set. This computes
$C(K)$, in particular for the Fermat curve above.

After the decompositions in the proof of Theorem~\ref{thm:two},
it remains to detect the following jumps on explicit smooth open
curves $X$ over a number field. We may extend the constant field
and at the end retain only points over the field requested.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item For one moving surface, its geometric endomorphism algebra
strictly contains $E$.
\item For two surfaces with one or both moving, a Hom block is
nonzero, although the comparisons of Proposition~\ref{prop:geom}
exclude it generically.
\end{enumerate}
For single labels apply both tests on $X=\U$. For two different
labels discard the allowed identities only for the types to which
they apply. Vertical and horizontal components still require
test~\textup{(ii)}. In that test put a moving surface first, using
duality if necessary. Below we construct a finite cover on which
all the points sought lift rationally and whose projective
components have genus at least two.

\subsection{Geometric monodromy for the tests}
Work over a field containing $\mu_5$. Write $A$ for the moving
surface, $B$ for the second surface in test~\textup{(ii)}, and $t$
for the parameter of $A$. The letters $A,B$ here denote the objects
being compared, of either type. For each test consider all its moving entries together, omitting
the constant entry if present.

\begin{lem}\label{lem:full}
Over $\C$, the connected geometric monodromy on the direct
sum of all the moving planes in a test is the product of their
special linear groups. The analogous assertion holds over $\overline{\Q}_3$ for
the Zariski closure of the action on the Tate modules.
\end{lem}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st114}
Each plane is polarized by restriction. Indeed $T$ is self-adjoint
for the alternating form, since $d$ preserves cup product and the
quotient pullback scales the form by two. Thus on each plane the
action has determinant one. Over every preimage of a fifth root
of unity in the moving parameter it contains a nonidentity
unipotent on that plane. This follows from the nonzero logarithm
in Lemma~\ref{lem:gap}. The local scalar multiplying its integral
there is single-valued at $s=1$, and ramification raises the
unipotent to a positive power. The same argument works on any
finite cover.

Pass to a finite cover realizing the identity component. Deligne's
semisimplicity, in \cite[Theorem 7.25]{Schmid}, applies to the
polarized weight-one variations on this open algebraic curve.
A reducible semisimple plane would be a sum of characters and
could not contain this unipotent. A proper connected algebraic
subgroup of $\mathrm{SL}_2$ is solvable by the dimension of its
Lie algebra and has an invariant line. Thus every projection is
surjective.

To rule out diagonals, every flat complex map between the moving
planes on this cover preserves the Hodge lines. Indeed the Hodge
components of a flat map are flat by \cite[Theorem 7.22]{Schmid}
on the Hom variation, taking the summands given by the flat Hodge
projectors of $T$. Components of type $(1,-1)$ or $(-1,1)$ have
rank at most one and hence vanish by irreducibility. For two
different entries the space of flat maps on the full local systems
is defined over $\Q$, being the kernel of rational linear equations.
A nonzero complex block would therefore give a nonzero rational
flat map respecting the Hodge filtrations. Steps 1--4 of
Proposition~\ref{prop:geom} use only flatness, rationality and preservation of Hodge lines and
exclude that map in test~\textup{(ii)}. Off-diagonal maps within
a single entry are excluded at zero by the same ratio test.
For the Lie algebra, the solvable radical maps to zero in every
simple projection. Each simple projection is thus supplied by a
single simple ideal. If two projections shared an ideal, the
two planes would be isomorphic as modules by uniqueness of the
two-dimensional irreducible representation of $\mathfrak{sl}_2$.
Connectedness would give a flat isomorphism, already excluded.
This proves the product claim.

Finally use the integral homology lattice in the comparison.
The local systems of $3^n$-torsion are the reductions of that
lattice, since analytically the torsion is the period lattice
divided by $3^n$ modulo the lattice. Thus the geometric action
at three is the compact closure of the same integral matrices,
by comparison of finite covers. Polynomial relations of bounded
degree on a set of rational matrices are kernels of rational
linear equations, so the Zariski closure commutes with extension
of the field. This proves the last assertion, using duality to
pass from cohomology to homology.
\label{idx:en114}\end{proof}

\subsection{Finite covers detecting jumps}
Denote the Tate module at three by $T_3$. Use the local system
of free $\Z_3$-modules
\[
 \mathcal M=\End(T_3 A)\quad\text{or}\quad
 \mathcal M=\Hom(T_3 A,T_3 B)
\]
according to the test, with maps linear over $\Z_3$. In the first
case mark the submodule $\mathcal E=\Z_3 I+\Z_3 T$, in the
second put $\mathcal E=0$. The operator $T$ is integral by the norm construction in
Section~\ref{sec:inv}. Its polynomial is irreducible modulo three, so
$I,T$ are independent modulo three and $\mathcal E$ is a direct
summand as a module. Call a vector allowed if its reduction
modulo three lies outside the image of $\mathcal E$.

Set $b=|\mathrm{GL}_8(\mathbb F_3)|$. At level $n\ge1$ form the
finite \'etale cover $Y_n$ of $X$ of all nonempty subsets of size
at most $b$ of the allowed vectors of $\mathcal M/3^n$.
This is a finite locally constant set since the construction
commutes with transport. In a geometric fibre a subset is one
point of the cover. An unordered subset lets us record the orbit
of a geometric map which need not itself be rational over the
field of the parameter.

\begin{lem}\label{lem:lift}
Every rational point of either test at which the indicated jump
occurs lifts rationally to $Y_n$ for every $n$.
\end{lem}
\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st115}
On the given fibre put $J=A$ or $A\times B$. All geometric
endomorphisms of $J$ are defined over the field of its
three-torsion. Indeed the Galois action on the finite-rank free
group of endomorphisms has finite image, since a basis is defined
over a finite extension. The reduction of this group modulo three
injects into $\End(J[3])$, because a map killing $J[3]$ factors
through $[3]$. A finite-order matrix congruent to the identity
modulo three is the identity. For if $I+3^m U$ with $m\ge1$ and
$U\not\equiv0\pmod3$ is raised to a prime exponent,
the valuation of its difference from $I$ stays $m$ for a prime
other than three and increases to $m+1$ for three, by the binomial
formula. Iterating excludes finite order. This proves the field
assertion, with degree at most $b$.

An extra endomorphism or a nonzero cross map supplies a vector
outside $\mathcal E\otimes\Q_3$. Here independence on the
integral homology lattice persists over $\Q_3$. Subtract a vector
of $\mathcal E$ and divide by the largest possible power of three
measured in the free quotient $\mathcal M/\mathcal E$. The
result can be taken integral and allowed by choosing a module
complement. It remains fixed over the three-torsion field, since
$\mathcal E$ is fixed pointwise. The orbit under the original
Galois group of its reduction is a rational subset of the
required size.
\label{idx:en115}\end{proof}

\begin{lem}\label{lem:gen}
For all sufficiently large $n$ every geometric component of the
smooth compactification of $Y_n$ has genus at least two.
\end{lem}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st116}
Let $\Gamma$ be the compact geometric image at three and $G$ its
Zariski closure over $\overline{\Q}_3$ on the Tate modules.
In these tests $G$ is connected by Lemma~\ref{lem:full}, since
the entire image preserves each plane and has determinant one
there. A constant entry is fixed geometrically. For each of five
distinct points on the completed base over $t\in\mu_5$ let $g$
be a local monodromy generator. Such points exist since $t$ is
nonconstant. The projection of $g$ to each plane of the first
entry is nontrivial unipotent.

For every fixed positive integer $k$, the algebraic normal subgroup
generated by $g^k$ contains both special linear factors of the
first entry. Indeed taking commutators with one factor gives
elements in that factor alone, and the commutators vary
nontrivially as its projection is noncentral. Their normal closure
has nonzero Lie algebra, hence contains that full factor.
The vectors fixed by both factors in $\mathcal M\otimes\Q_3$
are exactly $\mathcal E\otimes\Q_3$. This is the commutant on
the two independent planes in the first test and zero for the
cross maps in the second.

For any allowed $v\in\mathcal M$, the subset
\[
        \{h\in\Gamma:h^{-1}g^kh\,v=v\}
\]
has Haar measure zero. The action here and below is the induced
action on matrices. In particular an allowed vector cannot lie in
$\mathcal E\otimes\Q_3$ since $\mathcal E$ is saturated. The defining algebraic set is proper in $G$
by the normal subgroup assertion. For completeness, if a proper
algebraic subset met $\Gamma$ in positive measure, take an
irreducible such subset of minimal dimension. Its distinct
translates by $\Gamma$ have pairwise intersections of measure zero
by minimality. Only finitely many can exist since their measures
are equal. Its stabilizer therefore has finite index in $\Gamma$,
so is Zariski dense in connected $G$, which is impossible for a
proper nonempty subset under left translation.

Consequently the proportion of a geometric vector orbit modulo
$3^n$ fixed by $g^k$ tends to zero uniformly in the allowed vector.
Otherwise take a sequence of lifts converging to an allowed vector
$v$ by compactness. For every fixed $j$, along the tail the same
positive lower bound holds for the measure of the displayed
condition modulo $3^j$ for $v$, since Haar measure maps to
uniform measure on each finite orbit. Letting $j$ increase gives
a contradiction by continuity from above.

For a subset orbit the fixed proportion under $g$ tends uniformly
to zero by applying the vector estimate with $k=b!$ to one element. Indeed
if $g$ stabilizes a translate of the subset, $g^{b!}$ fixes every
element of that translate. Averaging over a uniformly translated subset
is Haar averaging over $h\in\Gamma$, so the bound is unaffected
by the size of its stabilizer. On any orbit of size $d$, a permutation
with $f$ fixed points has at most $(d+f)/2$ cycles. Thus the
ramification contribution at each of the five points is at least
$(d-f)/2$, since the cycles of local monodromy are precisely
the sheets over the point grouped by ramification and a cycle
of length $m$ contributes $m-1$. For large $n$ all five fixed proportions are less than
$1/10$. Riemann--Hurwitz for the corresponding compactified
component $Y'$ gives
\[
  2g(Y')-2\ \ge\ -2d+5\cdot\tfrac9{20}d=d/4>0 .
\]
This bound is uniform over the components, as required.
\label{idx:en116}\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:effective}]\label{proof:loc17}\phantomsection\label{idx:st117}
Compute the successive covers until all geometric components have
genus at least two. Lemma~\ref{lem:gen} proves termination without
requiring an a priori level bound. The finite calculations can be
made on the generic point and followed by normalization. For
clarity, each genus-two quotient has the rational point $p$
coming from the unique point over $x=0$. A class of degree zero
is represented by an effective pair minus $2p$ by Riemann--Roch.
The pair is unique unless its degree-two class is canonical.
Indeed Riemann--Roch gives $h^0(D)=1+h^0(K-D)$ for a degree-two
divisor $D$, and $K-D$ of degree zero has a section precisely when
it is trivial. Represent the entire canonical pencil by one symbol. Linear equivalence
is tested by the existence of a section of the difference of the
divisors of equal degree. These are finite linear systems of
rational functions with prescribed pole bounds. Thus torsion,
addition and the maps used for $T$ can be computed by divisor
arithmetic and elimination. For instance search over finite
extensions for the $3^{4n}$ distinct torsion classes of each
surface, a known stopping count. In a common splitting field
one enumerates the matrices and subsets and takes the fixed field
of each orbit stabilizer. This constructs the covers by finite
field extensions of the function field. Factoring after extension
of constants, normalization and genus calculation on curves are
finite polynomial and linear algebra operations.

Extend constants to split the components. Apply the effective
curve calculation above to each one, project the points and retain
the requested field of definition. Lemma~\ref{lem:lift} ensures
that no jumps are lost. To remove false positives it suffices to
compute geometric endomorphism ranks for $A,B,A\times B$ since
the excess rank for the product over the sum is twice the Hom
rank by duality. One may use the procedure of Lombardo
\cite[\S3]{Lom}. We give the rank argument to specify the
termination criterion.

Pass to the field of three-torsion of the abelian variety $J$
in question. For the absolute Galois group $\mathcal G$ of this
field compute $b_n=\#\End_{\mathcal G}(J[3^n])$ by finite
Galois action. Then
\[
 r=\rk_\Z\End(J)\le \left\lfloor \log_3(b_n)/n\right\rfloor,
 \qquad \log_3(b_n)=nr+O(1).
\]
The lower bound for $b_n$ follows from factorization through
$[3^n]$, which gives $\End(J)/3^n\hookrightarrow\End_{\mathcal G}(J[3^n])$. For the upper estimate the commutation equations on the
Tate module have a finite generating list of rows over $\Z_3$
by Noetherianity. Their common rational kernel has dimension $r$
by Faltings \cite{Faltings}. For the nonzero elementary divisors
$3^{a_i}$, Smith form gives
$\log_3 b_n=nr+\sum_i\min(a_i,n)$. Indeed the reduction of
each row tests precisely its congruence modulo $3^n$. In parallel enumerate
divisor correspondences between the curves defining the factors
over finite extensions and test independence by nonzero minors
on torsion of increasing level. Such a minor, nonzero even if
a nonunit modulo $3^n$, lifts to a nonzero determinant over
$\Q_3$. These correspondences exhaust Hom by the Abel map and
the Poincar\'e bundle. For a map between Jacobians, pull back
the normalized Poincar\'e bundle of the target by the composite
of the source Abel map and that homomorphism on the first
factor and by the identity on the target curve. Its restriction
over a point of the source represents the desired degree-zero
class on the target. All required divisor classes have divisor
representatives over a finite extension. Rational independence is detected
at some level by integral homology comparison. The lower and upper
ranks must eventually agree. This completes the procedure.
\label{idx:en117}\end{proof}

\begin{cor}\label{cor:rankstop}
With the input of Theorem~\ref{thm:effective} it is decidable
whether the rows $R_t$ of Corollary~\ref{cor:rows} are linearly
independent for every finite list of distinct rational parameters.
\end{cor}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st118}
Construct $S_0$ as in Corollary~\ref{cor:rows}. The argument
in the introduction identifies nonzero geometric Hom between
two surfaces with isogeny.
The rank procedure in the preceding proof determines the columns
on $S_0$. Full row rank there suffices for every sublist and
is necessary by taking the entire set $S_0$.
\label{idx:en118}\end{proof}

\section{Cyclotomic descent and finite separation}\label{sec:box}
Let $K=\Q(\mu_5)$ and $G_K=\operatorname{Gal}(\overline\Q/K)$.
We first work with arbitrary admissible rational labels.
\begin{prop}\label{prop:desc}
Every geometric homomorphism between any two of the surfaces
at these labels is defined over $K$. Geometric simplicity and
isogeny can be tested using the trace comparisons below.
\end{prop}
\begin{proof}\label{proof:loc19}\phantomsection\label{idx:st119}
\emph{Step 1. Geometric simplicity and isogenies.}
The endomorphisms giving $E$ are defined over $K=\Q(\mu_5)$.
For a split good prime $p\equiv1\bmod5$, denote the two traces of
geometric Frobenius on the $E$-planes of first cohomology by
$\alpha,\alpha'$, with coefficients away from $p$ extended to split $E$.
We claim that
\[
 (\alpha+\alpha')(\alpha-\alpha')\ne0
                 \quad\Longrightarrow\quad P_{v,t}
                 \text{ is geometrically simple}.
\]
The nonsimple case has geometric endomorphism algebra $M_2(\Q)$
by Lemma~\ref{lem:rat}. In that algebra
$\{u:u\lambda=\bar\lambda u\ \text{for all }\lambda\in E\}$
is an $E$-line with every nonzero element invertible. Identify
$\Q^2$ with $E$ as a module to see that its elements are the maps
$x\mapsto c\bar x$.
The absolute Galois group of $K$ acts $E$-linearly
on this line through a finite subgroup of $E^\times$, hence by signs.
Finiteness follows by choosing a basis of geometric endomorphisms
defined over a finite extension. A nonzero $u$ exchanges the two
planes, and conjugation by Frobenius sends it to $u$ or $-u$.
Consequently $\alpha=\pm\alpha'$.

If two simple surfaces are geometrically isogenous, the same sign
argument applies to their geometric rational Hom space, a line over
the target endomorphism field $E$ by Lemma~\ref{lem:rat}. An isogeny
identifies the two endomorphism fields by conjugation, possibly
interchanging the embeddings. Thus the ordered pair of traces on the
second surface is obtained from the first by a common sign and
possibly a transposition. This controls isogenies over arbitrary
extensions, before establishing any field of definition for the maps.

\emph{Step 2. Computing the trace pair.}
For any prime $p\equiv1\bmod5$ avoiding the numerators and
denominators of $t$ and $t^5-1$, the branch sections
are disjoint and the cover and quotient are smooth at $p$. Choose
$\rho$ of order five in $\F_p^\times$, identify it with
$\zeta=\exp(2\pi i/5)$, and let $n_j$ count the $x\in\F_p
\setminus\{0,1,s\}$ with $f_{v,s}(x)^{(p-1)/5}=\rho^j$.
The involution on the cover gives $n_j=n_{-j}$ by sending
$x$ to $s/x$.

Write $\varphi$ for the $p$-power endomorphism and take the deck
map $d$ with multiplier $\rho$. The fixed points of $d^a\varphi$
consist of the four ramification points and five points for each
$x$ counted by $n_{-a}$. Each fixed point has multiplicity one
since the differential of $\varphi$ vanishes. The trace formula for
a smooth projective curve \cite[Tag 03U1]{StacksTrace} gives
\[
 \operatorname{tr}(d^{a*}\varphi^*\mid H^1(C_{v,t}))
            =1+p-4-5n_{-a}.
\]
We use geometric Frobenius on cohomology, so pullback has
trace $p$ in degree two. The quotient map identifies first
cohomology of the quotient curve with the involution invariants by
pullback and trace. Its first cohomology identifies with that of
its Jacobian by Abel--Jacobi, independently of the base point
since translations act trivially.
Taking the Fourier coefficient at $k\ne0$ gives $-\sum_j n_j\zeta^{kj}$.
Projection onto one deck character identifies the corresponding
quotient plane equivariantly, as in Lemma~\ref{lem:gap}.
Since $\zeta+\zeta^{-1}=(\sqrt5-1)/2$, the two traces in some order are
\[
       -\frac{U+V\sqrt5}{2},\quad -\frac{U-V\sqrt5}{2},\qquad
        U=2n_0-n_1-n_2,\quad V=n_1-n_2 .
\]
Thus $UV\ne0$ certifies simplicity. The symbol
$z_p=1+512|U|+|V|$ agrees for isogenous simple surfaces. Both
absolute values are independent of the chosen primitive root.

\smallskip\noindent\emph{Step 3. Removing the sign.}
For every such prime
\[
 n_0+2n_1+2n_2=p-3,\quad 2U=5n_0-(p-3),\quad \alpha+\alpha'=-U\equiv-1\pmod 5 .
\]
In the nonsimple case the sign on the line of conjugate-linear maps
is positive at every prime of $K$ of degree one outside a finite
set, since otherwise the sum of the traces would vanish. In the
simple isogeny case opposite total traces are impossible by the
same congruence. A nontrivial quadratic character takes the value
$-1$ at a set of primes of positive Dirichlet density by Chebotarev.
The primes of degree greater than one contribute a bounded sum
as the real Dirichlet variable decreases to one, by comparison
with $4\sum_p p^{-2}$. Thus the characters are trivial. For a
nonsimple surface the conjugate-linear line and $E$ span the
endomorphism algebra, so this algebra is fixed.

Finally suppose $P,P'$ are nonsimple and isogenous, and choose
an isogeny $f:P\to P'$. For $\gamma\in G_K$ the element
$f^{-1}\gamma(f)$ centralizes $\End^0(P)$, because
$f x f^{-1}$ is fixed for every $x\in\End^0(P)$. It is a rational
scalar. These scalars form a finite character, necessarily
quadratic or trivial. Comparing the two total traces as above
shows it is trivial. The space $f\End^0(P)$ is all of
$\Hom^0(P,P')$. There is no Hom between a simple and a nonsimple
member, and integral Hom groups inject into their rationalizations.
This proves the descent assertion of Theorem~\ref{thm:box}.

If $V=0$ for almost all such degree-one primes, the traces on
the two planes agree on $G_K$. Indeed a nonempty open conjugacy
condition contains the inverse image of a nonempty union of
conjugacy classes in a finite quotient. Apply Chebotarev and
continuity to the difference of the traces. By semisimplicity,
Brauer--Nesbitt and the isogeny theorem \cite{Faltings}, the
planes are isomorphic after scalar extension, and the geometric
endomorphism algebra has dimension at least four. To see this,
extend coefficients in the commutant, which is the kernel of
finitely many linear equations. The two identity maps and
isomorphisms in the opposite off-diagonal blocks are independent.
This contradicts simplicity by Lemma~\ref{lem:rat}.

For a pair the same argument applied to total traces gives
\[
 P_{v,t}\sim P_{w,u}
   \ \Longleftrightarrow\
 U_p(v,t)=U_p(w,u)\ \text{for almost all }p\equiv1\bmod5 .
\]
Here $U_p$ denotes the integer $U$ from Step~2. The forward
implication uses descent and the reverse uses the full
semisimple first cohomology. Thus every negative isogeny
test and every positive simplicity test admits a finite witness.
\label{idx:en119}\end{proof}

\subsection{The finite classification}

\begin{prop}[Finite classification]\label{prop:box}
Let $\mathcal T=\{t\in\U(\Q):H(t)\le 10000\}$. In the list
$\{3,4\}\times\mathcal T$ the only geometrically nonsimple surface
is $P_{4,-1}$. For any two distinct positions in this list,
\[
 \Hom(P_{v,t},P_{w,u})\ne0
       \quad\Longleftrightarrow\quad v=w=4,\quad tu=1 .
\]
The rows $R_t$ of Corollary~\ref{cor:rows} on this box are independent.
\end{prop}
\begin{proof}\label{proof:loc20}\phantomsection\label{idx:st120}
Take $p>10000$ so every parameter in the box reduces to a unit.
If $s=t^5=1$ modulo $p$, assign the symbol $0$ to both types.
By Lemma~\ref{lem:tor} a member with this symbol cannot be
isogenous to one with good reduction. Otherwise use $z_p$
of Proposition~\ref{prop:desc} and mark simplicity when $UV\ne0$.

Retain all type $A$ positions and just those type $B$ positions
with $|t|\ge1$. Inversion preserves the height, so Proposition~\ref{prop:rec}
accounts for every deleted surface. For each retained position,
take the primes, in order,
\[
 \begin{gathered}
 10061,10091,10111,10141,10151,10181,\\
 10211,10271,10301,10321,10331,10391.
 \end{gathered}
\]
Starting with $h=0$, replace $h$ by $1000003h+z_p$ modulo $2^{64}$
at each prime. Distinct final values prove distinct symbol lists.
There is no need to assume that this compression is injective on
arbitrary inputs. The following counts are reproduced by the
programs specified below.
\[
\begin{array}{lr}
\text{admissible reduced fractions}&121\,589\,941\\
\text{retained positions}&182\,384\,912\\
\text{positions certified simple}&182\,384\,911\\
\text{equal adjacent entries after sorting }h&0
\end{array}
\]
For precision the loop runs over $-10000\le a\le 10000$, $1\le b\le10000$,
with $a\ne0$, $a\ne b$ and $\gcd(|a|,b)=1$. Precompute the symbols
on the nonzero fifth powers in each prime field by enumerating
$x=2,\ldots,p-1$ with $x\ne s$. Use the table entry at
$s=(ab^{-1})^5$. After each successive prime the numbers of
positions still without a simplicity witness are
\[
 8937964,\ 428265,\ 23333,\ 1236,\ 67,\ 5,\ 1,\ 1,\ 1,\ 1,\ 1,\ 1 .
\]
The remaining position is $(4,-1)$ and is nonsimple by
Proposition~\ref{prop:rec}. It cannot be isogenous to a simple
surface. The trace tests therefore prove the asserted classification.
Each row $R_t$ now has its own type $A$ column with coefficient
$20$, which proves independence.
\label{idx:en120}\end{proof}

For any $1\le r\le N=121\,589\,941$ the proportion of ordered lists of
$r$ distinct labels in this box satisfying separation is exactly
\[
           \frac{2^r((N-1)/2)_r}{(N)_r} .
\]
Indeed one must omit $-1$ and use at most one member of each
remaining inverse pair. Here $(n)_r$ denotes the falling factorial
and is zero when $r>n$.

\section{A complete set of rational parameters with restricted cyclotomic support}
\label{sec:split}
An upper bound on both heights leaves open the possibility that
a member of the box has a partner of arbitrarily large height.
We now prescribe just the splitting primes on one side. The three
primes in the next result are all the primes below $61$ congruent to
one modulo five. Put
\[
 \mathcal S=\{11,31,41\},\qquad
 \mathcal C(t)=\{p\ne5:p\mid\Phi_5(a,b)\},\qquad
 \Phi_5(a,b)=\frac{a^5-b^5}{a-b}
\]
for $t=a/b\in\U(\Q)$ in lowest terms with $b>0$.
Write $\mathcal L$ for the set obtained by adjoining reciprocals to
\begin{equation}\label{eq:L25}
 \left\{-1,-2,2,3,-\frac32,-4,4,-\frac52,-\frac73,
 \frac95,-\frac{12}7,-\frac{13}{12},16\right\}.
\end{equation}
There are $25$ elements, since precisely $-1$ is fixed.

\subsection{Reduction to three exponents}
We first solve $\mathcal C(t)\subseteq\mathcal S$ without any restriction on the
primes in $a-b$ or $ab$. As in Lemma~\ref{lem:rat}, the valuation of
$\Phi_5$ at five is $e=\mathbf 1_{5\mid a-b}$. A prime $p\ne5$
in $\mathcal C(t)$ divides neither $ab$ nor $a-b$. Thus $a/b$ has
order five in $\F_p^\times$ and $p\equiv1\pmod5$.
We start with an explicit bound so that reduction of the remaining
exponents is a finite proof.

\begin{lem}[An absolute initial bound]\label{lem:initialBG}
Let $a,b$ be coprime integers and suppose that
\[
 \Phi_5(a,b)=a^4+a^3b+a^2b^2+ab^3+b^4=5^e11^j31^k41^l,
 \qquad e\in\{0,1\},\qquad j,k,l\in\mathbb Z_{\ge0}.
\]
Then $J=\max\{j,k,l\}<10^{321}$.
\end{lem}
\begin{proof}\label{proof:loc21}
The polynomial $\Phi_5(X+1,1)=X^4+5X^3+10X^2+10X+5$ is Eisenstein at
five. Its homogenization before translation is thus an irreducible
binary form of degree four. The coprimality of $a,b$ implies
$\gcd(a,b,11\cdot31\cdot41)=1$. Apply Bugeaud and Gy\H{o}ry
\cite[Theorem~4, equations~(3.4) and~(3.6), p.~276]{BG96}
with the fixed coefficient $5^e$ and three variable prime powers.
In their notation take
\[
 n=4,\quad s=3,\quad P=41,\quad H_{\rm BG}=3,\quad B_{\rm BG}=5,
 \qquad N=n(n-1)(n-2)=24.
\]
Here $H_{\rm BG}$ bounds the coefficients of the form and $B_{\rm BG}$
bounds the fixed coefficient, including when $e=0$. Their constants are
$c_5=3^{55}4^{285}4^{95}$ and $c_6=2^{20}4^{12}c_5$. With natural
logarithms, $\log^*41=\max\{1,\log41\}=\log41$ and $\log11>1$. Therefore
\[
\begin{aligned}
 J&\le\log(11^j31^k41^l)\\
  &<c_6\,41^{24}(\log41)^{14}3^6(\log3)^7\log5\\
  &<c_6\,41^{24}4^{14}3^6 2^8
   =2^{840}3^{61}41^{24}<10^{321}.
\end{aligned}
\]
The last comparison is an integer inequality.
\end{proof}

Put $K=\Q(\zeta)$, with $\zeta$ a primitive fifth root of unity,
and let $\sigma_h(\zeta)=\zeta^h$ for $h=1,2,3,4$. We use the standard
cyclotomic identities $\mathcal O_K=\Z[\zeta]$ and
$(5)=(1-\zeta)^4$ as ideals \cite[Chapter~2]{Washington}.
For $q\in\mathcal S$ choose the polynomials
\[
 \pi_{11}(X)=-2-2X-2X^2-X^3,\quad
 \pi_{31}(X)=-2-2X+X^2+X^3,\quad
 \pi_{41}(X)=-2-X+2X^3 .
\]
Multiplying $\prod_{h=1}^4\pi_q(\zeta^h)$ and replacing
$\zeta^4$ by $-1-\zeta-\zeta^2-\zeta^3$ gives $q$ in each case.
Consequently the four conjugate ideals are exactly the primes over
$q$, which splits completely. Only the one corresponding to
$\zeta\mapsto a/b$ modulo $q$ can divide $\alpha=a-b\zeta$.
The norm of $\alpha$ is $\Phi_5(a,b)$. Setting
$(n_{11},n_{31},n_{41})=(j,k,l)$, we obtain
\begin{equation}\label{eq:split}
 \alpha=u(1-\zeta)^e\prod_{q\in\mathcal S}\pi_q(\zeta^{h_q})^{n_q},
 \qquad u\in\mathcal O_K^\times .
\end{equation}
A conjugate with $n_q=0$ can be chosen arbitrarily. This use of
ideal factorization requires no class number calculation.

Complex conjugation is denoted by a bar. Every conjugate of
$u/\bar u$ has absolute value one. Since it is a unit, the monic
integer polynomials of its powers have bounded degree and coefficients,
so two powers coincide. The roots of unity in $K$ are $\mu_{10}$.
Indeed $\varphi(m)\mid4$ for a primitive $m$th root in $K$,
and the only quadratic subfield is real, ruling out orders divisible by
three or four. Reduction of the unit quotient at $1-\zeta$ is one,
so $u/\bar u\in\mu_5$. Choose $r$ modulo five such that
$u/\bar u=\zeta^{2r}$. Then $\alpha/\beta$ is real for
\[
 \beta=\zeta^r(1-\zeta)^e\prod_q\pi_q(\zeta^{h_q})^{n_q}.
\]

\subsection{A short lattice certificate at each split prime}
Fix $p\in\mathcal S$ and an integer $m\ge2$. Suppose $n_p\ge m$.
Let $z\in\Z_p$ be the fifth root reducing to $a/b$ modulo $p$.
The other three factors in the norm are units, hence
$a-bz\equiv0\pmod{p^m}$. Both $a-bz^2$ and $a-bz^3$ are units.
By applying the two conjugate embeddings at $z^2,z^3$ to
\eqref{eq:split} we deduce
\begin{equation}\label{eq:pcompare}
 \frac{z-z^3}{z-z^2}\prod_{q\in\mathcal S}
   \left(\frac{\pi_q(z^{2h_q})}{\pi_q(z^{3h_q})}\right)^{n_q}
       \equiv\omega\pmod{p^m},\qquad \omega^{10}=1 .
\end{equation}
The omitted quotient $(1-z^2)/(1-z^3)=-z^2$ is a root of unity,
as is the quotient of the two unit images. All displayed factors
are units because $\pi_p(z^{h_p})$ is the unique vanishing factor
above $p$ and the other generators have norms prime to $p$.

For a unit $x$ modulo $p^m$ use the finite homomorphism
\[
 \mathcal D_{p,m}(x)=
 \frac{\widetilde x^{(p-1)p^{m-1}}-1}{p^m}\pmod{p^{m-1}}.
\]
The numerator is divisible by $p^m$ by Euler's theorem.
Changing a lift by $p^m$ times an integer changes the power by a
multiple of $p^{2m-1}$, by successively raising its ratio to the
$p$th power. Multiplication adds these quotients since the cross
term before division contains $p^{2m}$. The target is a $p$-group
and $p\ge11$, so the map kills $\omega$. Apply it to the three
ratios in the product in order and then to the leading constant,
giving a row $v$ modulo $L=p^{m-1}$. Thus
$w=(j,k,l,1)$ belongs to
\[
 \Lambda=\{x\in\Z^4:xv^{\mathsf t}\equiv0\pmod L\}.
\]

We describe the full certificate so that the choice of a lattice
reduction algorithm does not enter its validity. For each of the four
roots $z$ modulo $p$, lift by Newton iteration
$z\gets z-(z^5-1)/(5z^4)$, doubling precision up to $m$.
Choose the unique $h_p$ giving $\pi_p(z^{h_p})\equiv0\pmod p$
and all $4^2$ choices at the two other primes. Each row has a unit
entry $v_i$. A basis is $L e_i$ and $e_k-(v_k/v_i\bmod L)e_i$
for $k\ne i$. For a reduced integer row matrix $U$ check
\[
 Uv^{\mathsf t}\equiv0\pmod L,\quad |\det U|=L,\qquad
 d(U)=\max_j\sum_i |(U^{-1})_{ij}| < 1/B .
\]
The first two tests give a basis of $\Lambda$ by its index.
If $J\le B$, then $wU^{-1}$ is an integral vector of sup norm
strictly below one, contradicting $w_4=1$.

The program \texttt{padic.py} checks all $64$ choices for each
prime and row in the following table by integer and rational
arithmetic. The last three columns are conservative lower bounds
for $1/(Bd(U))$ over the choices.
\[
\begin{array}{r r|rrr}
 B&m&11&31&41\\\midrule
 10^{321}&1300&10^{16}&10^{16}&10^{16}\\
 1299&24&350&90000&500000\\
 23&14&20&900&600
\end{array}
\]
Each row excludes $n_p\ge m$ for all three primes and supplies
$B=m-1$ for the next step. In particular $J\le13$.

\subsection{Exact recovery and isolation from the entire family}
Write $\beta=c_0+c_1\zeta+c_2\zeta^2+c_3\zeta^3$.
Expanding $\alpha\bar\beta-\bar\alpha\beta=0$ in the independent
directions $\zeta-\zeta^{-1},\zeta^2-\zeta^{-2}$ gives
\[
 a(-c_1,c_3-c_2)=b(c_0-c_2,-c_3).
\]
Equivalently, a nonzero rational pair requires
$D(c)=c_2(c_2-c_3-c_0)-c_3(c_1-c_0)=0$.
The two vectors cannot both vanish because $\beta\ne0$.
Thus each zero determines a unique projective pair. We discard
$0,1,\infty$ and verify the norm again after reduction to coprime
coordinates.

For reproducibility, start with each of $\zeta^r(1-\zeta)^e$,
$0\le r<5$, $0\le e\le1$. At each of the three primes multiply
by either $1$ or one of $\pi_q(\zeta^h)^n$, $1\le h\le4$,
$1\le n\le13$. Polynomial multiplication modulo $\Phi_5(X,1)$
uses four integer coordinates. The $10\cdot53^3=1\,488\,770$
tests in \texttt{recover.py} give the following numbers of exact zeros.
\[
\begin{array}{c|rrrrr|r}
 e\backslash r &0&1&2&3&4&\text{total}\\\midrule
 0&7&7&1&1&1&17\\
 1&3&3&1&1&3&11
\end{array}
\]
Of the $28$ zeros, three give the excluded projective pairs.
The remaining ratios are precisely \eqref{eq:L25} and their
reciprocals. This proves the classification of $\mathcal C(t)$.

\begin{proof}[Proof of Theorem~\ref{thm:closed}]\label{proof:loc22}
For every $t\in\mathcal L$ direct substitution gives
\[
 \operatorname{Supp}\big(ab(a^5-b^5)\big)
     \subseteq\{2,3,5,7,11,13,19,31,41\}.
\]
Consequently both toric sets have no splitting primes outside
$\mathcal S$. Conversely, for either type every prime in
$\mathcal C(t)$ is in its toric set. This proves the equivalence
with the condition on toric primes. A common nonzero homomorphism
forces equal toric sets by Lemma~\ref{lem:tor}, hence a rational
partner of a member of $\mathcal L$ is itself in $\mathcal L$.
All its heights are at most $16$, so Proposition~\ref{prop:box}
finishes the proof. Independently, the trace pairs $(|U|,|V|)$ of
Proposition~\ref{prop:desc} at $61,71,101,131$ distinguish the $25$
positions of type $3$ and $13$ representatives of type $4$.
Each except $(4,-1)$ has a prime with $UV\ne0$. The four-prime
test is included in \texttt{recover.py}.
\end{proof}

\section{Inertia at one and two rational parameters}\label{pp:localSec}
\label{sec:pairproof}

We now give the local argument for Theorem~\ref{thm:inert}.
The key local issue is the relative position of four inertia operators
in a \emph{single} fibre. Toric ranks alone discard that information.
We give the local comparison, including the choice of paths and of
generators, before using any height hypothesis.

Lemmas~\ref{pp:geometric} and~\ref{pp:local} and the single-parameter
argument of Proposition~\ref{pp:single} are shared with
\cite[Lemmas~3.12--3.13 and Proposition~3.15]{Series03}.
There they supply the surface hypotheses of a cycle calculation.
Here we need the additional comparison of \emph{two} rational
parameters at the same places. For this reason we retain the
choice of a common inertia generator at every torsion level.
The two appearances of the local argument constitute one proof.

For \(v\in\{3,4\}\), \(t\in\Q^\times\), \(t\ne1\), set \(s=t^5\).
Write \(C_{v,t}\) for the smooth projective normalization of
\begin{equation}\label{pp:cover}
 y^5=f_{v,s}(x)=x^2(1-x)^v(1-x/s)^{5-v}.
\end{equation}
Let \(P_{v,t}\) be the Jacobian of the quotient by the involution
\[
 (x,y)\longmapsto (s/x,r(x)/y),\qquad
 r(x)=-t^{v+2}(1-x)(1-x/s)/x.
\]
Indeed \(r(x)^5=f_{v,s}(x)f_{v,s}(s/x)\) and \(r(s/x)=r(x)\).
The four orders \(2,v,5-v,-7\) are prime to five, so Riemann--Hurwitz
gives genus four. Above the two fixed points of \(x\mapsto s/x\)
the involution is a reflection on each five-point fibre. Thus it
has two fixed points and the quotient has genus two.

For \(t=a/b\) in lowest terms, \(b>0\), put
\[
 H(t)=\max(|a|,b),\qquad
 R(t)=\prod_{\substack{p\mid a^5-b^5\\p\ne2,5}}p,\qquad
 e_p(t)=\nu_p(a^5-b^5).
\]
We write \(\nu_p(p)=1\), with the value \(+\infty\) at zero.
All Hom groups in this section are geometric.

\begin{hyp}[A one-variable radical bound]\label{pp:height}
Let \(F\ge1\) and \(0<\delta\le1/14\). For each admissible rational
\(t=a/b\) with \(X=H(t)\ge F\), assume
\begin{equation}\label{pp:abc}
 \operatorname{rad}\bigl(ab(a^5-b^5)\bigr)>X^{5(1-\delta)}.
\end{equation}
\end{hyp}

This is the only Diophantine input. For example, suppose that a
threshold \(T\) excludes primitive positive sums \(A+B=C\) satisfying
\(C\ge T\) and \(\operatorname{rad}(ABC)\le C^{1-\delta}\).
Then \(F=T^{1/5}\) suffices. Order the three absolute values
of \(a^5,b^5,a^5-b^5\) by size. The two smaller add to the largest,
the entries are pairwise coprime, and the largest is at least \(X^5\).
Write $T_0(x)=x$ and $T_{j+1}(x)=2^{T_j(x)}$. Thus a theorem giving \(T=T_3(\mathcal U)\) may be used here subject
to all of its hypotheses. No uniform estimate on a product of two
parameter lines is assumed.

\begin{thm}[Proposed conditional separation bound]\label{pp:main}
Assume Hypothesis~\ref{pp:height}. Let \(v,w\in\{3,4\}\), and
\(t,u\) be admissible rational parameters. Suppose that
\(\Hom(P_{v,t},P_{w,u})\ne0\). With \(M=\max(H(t),H(u))\), at least
one of the following holds.
\begin{enumerate}
\item \(v=w\) and \(t=u\).
\item \(v=w=4\) and \(tu=1\).
\item \(M\le\max\{10^{1000},F^2\}\).
\end{enumerate}
\end{thm}

The second alternative is geometric. For \(v=4\), the map
\(x\mapsto (x-s)/(s(x-1))\) sends the ordered marks
\((0,1,s,\infty)\) to \((1,\infty,0,1/s)\). The four orders in
the target read in this order are \(4,3,2,1\) modulo five, twice
the respective orders in the source. The quotient of the transformed
equation by \(f_{4,s}^2\) therefore has divisor divisible by five.
On the projective line over an algebraically closed field it is a
fifth power. This identifies the two covers, and their Jacobian
splittings below imply the existence of a nonzero homomorphism of
the surfaces. The third alternative leaves the points below the
bound to be classified.

\subsection{From a homomorphism to two comparable planes}

Fix \(\zeta=\exp(2\pi i/5)\), \(K=\Q(\zeta)\),
\(\mathcal O=\Z_5[\zeta]\), \(\lambda=\zeta-1\), and
\(L=\operatorname{Frac}(\mathcal O)\). Thus
\(\mathcal O/(\lambda)=\F_5\) and \(\nu_\lambda(5)=4\).
Write \(D\) for the action of \(y\mapsto\zeta y\) on the Jacobian
\(J\) of \eqref{pp:cover}, \(I\) for the involution and \(q\)
for the quotient map. The relations
\[
 1+D+D^2+D^3+D^4=0,\qquad IDI=D^{-1},\qquad
 q^*q_*=1+I,\qquad q_*q^*=2
\]
follow from the rational deck quotient and the two norm formulas.
In particular \(T=q_*Dq^*\) satisfies
\[
 q^*T=(D+D^{-1})q^*,\qquad T^2+T-1=0.
\]
This embeds \(E=\Q(\sqrt5)\) into \(\operatorname{End}^0(P_{v,t})\),
with \(\sqrt5\) acting as \(2T+1\).
The Tate module \(T_5J\) is free of rank two over \(\mathcal O\).
Indeed the cyclotomic polynomial annihilates \(D\), and the associated
rational module is two-dimensional over \(L\). The lattice is
torsion-free over the discrete valuation ring \(\mathcal O\).
After extension of the rational coefficients to \(L\), \(I\)
interchanges the \(k\) and \(-k\) deck characters. In their sum the
positive space is the graph of \(I\) on either summand. Projection
of this graph to one character therefore identifies the corresponding
\(E\)-plane of \(P_{v,t}\) with the deck plane on \(J\).
Also \(q^*P_{v,t}\) and \(Dq^*P_{v,t}\) span \(J\) up to isogeny,
since the graphs differ by distinct eigenvalues on opposite
characters. In particular \(J\sim P_{v,t}^2\).

\begin{lem}\label{pp:planes}
If the Hom group of Theorem~\ref{pp:main} is nonzero, the surfaces
are geometrically isogenous. Given one deck plane on the first
cover, some deck plane on the second cover gives an isomorphic
\(L\)-representation over a common finite extension of \(K\).
\end{lem}
\begin{proof}\label{proof:loc23}
A nonsimple surface with this real multiplication is isogenous to
the square of an elliptic curve. Otherwise complete reducibility
would give a product of two nonisogenous elliptic curves, and
projection to either factor would embed \(E\) into \(\Q\) or an
imaginary quadratic field, which is impossible in characteristic
zero. A nonzero homomorphism between the surfaces thus forces
an isogeny, either by simplicity or by sharing the same elliptic
isogeny factor.

Let \(\phi\) be an isogeny and \(h_1,h_2\) the two actions of
\(\sqrt5\). In the simple case one of the two rational maps
\[
 \phi_\pm=\phi\pm h_2\phi h_1/5
\]
is nonzero and hence invertible up to isogeny. Since
\(h_2\phi_\pm=\pm\phi_\pm h_1\), it identifies the required planes.
In the square case, transport both actions to the same elliptic
square. In \(M_2(B)\), where \(B\) is the rational endomorphism
field of the elliptic curve, the two actions are conjugate.
Indeed \(X^2-5\) is irreducible over \(B\) and the bases
\((z,h_i z)\) for nonzero \(z\in B^2\) give the same matrix.
All rational maps used here are defined over a common finite
extension, which proves the assertion.
\end{proof}

In particular, fix elements \(\sigma,\tau\) of the absolute Galois
group of \(K\) acting on both planes by unipotent matrices
\(1+N_\sigma,1+N_\tau\) with square-zero increments. The traces
\(\operatorname{tr}(N_\sigma N_\tau)\) on the two planes agree.
For positive integers \(m,n\) such that \(\sigma^m,\tau^n\)
lie in the subgroup in Lemma~\ref{pp:planes}, the corresponding
trace is \(mn\operatorname{tr}(N_\sigma N_\tau)\). Division by
\(mn\) proves the assertion over the original group. This avoids
any assumption that a geometric isogeny is already defined over
\(K\).

\subsection{Integral monodromy on the parameter line}

First regard \eqref{pp:cover} as a family on the \(s\)-line
punctured at \(0,1,\infty\). Use a real base point \(0<s_0<1\)
and standard positive loops about \(0,1\) with monodromies
\(M_0,M_1\). Choose the loop at infinity so its monodromy is
\((M_0M_1)^{-1}\), up to conjugacy. We use the comparison between
finite \'etale covers over \(\C\) and topological covers, applied
at each torsion level \cite[Exp.~XII, Theorem~5.1]{SGA1}, and the identification of the Tate module
of a complex Jacobian with integral homology tensored with \(\Z_5\).

\begin{lem}\label{pp:geometric}
On the \(\mathcal O\)-lattice of a chosen character \(k\),
\(k\in\{1,2,3,4\}\), write
\[
 M_0=1+\lambda A,\qquad M_1=1+\lambda B .
\]
Then \(A,B\in M_2(\mathcal O)\), \(M_0^5=1\), \(B^2=0\),
and
\begin{equation}\label{pp:AB}
 \operatorname{tr}(AB)\equiv-3v k^2\pmod\lambda .
\end{equation}
In type \(4\), \(M_\infty^5=1\). In type \(3\),
\(M_\infty=1+\lambda C\) with \(C^2=0\) and
\(\operatorname{tr}(BC)\) a unit.
\end{lem}
\begin{proof}\label{proof:loc24}
Let \(P_i\) be the four ramification points. Their differences
with a fixed one give three sections of \(J[1-D]\), each killed
by five by pullback of a function on the line. They have exactly
one relation modulo five. If a principal divisor is supported
there, the quotient of the deck translate of its function by the
function is constant. The function is therefore \(y^j g(x)\)
for some \(j\) and some rational \(g\), by the eigenspace
decomposition of the function field. The orders of \(g(x)\)
there are multiples of five, and \(y\) gives a nonzero relation.
Thus the subgroup generated has order 25, equal to the order of
\(J[1-D]\) by the free lattice description. It is constant.
Equivalently the geometric action modulo \(\lambda\) is trivial,
using \(\lambda^{-1}T_5J/T_5J\simeq T_5J/\lambda T_5J\).
The same argument applies to the conjugate lattices.

For the first character up to sign, use the differential \(dx/y\).
It is holomorphic by the orders at the four ramified points.
Integrate on the lift of \([0,s]\) minus its deck translate.
With \(x=sz\) the period is a nonzero constant times
\[
 s^{3/5}\int_0^1 z^{-2/5}(1-z)^{v/5-1}(1-sz)^{-v/5}\,dz .
\]
Euler's integral and the Gauss equation
\cite[(15.6.1) and (15.10.1)]{DLMF} give parameters
\((v/5,3/5,(v+3)/5)\) before multiplication by \(s^{3/5}\).
The integral diverges at \(s=1\) by monotone convergence.
Since the indicial roots there are both zero, the logarithmic
coefficient is nonzero. Continuation around 1 adds a nonzero
bounded solution, so the period and its continuation span the
two-dimensional solution space. The character homology plane
has dimension two and hence realizes this monodromy.
The exponents at zero before the scalar are \(0,1-(v+3)/5\).
At infinity they are \(v/5,3/5\), in the coordinate \(1/s\).
The spectra of \(M_0\) and \(M_0M_1\) are therefore
\[
 (\zeta^3,\zeta^{-v}),\qquad (\zeta^{3-v},1),
\]
up to simultaneous inversion. Passing to character \(k\) applies
\(\zeta\mapsto\zeta^k\), up to that same choice of sign.
The eigenvalues at zero are distinct, and so are those at infinity
in type \(4\). This proves the finite-order assertions.
The repeated eigenvalues at 1 and at infinity in type \(3\)
are both 1, giving the asserted square-zero relations.

As \(\operatorname{tr}(B)=0\), for a matching choice of sign of \(k\)
we get
\[
 \lambda^2\operatorname{tr}(AB)
  =\operatorname{tr}(M_0M_1)-\operatorname{tr}(M_0)
  =(1-\zeta^{3k})(1-\zeta^{-vk}).
\]
Expanding \(\zeta=1+\lambda\) proves \eqref{pp:AB}.
Finally \(C\equiv-A-B\bmod\lambda\) in type \(3\), since even
the conjugating geometric matrices are 1 modulo \(\lambda\).
Consequently \(\operatorname{tr}(BC)\equiv-\operatorname{tr}(BA)\)
is a unit.
\end{proof}

Now use the covering \(s=t^5\), with base point \(t_0=s_0^{1/5}>0\).
The geometric group of the punctured \(t\)-line has image modulo
\(\lambda^2\) contained in
\[
 \{1+\lambda rB:r\in\F_5\}.
\]
Indeed a word lifting to a loop has exponent sum at zero divisible
by five. Multiplication of the matrices modulo \(\lambda^2\)
adds their first-order parts. The assertion extends to profinite
closures. A positive loop at \(t=\zeta^i\) has image conjugate
by this group to \(M_0^i M_1 M_0^{-i}\), as is seen by lifting
\(i\) turns about zero and then a loop about 1. Reversing the
path multiplication convention changes \(i\) to \(-i\) throughout.
We fix one convention, and the trace formulas below are independent
of that global sign.

\subsection{Specialization with compatible inertia generators}

For each place \(\mathfrak p\mid p\ne5\) of \(K\), choose a
prolongation to \(\overline{\Q}\). At every place use the images of
the same global compatible roots
\(\zeta_{5^m}=\exp(2\pi i/5^m)\). Since \(K/\Q\) is unramified
at \(p\), \(p\) is a local uniformizer. Choose an inertia element
\(\sigma_{\mathfrak p}\) acting by
\[
 p^{1/5^m}\longmapsto \zeta_{5^m} p^{1/5^m}\qquad(m\ge1).
\]
The towers are totally ramified over the maximal unramified field
by Eisenstein, and the compatible actions exist by passage to the
inverse limit. We use exactly the same element for both parameters.

\begin{lem}\label{pp:local}
Identify the geometric fibre at \(t\) with the base fibre once by
a geometric path. Put \(N_{\mathfrak p}=\rho(\sigma_{\mathfrak p})-1\)
for the representation on a deck plane of \(C_{v,t}\).
\begin{enumerate}
\item If \(t\equiv\zeta^i\bmod\mathfrak p\), then
\begin{equation}\label{pp:localmatrix}
 N_{\mathfrak p}=e_p(t)\lambda P_{\mathfrak p}B P_{\mathfrak p}^{-1},
 \qquad
 P_{\mathfrak p}\equiv1+\lambda(iA+r_{\mathfrak p}B)
       \pmod{\lambda^2}
\end{equation}
for some \(r_{\mathfrak p}\in\F_5\) and the path convention above.
\item If \(v=3\) and \(p\mid b\), then
\(N_{\mathfrak p}=5\nu_p(b)\lambda C_{\mathfrak p}\)
where \(C_{\mathfrak p}\equiv C\bmod\lambda\) and
\(C_{\mathfrak p}^2=0\).
\item In all other cases \(N_{\mathfrak p}=0\).
\end{enumerate}
\end{lem}
\begin{proof}\label{proof:loc25}
Let \(R_0\) be the valuation ring of the completion \(F_0\) of
the maximal unramified extension of \(K_{\mathfrak p}\).
Work over \(R_0[[z]]\) at the relevant mark, with
\(z=t-\zeta^i\), \(z=1/t\), or \(z=t\) at zero. Here the letter
\(t\) also denotes the coordinate before evaluation on the section.
The normalized family is smooth proper where the four branch
sections are disjoint and \(5\) is invertible. Indeed near a mark
of order \(j\) prime to five one can remove a unit by an \'etale
extension, then normalize \(Y^5=x^j\) by taking \(x\) equal to a
fifth power of a parameter. Away from the marks the map is \'etale.
Consequently the frame cover of the \(5^n\)-torsion of the
Jacobian is finite \'etale over \(R_0[[z]][1/z]\).
This uses the degree-five cover throughout, including in residue
characteristic two.

At the horizontal prime \((z)\) the inertia image has order a
power of five by Lemma~\ref{pp:geometric} and the pullback to the
\(t\)-line. Choose \(m\) so that \(5^m\) kills that finite-level
inertia. Base change by \(z=w^{5^m}\) and normalize over
\(R_0[[w]]\). This ring is excellent, regular and strictly
henselian. The normalization is finite, is unramified at \((w)\)
by Abhyankar's lemma, and is already \'etale at all other
height-one primes. Purity of the branch locus therefore makes
it \'etale everywhere, hence split \cite[Tags 0BRM, 0BMB and 0EYG]{StacksTrace}. Thus the original action
factors through this cyclic Kummer cover.

We explain why the conjugation used in transporting its generator
is geometric. The punctured generic scheme and the Kummer cover
remain connected over \(\overline F_0\). For each finite
\(F'/F_0\) with valuation ring \(R'\), finite freeness over \(R_0\)
identifies the base-changed rings with
\[
 R'[[z]][1/(pz)]\quad\hbox{and}\quad R'[[w]][1/(pw)] .
\]
Both are domains and their directed unions remain domains.
The evaluated section \(z=z(t)\) is defined since its value has
positive valuation. In this connected geometric scheme choose
a geometric \'etale path from that section to a horizontal
punctured-disc point, defined by the inclusion into
\(\overline F_0((z))\) and an algebraic closure. The action on a
root of \(z\) at this point is the horizontal geometric inertia
action. The path identifies the two Kummer fibres equivariantly
for the constant deck group, so no automorphism of that group
enters the identification. Via the embedding of \(\overline{\Q}\)
in \(\overline F_0\) fixed by the chosen prolongation, the path
restricts to a geometric path for the global punctured line.
On the horizontal disc it restricts to the chosen generator over
\(\overline{\Q}((z))\) since the images of all \(\zeta_{5^m}\)
were fixed. Relative to the original identification of the
fibre at \(t\), changing paths can therefore only conjugate by
the geometric group of the \(t\)-line. Equivalently one may
make this comparison at each finite level and use compactness
of the geometric image to choose a conjugator at all levels.

For \(z(t)=p^e\epsilon\), the unit \(\epsilon\) has compatible
\(5^m\)-th roots in \(R_0\) by Hensel's lemma. Hence the element
acting on the roots of \(p\) as specified above acts on the
roots of \(z(t)\) by \(\zeta_{5^m}^{\,e}\). We first choose
this element over \(F_0\) and restrict it to the chosen copy of
\(\overline{\Q}\). This restriction belongs to global inertia
at the fixed prolongation. Thus the same element realizes the
\(e\)-th power of horizontal inertia for every section under
consideration. There is no independent unit multiplying \(e\)
at another mark.

At a fifth root the factors \(t-\zeta^j\) for \(j\ne i\) are
units, so \(e=e_p(t)\). The geometric group calculation following
Lemma~\ref{pp:geometric} now gives \eqref{pp:localmatrix}.
At a pole one goes around infinity on the \(s\)-line five times,
and \(e=\nu_p(b)\). The fifth power of \(1+\lambda C\) is
\(1+5\lambda C\), and all conjugators involved are 1 modulo
\(\lambda\). At zero and at a pole of type 4 the fifth power
is trivial. Elsewhere smooth proper base change gives trivial
inertia. This proves the three assertions.
\end{proof}

\subsection{Recovering the indices and the multiplicities}

Call a place over \(p\ne5\) a root contact of index \(i\in\F_5\)
if \(t\equiv\zeta^i\bmod\mathfrak p\). We count a pole only in
type \(3\). For two root contacts at \(\mathfrak p,\mathfrak q\)
above \(p,q\), respectively, write \(i,j\) for their indices.
The rational primes are allowed to agree. Then
\begin{equation}\label{pp:trace}
 \frac{\operatorname{tr}(N_{\mathfrak p}N_{\mathfrak q})}
 {e_p(t)e_q(t)\lambda^4}
 \equiv -(3v)^2(i-j)^2\pmod\lambda .
\end{equation}
Indeed, if \(P=P_{\mathfrak p}^{-1}P_{\mathfrak q}\), the trace
after removing \(e_p(t)e_q(t)\lambda^2\) equals
\[
 \operatorname{tr}(BPBP^{-1})
       =-\operatorname{tr}(BP)^2/\det P .
\]
The identity follows from \(BPB=\operatorname{tr}(BP)B\) for a
rank-one matrix \(B\), and
\((\det P)P^{-1}=(\operatorname{tr}P)1-P\). By
\eqref{pp:localmatrix},
\[
 \operatorname{tr}(BP)\equiv
   \lambda(j-i)\operatorname{tr}(BA)\pmod{\lambda^2}.
\]
Use \eqref{pp:AB}, \(\det P\equiv1\bmod\lambda\) and
\(k^4\equiv1\bmod5\) to get \eqref{pp:trace}. The residue is
therefore independent of the matched deck character. For a root
contact and a pole, the valuation of the trace is exactly
\begin{equation}\label{pp:pole}
 6+4\nu_5\bigl(e_p(t)\nu_q(b)\bigr)
\end{equation}
by the unit \(\operatorname{tr}(BC)\). For two poles it is at
least 10, and for an unramified factor it is infinite.

\subsection{Three inertia operators and individual simplicity}
\label{sec:three}
An odd product retains information lost by the square of a
trace pairing. This gives a statement with no restriction on
the contact multiplicity. In particular we do not need a
prime at which the order of contact is prime to five.

\begin{prop}\label{pp:single}
For every $t\in\U(\Q)$ other than $-1$, both $P_{3,t}$ and
$P_{4,t}$ are geometrically simple, with rational endomorphism
algebra $E$. In either family the integral endomorphism ring is
$\mathcal O_E$. For every $t\in\U(\Q)$ one has
\[
 \Hom(P_{3,t},P_{4,t})=\Hom(P_{3,t},P_{4,1/t})=0 .
\]
Consequently $e=1$ in Corollary~\ref{thm:count}.
\end{prop}
\begin{proof}\label{proof:loc26}
Write $t=a/b\ne-1$. By Lemma~\ref{lem:rat} there exists a prime
$p\ne5$ dividing $\Phi_5(a,b)$. Its four places in $K$ are
indexed by $i=1,2,3,4$ through $t\equiv\zeta^i$. They have the
same multiplicity $m=e_p(t)$ since $t$ is rational. Choose
three distinct indices $i,j,h$. Work throughout on one deck plane.
Use the three global elements of Lemma~\ref{pp:local},
writing $N_i=m\lambda P_i B P_i^{-1}$ and $L_{ij}=P_i^{-1}P_j$.
All products below use this one common identification. The
rank-one identity $BXB=\operatorname{tr}(BX)B$ gives exactly
\[
 \operatorname{tr}(N_i N_j N_h)
   =m^3\lambda^3\operatorname{tr}(BL_{ij})
                      \operatorname{tr}(BL_{jh})
                      \operatorname{tr}(BL_{hi}).
\]
Here $B$ is nonzero by \eqref{pp:AB}. Using $B^2=0$ in
\eqref{pp:localmatrix} gives
$\operatorname{tr}(BL_{ij})\equiv
\lambda(j-i)\operatorname{tr}(BA)\bmod\lambda^2$.
Consequently
\[
 \frac{\operatorname{tr}(N_iN_jN_h)}{m^3\lambda^6}
 \equiv(-3v k^2)^3(j-i)(h-j)(i-h)\not\equiv0\pmod\lambda .
\]
Thus the trace has valuation $6+12\nu_5(m)$.
No nonzero element of $\Q_5$ has this valuation, since
$\nu_\lambda(5)=4$.

If the surface were nonsimple, Lemma~\ref{lem:rat} would make
it an elliptic square up to isogeny, with endomorphism algebra
$M_2(\Q)$. Over a finite extension realizing that isogeny and
the endomorphisms, its rational Tate module would be
$V_5(E_0)\otimes_{\Q_5}\Q_5^2$ for an elliptic curve $E_0$.
The Galois action is on the first factor and $E$ acts on the
second. Indeed the matrix algebra acts on the multiplicity
factor, and its restriction to $E$ is the regular rank-one
$E$-module. After extending scalars to $L$, either $E$-plane
has the action on $V_5(E_0)$ extended from $\Q_5$.
Take positive powers $d_i,d_j,d_h$ of the three Galois elements
which belong to that finite-index subgroup. On the plane their
increments are $d_iN_i,d_jN_j,d_hN_h$, respectively, since each
increment squares to zero. Their product has trace in $\Q_5$.
Dividing by $d_id_jd_h$ contradicts the valuation above.
This proves simplicity. Lemma~\ref{lem:rat} and the integral
$\mathcal O_E$-action of Section~\ref{sec:inv} give both assertions
on endomorphisms.

For types $3$ and $4$ at the same parameter,
Lemma~\ref{pp:planes} would equate a trace of two increments
over distinct places at $p$. Divide by $m^2\lambda^4$ in the
common field, even if $5\mid m$. Equation~\eqref{pp:trace}
would then give $3^2=4^2$ in $\F_5$, which is false.
Inversion changes both indices to their negatives, preserving
their squared difference and $m$. Alternatively use
Proposition~\ref{prop:rec}. At $-1$ the two surfaces have
different simplicity types by Theorem~\ref{thm:minus}.
\end{proof}

\subsection{Recovering the contact indices of a second parameter}
\begin{prop}\label{pp:congruence}
Suppose \(\Hom(P_{v,t},P_{w,u})\ne0\). Suppose also that for one
parameter, say \(t=a/b\), some \(p_0\ne2,5\) divides
\(\Phi_5(a,b)=(a^5-b^5)/(a-b)\) and either \(5\nmid e_{p_0}(t)\) or
\(u=c/d\) in lowest terms satisfies \(p_0\mid\Phi_5(c,d)\).
In the latter case the two contact multiplicities may both be multiples of five.
Then the two sets of root contacts agree, and the two sets of
counted poles agree separately, at every finite place away from
five. In particular \(R(t)=R(u)=R\). There are
\(\gamma,r\in\F_5^\times\) such that
\begin{equation}\label{pp:constraint}
 u\equiv t^\gamma\bmod p,\qquad
 e_p(u)\equiv r e_p(t)\bmod5\quad(p\mid R),\qquad
 r^2\gamma^2=(v/w)^2\quad\text{in }\F_5.
\end{equation}
An integer lifting \(\gamma\) can be chosen arbitrarily in
the first congruence.
\end{prop}
\begin{proof}\label{proof:loc27}
Modulo \(p_0\), \(t\) has order exactly five. In fact a common
prime divisor of \(a-b\) and \(\Phi_5(a,b)\) must divide
\(5b^4\), and \(a,b\) are coprime. Hence \(p_0\equiv1\bmod5\)
and \(p_0\) splits completely in \(K\). Label its four places
\(\mathfrak a_j\) by the root indices of \(t\), which run through
\(j=1,2,3,4\) since the reductions of \(\zeta\) run through the
four primitive roots. Set $h_0=\nu_5(e_{p_0}(t))$. By
\eqref{pp:trace} each of the six traces of distinct pairs has
valuation exactly $4+8h_0$. By Lemma~\ref{pp:planes} and the trace
comparison following it, the same holds for $u$. If $h_0=0$,
\eqref{pp:pole} and the bounds for two poles or an unramified
factor exclude all cases except roots with distinct indices and
multiplicities prime to five. If $h_0>0$, the extra hypothesis
already gives distinct primitive indices for $u$. Applying
\eqref{pp:trace} to $u$ then yields
$\nu_5(e_{p_0}(u))=h_0$ as well. In either case the rational
residue of $u$ is a primitive fifth root, hence the $\gamma$-th
power of that of $t$ for a fixed $\gamma\in\F_5^\times$.
Its index at $\mathfrak a_j$ is $\gamma j$.

For any \(\mathfrak p\) above \(p\ne5\) consider the four values
\(\nu_\lambda\operatorname{tr}(N_{\mathfrak p}N_{\mathfrak a_j})\).
After subtracting $4h_0$, their minimum on the first side is
\[
 \begin{cases}
 4+4\nu_5(e_p(t))&\text{at a root contact},\\
 6+4\nu_5(\nu_p(b))&\text{at a counted pole},\\
 +\infty&\text{otherwise}.
 \end{cases}
\]
For the first line at least three indices differ from the given
one, so equality follows from \eqref{pp:trace}. The three
possibilities are disjoint by their residues modulo four or
by finiteness. This proves the two assertions on sets of places,
including those above 2. At a root contact the missing index
among the minimizers is the given index \(i\) if \(i\ne0\).
If all four values are minimal the contact has index zero.
Applying the same test to \(u\) shows that its index is
\(\gamma i\), and the equal minima give
\[
 h=\nu_5(e_p(t))=\nu_5(e_p(u)).
\]

Write $m_0=e_{p_0}(t)/5^{h_0}$, $m'_0=e_{p_0}(u)/5^{h_0}$ and
$r=m'_0/m_0\bmod5$. Compare the traces for two distinct places
over $p_0$ after dividing by $5^{2h_0}\lambda^4$.
The common index difference is nonzero modulo five before
multiplication by $\gamma$. Cancelling its square and $m_0^2$
in \eqref{pp:trace} gives $v^2=w^2\gamma^2r^2$. Next compare
$\mathfrak p$ with any $\mathfrak a_j$ having $j\ne i$.
After division by $5^{h+h_0}\lambda^4$ the nonzero residues satisfy
\[
 v^2\,\frac{e_p(t)}{5^h}m_0
 \equiv w^2\gamma^2\,\frac{e_p(u)}{5^h}m'_0\pmod5.
\]
Cancelling the units shows that $e_p(u)/5^h\equiv
r e_p(t)/5^h\bmod5$, which implies the required multiplicity
congruence. At a contact both \(u\) and \(t\) are rational
\(p\)-adic units, so equality of their residues up to the
power \(\gamma\) in the residue field of \(\mathfrak p\) gives
the congruence in \(\F_p\) itself.
\end{proof}

\subsection{The two quadratic residue maps}

\begin{lem}[Elimination of the two quadratic residue maps]\label{pp:quad}
Assume Hypothesis~\ref{pp:height} with $0<\delta\le 1/14$.
Suppose $t,u\in\Q\setminus\{0,1\}$, of heights $X,Y$, satisfy
$R(t)=R(u)=R$. For every $p\mid R$ suppose
\[
 u\equiv t^\gamma\pmod p,\qquad
 e_p(u)\equiv r e_p(t)\pmod5
\]
with the same $\gamma\in\{2,-2\}$ and $r\in\F_5^\times$ at all these primes.
Suppose either that one of the original denominators is a power of
five, including $1$, or that $r^2=4$ in $\F_5$.
Then $M=\max(X,Y)\le\max(10^{1000},F^2)$.
\end{lem}
\begin{proof}\label{proof:loc28}
Suppose the bound fails. For the larger parameter the radical
estimate and $|ab|\le H(a/b)^2$ give
\[
 R>M^{3-5\delta}/10\ge M^{37/14}/10>2M^{5/2}.
\]
Both heights exceed $F$, since $R\le2\min(X,Y)^5$ and $M>F^2$.
Interchanging the variables replaces $(\gamma,r)$ by their
inverses modulo five. Replacing either variable by its reciprocal
reverses the sign of $\gamma$ while preserving the heights, the
radicals and every $e_p$. These operations act solely on the
displayed congruences. In particular we need no isogeny between
a surface of type $3$ and the one at its reciprocal parameter.

First suppose the denominator of the first original label is a
power of five, interchanging the labels beforehand if necessary.
In this ordering the radical of $ab(a^5-b^5)$ is at most $50XR$,
since $\operatorname{rad}(b)\le5$.
Thus $X<(50R)^{14/51}$ and $Y<(10R)^{14/37}$.
Invert the second variable if necessary to arrange $\gamma=2$,
and write $t=a/b$, $u=c/d$ in lowest terms with positive
denominators. Then $R\mid a^2d-b^2c$. If this determinant vanishes,
$Y=X^2$ and $R\le 2M^{5/2}$, a contradiction. Otherwise
\[
 R\le 2X^2Y<2(50R)^{28/51}(10R)^{14/37}<100 R^{93/100},
\]
contrary to $R>2M^{5/2}$.

It remains to treat $r^2=4$. Interchange the labels to get $r=2$
if needed, and then invert one variable if necessary to get
$\gamma=2$. With these conventions let
\[
 S=\prod_{\substack{p\mid R\\e_p(u)\ge2}}p,\qquad T=R/S .
\]
At $p\mid T$ we have $2e_p(t)\equiv1\pmod5$, so $e_p(t)\ge3$.
Consequently $ST^3\le2X^5$ and
\begin{equation}\label{pp:S}
 S\ge R^{3/2}/(\sqrt2 M^{5/2}).
\end{equation}

We need two polynomials with high orders of vanishing at the five
pairs $(\xi,\xi^2)$, where $\xi^5=1$. We use
\[
\begin{aligned}
 L(x,y)={}&x^5y^5-2x^5+5x^4y^3-10x^3y^6+10x^2y^4\\
           &{}+5xy^7-10xy^2-3y^5+4,\\
 L^*(x,y)={}&x^5y^7 L(1/x,1/y).
\end{aligned}
\]
For $P=L,L^*$ the coefficient of $z^i$ in $P(1+z,1+w)$
is divisible by $w^{m_i}$, with
\[
\begin{array}{c|rrrrrr}
 i&0&1&2&3&4&5\\ \hline
 m_i&4&2&2&1&1&0
\end{array}
\]
Indeed for $L$ the coefficients of $z^0,\ldots,z^4$ in
$L(1+z,y)$, in that order, are
\[
\begin{aligned}
 &2-10y^2+5y^3+10y^4-2y^5-10y^6+5y^7,\\
 &-10-10y^2+20y^3+20y^4+5y^5-30y^6+5y^7,\\
 &-20+30y^3+10y^4+10y^5-30y^6,\\
 &-20+20y^3+10y^5-10y^6,\qquad -10+5y^3+5y^5 .
\end{aligned}
\]
Substitution of $y=1+w$ gives the table. Equivalently, every
monomial $z^i w^j$ occurring satisfies $i+2j\ge5$ and $3i+j\ge4$.
These inequalities persist under the substitutions
$z\mapsto-z/(1+z)$ and $w\mapsto-w/(1+w)$ and multiplication
by $(1+z)^5(1+w)^7$ in the formal power series ring. This gives
the assertion for $L^*$.
Also $P(\xi x,\xi^2y)=\xi^hP(x,y)$ with $h=0,4$ for $L,L^*$,
respectively, as is seen term by term.

For $p\mid R$ lift $t\bmod p$ to $\xi\in\Z_p$ with $\xi^5=1$.
The lift exists and is unique because $p\ne5$. Since $t,u$ are
units, the valuations of $t/\xi-1$ and $u/\xi^2-1$ are precisely
$e_p(t),e_p(u)$. They are at least $(1,2)$ for $p\mid S$ and
at least $(3,1)$ for $p\mid T$. Hence
\[
 S^5 T^4=R^4 S\quad\text{divides}\quad b^5 d^7 P(t,u)
 \qquad(P=L,L^*).
\]

For completeness, the two polynomials cannot vanish simultaneously
when $u^5\ne1$. In fact their resultant in $x$ is
\[
 \operatorname{Res}_x(L,L^*)=-1600000(y^5-1)^{14}.
\]
To verify this, use the Sylvester determinant with five shifted
rows for each polynomial, of degree at most $70$ in $y$.
At any $y=\xi^2$ translate $x$ by $\xi$, which preserves
the resultant. The coefficient in degree $i$ then vanishes
to order at least $m_i$ in $y-\xi^2$ by the scaling just proved.
In a determinant term the ten selected degrees sum to
$0+\cdots+9-2(0+\cdots+4)=25$. One of them must be zero to
occupy the column of constant terms.
As $m_i\ge(5-i)/2$, with an extra $3/2$ at $i=0$, each term
vanishes to order at least $(50-25)/2+3/2=14$.
The five roots thus account for the full degree bound.
At $y=0$ the polynomials become $4-2x^5$ and $5x^4$.
With the original degree bounds the determinant is
$(-2)^5 5^5\cdot2^4=-1600000$, giving the claimed formula.

At least one of the two integers is therefore nonzero. Both are
bounded in absolute value by $50X^5Y^7\le 50M^{12}$, by the sum
of the absolute coefficients. Using~\eqref{pp:S} yields
\[
 R^{11/2}\le 50\sqrt2\, M^{29/2},\qquad
 M^{2-55\delta/2}<50\sqrt2\,10^{11/2}.
\]
The exponent is at least $1/28$, which contradicts $M>10^{1000}$.
\end{proof}

\subsection{The reciprocal pair of type three}

\begin{lem}\label{pp:five}
If \(\nu_5(t)\ne0\), the surfaces \(P_{3,t}\) and \(P_{3,1/t}\)
are not geometrically isogenous.
\end{lem}
\begin{proof}\label{proof:loc29}
By interchanging the two labels assume \(m=\nu_5(s)\ge5\).
The cover itself has a hyperelliptic model
\begin{equation}\label{pp:hyper}
  Y^2=z^{10}+(2-4/s)z^5+1 .
\end{equation}
Indeed the functions \(U=y/(1-x)\) and
\(V=x(s-x)/(s(1-x))\) satisfy \(U^5=V^2\).
Set \(z=V/U^2\), so \(z^2=U,\ z^5=V\).
The equation for \(x\) becomes
\(x^2-s(1+z^5)x+sz^5=0\), giving \eqref{pp:hyper}
with \(Y=2x/s-(1+z^5)\). Conversely these formulas recover
\(x,y\) rationally. The ten branch points are the fifth roots
of the two roots of
\[
 Z^2+(2-4/s)Z+1=0 .
\]
They are distinct because the discriminant is \(16(1-s)/s^2\).

We work over a finite extension splitting the branch points and
allow further extensions for semistable reduction. For
\(\nu_5(s)=m>0\), the two roots have valuations \(m,-m\) by
their product and sum. The two groups of five marks have
within-group difference valuations \(m/5+1/4\) and
\(-m/5+1/4\), respectively, since every nontrivial fifth
root of unity differs from 1 by valuation \(1/4\).
Cross-group differences have valuation \(-m/5\).
After rescaling by a mark of valuation \(-m/5\), precisely two
residue classes occur. In each class, translating by one mark
and dividing by a difference within that class makes all five
residues distinct. Thus separating the marked sections by blowups
and contracting components with fewer than three special points
gives two components with five marks each and one joining node.
The initial component has only two outgoing branches and is
contracted.

For the reciprocal parameter the quadratic is
\((Z+1)^2=4sZ\). Both roots are units. They differ from \(-1\)
and from one another by valuation \(m/2\), the last equality
following from the discriminant \(16s(s-1)\).
Write these roots as \(-h_1,-h_2\), with \(h_i\) near 1.
On the disc of valuation \(>1/4\) the 5-adic logarithm and
exponential preserve valuations of increments from 1 and 0,
respectively, by their power series. Hence the fifth roots
\(-\exp((\log h_i)/5)\) have difference of valuation
\(m/2-1>1/4\), as follows by taking their ratio.
Multiplication by \(\zeta^j\) gives five pairs with any
inter-pair difference of valuation \(1/4\). Translating and
rescaling at depth \(1/4\) gives five distinct residues, and
at depth \(m/2-1\) the members of each pair separate.
The stable marked line consequently has a central component with
five tails, each carrying two marks.

We detail the passage to the double cover. After further base change,
make component orders of the defining function even and node
thicknesses even. At a node separating \(j\) marks on one side,
the order on a local branch modulo two is \(j\bmod2\). Indeed,
on the generic annulus separating that group, each linear factor
for an inside mark is a local coordinate times a unit, and all
outside factors contribute constants times units. The pole of order
ten makes no contribution modulo two. Equivalently one obtains
the same parity by summing the orders of the marks on the attached
subtree. At the strict local chart \(ab=\pi^{2h}\), after removal
of squares and a unit admitting a square root, the cover thus has
equation \(W^2=a^{j\bmod2}\). In the odd case the normal chart is
\(AB=\pi^h,\ a=A^2,\ b=B^2\). In the even case there are two
copies of the original chart. At a mark the order is odd. This
describes tame normalization in residue characteristic five.
Resolving thickness subdivides edges and does not change the
first Betti number of the graph.

For the two groups of five the node ramifies. Both component
covers are connected, so the graph is a tree. For the five pairs
all nodes are unramified. Each tail has connected double cover
branched at its two marks, and the central line has split double
cover, since the projective line over the algebraic closure has
no connected unramified double cover. Each tail meets each of
the two central components once. The graph now has first Betti
number \(10-7+1=4\).

The toric rank of the semistable Jacobian is this first Betti
number (Bosch--L\"utkebohmert--Raynaud, \emph{N\'eron Models},
Chapter 9). Indeed the gluing parameters of degree-zero line
bundles contribute one multiplicative parameter per edge,
modulo vertex scalings with the common scalar acting trivially.
The potential toric rank is isogeny invariant, by extending an
isogeny and an inverse up to multiplication to N\'eron models
over a common semistable field and taking rational cocharacters.
The two full Jacobians therefore cannot be isogenous. Since
each is isogenous to the square of its surface, this proves the
lemma.
\end{proof}

\subsection{Proof at deficit at most $1/14$}

\begin{proof}[Proof of Theorem~\ref{pp:main}]\label{proof:loc30}
Assume \(M>\max(10^{1000},F^2)\) and interchange the two
surfaces if necessary to have \(H(t)=M\).
By \eqref{pp:abc}, using
\(\operatorname{rad}(ab(a^5-b^5))\le10M^2R(t)\), we have
\[
 R(t)>M^{3-5\delta}/10\ge M^{37/14}/10>2M^{5/2}.
\]
There must exist a prime \(p_0\) as in
Proposition~\ref{pp:congruence}. Otherwise every prime away
from 2 and 5 dividing \(\Phi_5(a,b)\) has exponent at least
five in that factor, since it does not divide \(a-b\). Thus
\[
 R(t)\le |a-b|\,|\Phi_5(a,b)|^{1/5}
          \le 2M(5M^4)^{1/5},
\]
a contradiction. We may apply \eqref{pp:constraint}.

If \(\gamma=\pm2\bmod5\) and the types agree, then
\(r^2=\gamma^{-2}=4\) in \(\F_5\).
If the types differ, the type \(4\) side has no counted poles,
so every prime divisor of the original denominator of the type
\(3\) side must be five. In either case Lemma~\ref{pp:quad}
contradicts the assumed lower bound on \(M\).

It remains that \(\gamma=\pm1\). Write \(u=c/d\) in lowest
terms. The integer \(R=R(t)=R(u)\) divides \(ad-bc\) when
\(\gamma=1\) and \(ac-bd\) when \(\gamma=-1\). Each determinant
has absolute value at most \(2M^2<R\), so \(u=t\) or \(u=1/t\),
respectively. In both cases the multiplicities at \(p_0\) agree
and are units modulo five. Thus \(r=1\) and \(v^2=w^2\bmod5\),
forcing \(v=w\) since \(3^2\not\equiv4^2\bmod5\).
For a reciprocal pair in type \(3\), equality of the counted
poles means that \(a\) and \(b\) have the same prime divisors
away from five. Coprimality forces \(t=\pm5^j\) for some
\(j\in\Z\). If \(j\ne0\), Lemma~\ref{pp:five} and
Lemma~\ref{pp:planes} exclude the pair. If \(j=0\), admissibility
leaves only \(t=-1=1/t\). This gives exactly the two alternatives
claimed above the bound.
\end{proof}

\begin{rem}
The argument concerns geometric homomorphisms of the indicated
surfaces over rational labels. The trace identity compares the
positions of inertia operators at different places inside a
common representation. Equality of toric supports by itself
does not supply that identity. The height bound leaves open
the actual enumeration of exceptional pairs.
There is a useful unconditional exclusion here as well.
For $P_{3,t}$ and $P_{3,1/t}$, equality of the toric sets in
Lemma~\ref{lem:tor} forces $a,b$ to be signed powers of five,
since $ab$ is prime to $a^5-b^5$. Lemma~\ref{pp:five} then
excludes every distinct reciprocal pair of type $3$.
\end{rem}

\subsection{A square class of local monodromy and a larger deficit}
\label{pp:strength}

In this subsection replace the upper bound $1/14$ on $\delta$ in
Hypothesis~\ref{pp:height} by $4/35$, keeping exactly the same
inequality~\eqref{pp:abc}. A second invariant of the inertia
operators permits this change. It only requires comparing two
contact primes at a time.

\begin{lem}[Relative contact multiplicities]\label{pp:sqclass}
Suppose that a nonzero geometric homomorphism exists, and that
$p,q$ are distinct primes dividing both $R(t)$ and $R(u)$.
For every prime $\ell\equiv1\pmod5$ outside $\{p,q\}$ one has
\[
 \frac{e_p(u)e_q(t)}{e_p(t)e_q(u)}
       \in (\Q_\ell^\times)^2.
\]
Over $\Q$ this ratio belongs to $(\Q^\times)^2\cup5(\Q^\times)^2$.
Under either hypothesis on $p_0$ in Proposition~\ref{pp:congruence} it belongs to $(\Q^\times)^2$.
In particular the two multiplicity pairs
$(e_p(t),e_p(u))=(1,2)$ and $(e_q(t),e_q(u))=(3,1)$
cannot occur together.
\end{lem}
\begin{proof}\label{proof:loc31}
The prime $\ell$ splits completely in $K$. Fix an embedding
$K\hookrightarrow\Q_\ell$ and work with a deck plane over
$\Q_\ell$ on each side. The proof of Lemma~\ref{pp:planes}
gives a simultaneous isomorphism of the two chosen representations
over a common finite extension after matching the deck characters.
Indeed the isogeny used there intertwines the two actions of
$E$ up to an automorphism and is independent of the coefficient
prime.

For a nonzero square-zero operator $N$ on a based plane over
$\Q_\ell$, write $c(N)$ for the square class of $\det(x,Nx)$,
where $Nx\ne0$. The determinant is nonzero since
$\ker N=\operatorname{im}N$. Every other such vector is
$ax+bNx$ with $a\ne0$, multiplying the determinant by $a^2$.
Thus
\[
 c(a PNP^{-1})=a\det(P)c(N)\quad
       \text{in }\Q_\ell^\times/(\Q_\ell^\times)^2
       \qquad(a\ne0).
\]

Use one basis of the character plane on the parameter line and
one path to the given fibre. The characteristic-zero spectra
in Lemma~\ref{pp:geometric} apply over $\Q_\ell$ by comparison
of the integral homology local system modulo $\ell^n$ and the
$\ell^n$-torsion of the Jacobian. In particular $M_1-1$ is
nonzero and square-zero, and all geometric monodromy determinants
are fifth roots of unity. The latter assertion follows from
$\det M_1=1$ and $(\det M_0)^5=1$ on the two topological
generators and then by closure. Each of these determinants is a
square.

At a place above $p$ choose the same inertia generator for the two
parameters using compatible $\ell$-power roots of $p$. The proof
of Lemma~\ref{pp:local} applies at this contact with $5^n$-torsion
replaced by $\ell^n$-torsion, and with $z=w^{\ell^m}$. Indeed
$p$ is different from both $5$ and $\ell$, and the horizontal
monodromy $M_1$ is unipotent, of $\ell$-power order at finite level
because $(M_1-1)^2=0$. No assertion modulo $\lambda$ is needed.
Thus the increment on the first plane is geometrically conjugate
on the $s$-line to $e_p(t)(M_1-1)$, hence has class
$e_p(t)c(M_1-1)$. The analogous formula holds at $q$ and on the
other plane, with a possibly different fixed class on the other
plane. If the isomorphism of the two planes is defined only over
a finite extension, take a power of the inertia element in the
common subgroup. This multiplies both increments by the same
positive integer. Cancelling it shows that the original
increments on the two planes are conjugate by the same fixed
isomorphism at $p$ and at $q$. Its determinant cancels upon
taking the ratio of the two square classes. This proves the
formula.

Write $D=e_p(u)e_q(t)/(e_p(t)e_q(u))$. If $\sqrt D\notin K$,
the extension $K(\sqrt D)/\Q$ is Galois, and an element acting
trivially on $K$ and nontrivially on $\sqrt D$ exists. The
Chebotarev density theorem applied to its conjugacy class gives
infinitely many primes splitting in $K$ but inert in
$\Q(\sqrt D)$. Such primes have $\ell\equiv1\pmod5$ and can be
taken outside $2pq$ and the support of $D$. This contradicts the
local square property. Hence $\sqrt D\in K$. The cyclic quartic
field $K=\Q(\zeta)$ has unique quadratic subfield $E=\Q(\sqrt5)$.
Thus $D$ is a square or five times a square in $\Q$. Under
Proposition~\ref{pp:congruence}, equality of the two $5$-adic
valuations at every contact makes $\nu_5(D)=0$, excluding the
second possibility. Finally the indicated multiplicity pairs
give $D=6$, which satisfies neither condition.
\end{proof}

\paragraph{An integer test for a whole list of contacts.}
Under Proposition~\ref{pp:congruence}, there is a single positive
squarefree integer $d_0$, prime to five, such that
\[
       e_p(t)e_p(u)=d_0 b_p^2,\qquad b_p\in\Z_{>0}
            \quad(p\mid R).
\]
Indeed take the squarefree part at $p_0$ and use the preceding
lemma, since dividing a product by the ratio changes the square
class by a square. Its valuation at five is even. In particular
\[
 R^{\lceil2\sqrt{d_0}\rceil}\ \le\
 \prod_{p\mid R}p^{e_p(t)+e_p(u)}
 \le |a^5-b^5|\,|c^5-d^5|\le4 M^{10}.
\]
The first inequality is the arithmetic-geometric mean inequality
applied separately at each prime and rounded up to an integer.
Thus $d_0\ge7$ already forces $R\le4^{1/6}M^{5/3}$.
This test requires no height inequality.

\begin{prop}[Larger allowable deficit]\label{pp:j9}
Under the modified hypothesis of this subsection,
Theorem~\ref{pp:main} holds with the same upper bound
$\max\{10^{1000},F^2\}$ in its third alternative.
\end{prop}
\begin{proof}\label{proof:loc32}
Suppose this bound fails. The larger parameter gives
$R(t)>M^{17/7}/10$ after ordering it first.
The argument producing the four reference places still applies
since $2M(5M^4)^{1/5}< M^{17/7}/10$. The comparison of inertia
operators is unchanged. Thus $R=R(t)=R(u)$ and the simultaneous
congruences of the main proof hold. The argument for
$\gamma=\pm1$ only requires $R>2M^2$, which is satisfied.
We treat $\gamma=\pm2$. After each change of variables write
$t=a/b$ and $u=c/d$ in lowest terms with positive denominators.

In the mixed case order the type $3$ label first. As in the main
proof its denominator is a power of five. Write $X,Y$ for the heights in this order.
After inverting the second label if necessary, $R\mid a^2d-b^2c$.
Here a zero determinant can be excluded without a height comparison.
Indeed $u=t^2$ would require $X=M^{1/2}$ and $t\ne-1$,
and would give a new
prime of contact at $u$. To see this, the odd integer
\[
 \Phi_5(-a,b)=\frac{a^5+b^5}{a+b}\ge X^4/2>5
\]
has valuation at five at most one. The lower bound follows either
from positivity of the five monomials when $a<0$, or from the
displayed quotient when $a>0$. The valuation follows by expanding
at $-a=b$ modulo $25$, since a factor of five requires
$-a\equiv b\pmod5$. An odd prime other than five dividing this
integer divides $a^5+b^5$ and cannot divide $a^5-b^5$. This
contradicts equality of radicals. Hence $R\le 2X^2Y$. If $X=M$
the denominator condition gives $R>M^{24/7}/50>2M^3$,
which is impossible. Thus $Y=M$ and
$X>M^{5/7}/\sqrt{20}>M^{1/2}>F$.
We can therefore apply the height inequality to both parameters,
obtaining $X<(50R)^{7/24}$ and $Y<(10R)^{7/17}$. This gives
\[
 R\le2X^2Y<2(50R)^{7/12}(10R)^{7/17}
         <100 R^{203/204},
\]
contrary to $R>M^{17/7}/10>10^{2400}$ since $100^{204}=10^{408}$.

For equal types use the same interchange and inversion as in
Lemma~\ref{pp:quad} to obtain $r=\gamma=2$ modulo five.
The square-class assertion of Lemma~\ref{pp:sqclass} is unchanged
by inversion of a parameter, which preserves each $e_p$, and by
exchange of parameters, which inverts the ratio. Write
$e=e_p(t)$ and $e'=e_p(u)$. At every $p\mid R$ the positive
integer $3e+e'$ is divisible by five. If $(1,2)$ never occurs,
then $3e+e'\ge10$ at every such prime, and
\[
 R^{10}\le |a^5-b^5|^3|c^5-d^5|\le16M^{20},
\]
which is impossible. Therefore $(1,2)$ occurs and $(3,1)$ is
excluded by Lemma~\ref{pp:sqclass}. In particular $e'=1$ implies
$e\ge8$ since $2e\equiv1\pmod5$.

Consider the polynomial
\[
\begin{aligned}
 J(x,y)={}&5x^7y^2-8x^6y^5-9x^6+15x^5y^3+5x^4y\\
           &{}-5x^3y^4-15x^2y^2+9xy^5+8x-5y^3.
\end{aligned}
\]
It satisfies $J(\xi x,\xi^2 y)=\xi J(x,y)$ for $\xi^5=1$ and
$J(1,y)=(y-1)^5$. For clarity, the coefficients of $z^i$ in
$J(1+z,y)$ for $1\le i\le4$ are
\[
\begin{aligned}
 &-(y-1)^2(39y^3+93y^2+72y+46),\\
 &-15(y-1)^2(8y^3+17y^2+16y+9),\\
 &-5(y-1)^2(32y^3+65y^2+68y+36),\\
 &-5(y-1)(24y^4+24y^3+9y^2-26y-27).
\end{aligned}
\]
Consequently every monomial $z^i w^j$ in $J(1+z,1+w)$ has
$i+2j\ge5$. For $p\mid R$ use the lift $\xi$ of $t\bmod p$
as in Lemma~\ref{pp:quad}, with $z=t/\xi-1$ and $w=u/\xi^2-1$.
If $e'\ge2$ this gives valuation at least five. If $e'=1$, then
$\nu_p(z)\ge8$ and the term $w^5$ has valuation exactly five,
strictly lower than every term involving $z$. Thus
\[
            R^5\mid b^7d^5 J(t,u),\qquad
            |b^7d^5 J(t,u)|\le84 M^{12}< R^5 ,
\]
where the strict bound uses $5\cdot17/7>12$ and $M>10^{1000}$.
Hence $J(t,u)=0$. The exact valuation just proved excludes every
prime with $e'=1$. Thus $S=R$ in the notation of
Lemma~\ref{pp:quad}. Its two polynomials $L,L^*$ now give
$R^5\le50M^{12}$, the final contradiction.
\end{proof}

\subsection{Thresholds for the ordinary radical}\label{sec:Witt}

For clarity define the numerical input $\mathcal A(U)$ for
coprime positive sums $A+B=C$ by
\[
 C\ge T_3(U)\quad\Longrightarrow\quad
 \operatorname{rad}(ABC)> C^{13/14}.
\]
This is a sufficient input for Hypothesis~\ref{pp:height}, with
$F=T_3(U)^{1/5}$ and $\delta=1/14$. In particular if
$U\ge 10$, Theorem~\ref{pp:main} gives
$M\le T_3(U)^{2/5}$ for every exceptional pair of rational labels.
The exponent $13/14$ comes from the two simultaneous local orders
in Lemma~\ref{pp:quad}. A bound for ordinary radicals is enough.
The earlier fourfold estimates of \cite[Theorem A and
Corollary 55.5]{Witt} motivate these calibrations. Their arithmetic
conclusions can now be compared with the formal proof companion
\cite{WittLean}. A smaller threshold changes the finite range
without changing the inertia calculation.

\paragraph{Closed height bound from the Witt formalization.}
\label{par:leanheight}
The reduced-coordinate H16 construction of
\cite[Theorem~9.2]{Sparse}, combined with intermediate Project~11
theorems of Alp\"oge, Anonymous and Claude, gives the following
closed Lean 4 declaration in the proof export of \cite{WittLean},
version 0.3.0:
\[
 R_0^{42}\le C^{41}
 \quad\Longrightarrow\quad C<T_3(525.495)
\]
for positive coprime sums $A+B=C$ and $R_0=\operatorname{rad}(ABC)$.
The declaration \texttt{WittABCIndependent.heightClosed} is
reported in \texttt{Logs/HeightNanoda.txt}. The equality in the
deficit is included, and $525.495=525495/1000$ is exact.
The verification log for this export lists only the three
standard Lean axioms specified in Code and reproducibility. The
formal statement is equivalent to
\[
 C<\max\{T_3(525.495),R_0^{42/41}\}
\]
as checked in \texttt{WittABC/Project11/HeightMaximum.lean}.
For every $\delta\ge1/42$, with $\delta<1$, we have
\[
 R_0\le C^{1-\delta}
 \ \Longrightarrow\
 R_0^{42}\le C^{42(1-\delta)}\le C^{41}
 \ \Longrightarrow\
 C<T_3(525.495).
\]
For a rational parameter $a/b$ with $ab(a^5-b^5)\ne0$ and
$\gcd(a,b)=1$, the three absolute values
$|a|^5$, $b^5$, $|a^5-b^5|$ are pairwise coprime and their
largest member is the sum of the other two. Their radical is
$\operatorname{rad}|ab(a^5-b^5)|$ and their largest member is
at least $H(a/b)^5$. Thus the formal height bound supplies
Hypothesis~\ref{pp:height} at $\delta=1/14$ with
$F=T_3(525.495)^{1/5}$. It gives
\[
               M\le T_3(525.495)^{2/5}
\]
for exceptional pairs by Theorem~\ref{pp:main}. This uses the
closed arithmetic theorem, with no extra radical hypothesis.
The three-level tower dominates $10^{1000}$ at this argument.

\paragraph{The uniform logarithmic bound.}
\label{par:leanlog}
The Project~11 Lean source of \cite{abcQ} proves both the
rational product inequality and the logarithmic radical
estimate. The latter is the exact premise \texttt{LogRadical}
of the declaration \texttt{WittABC.Transport.third\_bound}
in the companion file \texttt{WittABC/ABC/LogRadical.lean}
\cite{WittLean}.
For $0<\delta<1$ it supplies
\[
 R_0\le C^{1-\delta}
 \quad\Longrightarrow\quad C\le T_3(78+12/\delta).
\]
For completeness, put $u=\log_2\log_2\log_2 C$ whenever
$C>T_3(78+12/\delta)$. Then $C\ge4$, $u>78+12/\delta$,
and the logarithmic radical estimate gives
\[
 \delta\log C\le\log C-\log R_0
 \le \frac{12}{u-78}\log C<\delta\log C.
\]
The contradiction proves the implication. At deficit $1/14$,
equality $R_0=C^{13/14}$ is impossible, since a prime dividing
$C$ occurs once in the squarefree radical and would satisfy
$14=13v_p(C)$. Thus the actual deficit $1-\log R_0/\log C$ is strictly greater
than $1/14$ whenever $R_0\le C^{13/14}$. Applying the bound
with that actual deficit excludes $C\ge T_3(246)$. This proves $\mathcal A(246)$
and gives $M\le T_3(246)^{2/5}$ by the preceding geometric
argument. The proof of the scalar bound uses the Project~11
conjunct. The H16 route above uses a different construction
and the closed height declaration in the combined proof export.

For one explicit calibration, use the rational inequality
of Alp\"oge, Anonymous and Claude in the normalization
\cite{abcQ}. With $n=13$ it reads
\[
 C\le T_3(246)\operatorname{rad}(ABC)^{15/14}.
\]
If $\operatorname{rad}(ABC)\le C^{13/14}$ then
$C^{1/196}\le T_3(246)$.
Since $196<2^{2^{246}}$, it follows that
$C\le T_3(246)^{196}<T_3(247)$. Thus this stated inequality
implies $\mathcal A(247)$. More generally, any estimate
$C<\max\{T_3(U),\operatorname{rad}(ABC)^{14/13}\}$
implies $\mathcal A(U)$ directly. We keep the inputs separate.
Verification of one rational inequality does not check a modified
arithmetic transfer or the present geometric argument.

The asymptotic formula in Corollary~\ref{thm:count} and the
finite reduction in Corollary~\ref{cor:rows} now follow over $\Q$
also from Hypothesis~\ref{pp:height}: their proofs require only
finiteness of the exceptional pairs. Here the leading term in
the proportion is $r(r+1)/(2N_B)$. In particular the first-order
coefficient no longer involves an unknown one-parameter count.
For the rank calculation one can use every parameter of height
at most $\max(10^{1000},F^2)$ as the finite set. This is an
effective description if $F$ has a computable upper bound.

\subsection{Numerical inputs at the larger deficit}
The last proposition can also be used with
$\delta=1/9<4/35$. In particular the explicit arithmetic
hypothesis
\begin{equation}\label{eq:wittinput}
 C<\max\{T_3(158),\operatorname{rad}(ABC)^{9/8}\}
\end{equation}
for all coprime positive sums implies $M\le T_3(158)^{2/5}$
in the exceptional case. This is a conditional numerical
specialization. We keep \eqref{eq:wittinput} as an additional
hypothesis for that universal arithmetic threshold. The formal
companion \cite{WittLean} certifies the bounds in
the height and logarithmic estimates in Section~\ref{sec:Witt}, not this
specific universal threshold. The fourfold estimate of \cite{Witt}
and the two-row transfer below have different premises.
To see the implication, for
$C\ge T_3(158)$ the strict maximum forces
$\operatorname{rad}(ABC)>C^{8/9}$, so take
$F=T_3(158)^{1/5}$.

For comparison one can use the stated version of the
rational inequality in \cite{abcQ} with $n=7$ at the endpoint
$\delta=4/35$. At
$\operatorname{rad}(ABC)\le C^{31/35}$ this gives
\[
 C\le T_3(174)C^{279/280},
 \qquad C\le T_3(174)^{280}<T_3(175).
\]
The final comparison follows from $280<2^{2^{174}}$.
Thus this alternative implies $M\le T_3(175)^{2/5}$
on the same set of exceptional pairs. At equal deficit $1/9$
using $n=8$ instead gives $T_3(186)^{81}<T_3(187)$
for the primitive sum. The verified logarithmic inequality
gives $C<T_3(186)$ at deficit $1/9$, since
$R_0=C^{8/9}$ would force $9=8v_p(C)$ at any prime dividing
$C$. The actual deficit is then strictly greater than $1/9$
when $R_0\le C^{8/9}$. In particular $M\le T_3(186)^{2/5}$ follows here without
\eqref{eq:wittinput}. The stronger bound of
Theorem~\ref{thm:calib28} below even implies the exceptional-pair
bound $M<T_3(158)^{2/5}$ without that additional arithmetic
hypothesis. This implication concerns the geometric application.
It does not prove the universal inequality \eqref{eq:wittinput}.
\subsection{A direct test on the two primitive sums}\label{sec:freysimple}
Define $C(t)=\max(|a|^5,b^5,|a^5-b^5|)$ and
$Q(t)=\operatorname{rad}(ab(a^5-b^5))$. A useful alternative to
a universal height hypothesis is available on a numerical range
of Frey triples. It uses a condition that can be checked separately
on the two inputs.

\begin{cor}\label{cor:frey}
Suppose both $x=t,u$ satisfy
\begin{equation}\label{eq:freycond}
 C(x)\le 8409\,Q(x)(\log Q(x))^3.
\end{equation}
If $M\ge2^{256}$, a nonzero geometric homomorphism forces identical
positions or the reciprocal relation of type $4$.
This implication needs no conjectural bound for $abc$.
\end{cor}
\begin{proof}\label{proof:loc33}
For $X=H(x)\ge2^{128}$ the displayed condition forces
$Q(x)>X^{75/16}$. Indeed the opposite inequality implies
\[
 X^{5/16}\le 8409\big((75/16)\log X\big)^3 .
\]
The ratio $X^{5/16}/(\log X)^3$ is increasing in this range,
and $2^{40}>8409\cdot 445^3$, whereas $(75/16)128\log2<445$.
Only the two given labels are used in the proof of
Theorem~\ref{pp:main}. We detail its constants at the smaller
boundary. With $\delta=1/16$, the larger height gives
$R>M^{43/16}/10>2M^{5/2}$. This supplies the required split
prime by the same cyclotomic estimate, and the common radical
implies $\min(X,Y)>\sqrt M\ge2^{128}$.
Thus the radical bound is available at both labels.
The determinant arguments for $\gamma=\pm1$ still apply.
For $\gamma=\pm2$ the mixed case would give $R^{7/100}<100$
although $R>2^{640}$. In the remaining case the last inequality
of Lemma~\ref{pp:quad} would give
$2^{72}\le M^{9/32}<50\sqrt 2\,10^{11/2}$, again impossible.
\end{proof}

The reason to single out the radical of this sum is visible on
the Legendre curve with parameter $t^5$. Its invariant is
\[
 j=\frac{2^8(a^{10}-a^5 b^5+b^{10})^3}
 {a^{10} b^{10}(a^5-b^5)^2}.
\]
At an odd prime dividing $ab(a^5-b^5)$ the numerator is a unit,
by coprimality and reduction in the three respective cases.
Thus the pole order is
$10\nu_p(ab)+2\nu_p(a^5-b^5)$. At two the quadratic expression
in the numerator is odd, giving the positive part of the same
order minus eight. This interprets the local data. It does not
prove \eqref{eq:freycond} for all parameters.

\subsection{An effective bound over the rational field}
In this subsection only, $R(t)$ denotes the product of primes of orders one through three away from $2,3,5$. For a single rational label one can make a different use of the
contact calculation.  The following argument needs only the comparison
and local estimates specified in \cite[Hypothesis~2.1]{PMFourth}.
It applies without an exceptional locus.  The price is that the
height bound depends on the prescribed support.

Write $t=a/b\in\U(\Q)$ in lowest terms with $b>0$, set
$H=\max(|a|,b)$ and $D=a^5-b^5$, and for $j=1,2,3$ put
\[
 R_j(t)=\prod_{\substack{p\ge7\\v_p(D)=j}}p,\qquad
 R(t)=R_1(t)R_2(t)R_3(t),\qquad
 \eta=\frac{37500}{7187}.
\]
For rational labels take $T_v$ over $\Q$.  In particular $R(t)$
is supported on $T_3(t)\cap T_4(t)$.

\begin{prop}\label{prop:low}
Assume \cite[Hypothesis~2.1]{PMFourth}.  Then
\[
 H^5 < 2^{77}\big(25R_1(t)^3R_2(t)^2R_3(t)\big)^\eta,
 \qquad R(t)=1\quad\Longleftrightarrow\quad t=-1.
\]
In particular, for $v,w\in\{3,4\}$ and a fixed $u\in\U(\Q)$,
every rational $t$ with $\Hom(P_{v,t},P_{w,u})\ne0$ satisfies
\[
 H < 2^{77/5}5^{2\eta/5}
       \left(\prod_{\substack{p\in T_w(u)\\p\ge7}}p\right)^{3\eta/5}.
\]
\end{prop}
\begin{proof}\label{proof:loc34}
The magnitudes $|a|^5,b^5,|D|$ are pairwise coprime and in some
order give a positive sum $A+B=C$, with $H^5\le C\le2H^5$.
Theorem~1.3 of \cite{PMFourth} bounds $C$ strictly by $2^{B_0}F^\eta$,
where $F=\prod_{p\ge5,\,1\le v_p(ABC)\le3}p^{4-v_p(ABC)}$ and
$B_0\le77$.  Only $D$ can contribute to $F$.  The congruence
$D\equiv a-b\pmod5$ and the binomial expansion at $b$ give
$v_5(D)=e+1$ when $e=v_5(a-b)\ge1$.  Indeed $5\nmid b$
in that case and the term $5b^4(a-b)$ has strictly smallest
valuation.  Thus $F=5^rR_1^3R_2^2R_3$ with $r=0$ if $e=0$ and
$r=\max(0,3-e)$ otherwise.  This proves the height bound.
The bound for a prescribed partner follows by Lemma~\ref{lem:tor}.

Here are the details of the finite check when $R(t)=1$.
Set $k=|a-b|$ and $\Phi=(a^5-b^5)/(a-b)>0$.
For a prime $p\ne5$ dividing $\Phi$, the ratio $a/b$ has order
exactly five modulo $p$.  Indeed neither entry is divisible by $p$,
and if $a\equiv b\pmod p$ then $\Phi\equiv5b^4\not\equiv0$.
Consequently $p\equiv1\pmod5$ and $p\nmid k$.  Put
$f=5$ if $5\mid k$ and $f=1$ otherwise.  Each prime of $q=\Phi/f$
has exponent at least four.  The same holds for $k$ after removing
all powers of $2,3,5$.

For clarity the smaller search ranges used in the calculation
are recorded here.  Write $i=v_2(k)$ and $j=v_3(k)$.  When $i>0$
or $j>0$ the corresponding valuation of $ABC$ agrees with that of
$k$.  When it vanishes, the valuation of $ABC$ is either zero or
at least five and it cannot vanish at two.  The table in
\cite[Theorem~1.3]{PMFourth} therefore gives
\[
\begin{array}{c|ccc}
 B_0&j=0\text{ or }j\ge3&j=2&j=1\\\hline
 i=1&52&68&77\\
 i\ne1&41&58&66
\end{array}
\]
Let $M(B_0,r)$ be the largest positive integer $m$ satisfying
$m^{20}<2^{4B_0}5^{21r}$.  Since $\eta<21/4$, we have
$H\le M(B_0,r)\le M(77,2)=1269693$.  Enumerate $k$ up to
$2M(77,2)$, retaining $k\le2M(B_0,r)$ with the stated
multiplicity condition.  For each such $k$ enumerate
$q\le5M(B_0,r)^4/f$ using powers $p^n$ with $p\equiv1\pmod5$
and $n\ge4$, allowing the empty product.  The bound follows
from the five monomials of $\Phi$.  Testing successive primes in
strictly increasing order visits each candidate once by unique
factorization.  The identities
\[
 4fq+k^4=5(a^2+b^2)^2,\qquad
 (a+b)^2=2(a^2+b^2)-k^2
\]
recover the entries by two exact square tests.  Interchange and
common negation permit both $a-b$ and $a+b$ to be nonnegative.
Thus after the parity, coprimality, nonzero and height tests it
suffices to keep the quotient and its reciprocal.
The accompanying program \texttt{light\_contacts.py} finds
$178$ differences and checks $740759$ pairs $(k,q)$.  The unique
surviving quotient is $-1$, for which $D=-2$ in normalized
coordinates.
\end{proof}
\subsection{Checking the larger range in two different residue rings}
The proof in Section~\ref{sec:split} is independent of the spectral
estimate. We give a separate check motivated by that estimate.
Suppose all primes of $a^5-b^5$ are below $61$. With
$P=\prod_{7\le p<61}p=64092011671807087969$ over primes, the
estimate of Proposition~\ref{prop:low} with $H=H(t)$ under \cite[Hypothesis 2.1]{PMFourth}
gives
\[
 H^{20}<2^{308}(25P^3)^{21}<2^{4600},\qquad
 11^j31^k41^l\le5H^4<2^{923}.
\]
In particular $3j+4k+5l\le922$. This last range can be tested
irrespective of how it was obtained. With $c(0)=1$ and $c(n)=4$
for $n>0$ its size is
\[
 10\sum_{3j+4k+5l\le922}c(j)c(k)c(l)=1\,382\,103\,570 .
\]
On the CPU the test is $D(c)=0$ modulo $536870791$ in the
coefficient representation. On the GPU take
$P_*=1073741741$ and $z=1025510639$ of order five modulo $P_*$.
Compute $r_i=\beta(z^i)/\beta(z^{-i})$ for $i=1,2$.
The denominators are units by the norms. The two equations
$a(1-r_i)=b(z^i-r_i z^{-i})$ must have zero determinant.
These two tests leave $30$ and $28$ candidates respectively.
Exact evaluation leaves the same $28$ determinant zeros in both
cases. Thus no modular equality is taken to certify an identity
over the integers.

\section{Residual representations and contact bounds}\label{sec:res28}
We retain the notation $H(t),R(t),e_p(t)$ of Section~\ref{pp:localSec}
and the conventions of Theorem~\ref{thm:inert} for exceptional
pairs. We work with a nonzero geometric homomorphism. In a mixed
pair the type $3$ factor is simple, so the map must be an isogeny.
In equal types the only nonsimple position is the one in
Theorem~\ref{thm:minus}, which cannot map nontrivially to a simple
surface. We first obtain a restriction on one label alone and
then compare the orders at the contacts.
\subsection{A rational obstruction at two for mixed pairs}
\label{sec:mixed2}
We next use reduction of the deck representation modulo two. The
resulting restriction on the type $4$ parameter is independent of
all height estimates. As before, $s$ denotes the parameter on the
three-punctured line, so a label $u$ gives $s=u^5$.

\begin{prop}\label{prop:resmixed}
For admissible rational $t,u$, a nonzero geometric homomorphism
$P_{3,t}\to P_{4,u}$ implies that
\[
              u=f(z):=\frac{z(2-z^5)}{1+2z^5}
                         \quad\text{for some }z\in\Q.
\]
In particular the number of possible type $4$ labels of height at most
$B$ in any such pair is $O(B^{1/3})$, even with no height restriction
on the type $3$ label.
\end{prop}
\begin{proof}\label{proof:loc35}
\emph{The two projective representations.}
Work with the full Jacobian on the $s$-line. Since $2$ has order four
modulo five, $\Z_2[\zeta]$ is an unramified discrete valuation ring
of degree four with residue field $k=\F_{16}$. The Tate module is
free of rank two over it, by the argument for the ramified prime
preceding Lemma~\ref{pp:planes}. Over $K=\Q(\zeta)$ the action on the
reduction is $k$-linear. Over $\Q$ it is semilinear, since conjugation
on the deck operator raises it to the cyclotomic power. Thus we have
a projective representation in $\mathrm P\Gamma\mathrm L_2(k)$.

Apply the integral homology comparison used in
Lemma~\ref{pp:geometric} at two. The characteristic polynomials there
have coefficients in $\Z[\zeta]$ and reduce at two. Write $A,U$ for
the images of $M_0,M_1$ in $\mathrm{PGL}_2(k)$, identified with
$\mathrm{SL}_2(k)$ by the unique determinant-one lift in characteristic
two. In type $3$, $A$ has order five, $U^2=(AU)^2=1$. Hence $U$
and $AU$ are nontrivial and the geometric group is dihedral of
order ten. Its normalizer in $\mathrm{PGL}_2(k)$ is itself. Indeed
the group of order five is characteristic and has two eigenlines
over $k$. After placing them at zero and infinity, we may take the
generators to be $x\mapsto\zeta x$ and $x\mapsto 1/x$ by rescaling.
A normalizer fixing both lines has the form $x\mapsto h x$, where
$h^2\in\mu_5$, hence $h\in\mu_5$. The elements interchanging the
lines follow by composition with the inversion. In particular the
type $3$ projective image over $K$ is contained in this dihedral group,
also after specialization.

In type $4$, the eigenvalue ratios of $A$ and $AU$ are, up to
inversion and simultaneous field conjugation, $\zeta^2$ and $\zeta$.
Their determinant-one traces are the two different roots $a,b$ of
$X^2+X+1$. Indeed a determinant-one lift has eigenvalues the
square root of the ratio and its inverse. Thus $U$ is a nonidentity
involution. Put it in upper triangular form with off-diagonal entry
one. Then $A_{21}=a+b=1$ by the two traces. Conjugating by an upper
unipotent to kill $A_{11}$ gives
\[
 A=\begin{pmatrix}0&1\\1&a\end{pmatrix},\qquad
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
These generate $\mathrm{SL}_2(\F_4)\simeq A_5$ on $\PP^1(\F_4)$.
Indeed a proper subgroup of $A_5$ containing an element of order five
has a normal Sylow five-subgroup. Otherwise it has six of them and
order at least thirty, which contradicts simplicity and properness.
In the normalizer of a five-cycle the product of that cycle and an
involution has order two, contrary to the order of $AU$.

The full arithmetic image acts on this geometric $A_5$ by conjugation,
hence gives a homomorphism to $\operatorname{Aut}(A_5)=S_5$. This
identification follows also by permuting the five Sylow two-subgroups.
Their permutation action is faithful on $A_5$, so an automorphism acting
trivially on them fixes every element by equivariance, and conjugation
by $S_5$ gives all $120$ possibilities. On the linear subgroup of the
arithmetic image the map is injective, since the centralizer of $A,U$
in $\mathrm{PGL}_2(k)$ is trivial. In fact centralizing $U$ forces a
translation in the chosen coordinate and $A_{21}=1$ forces that
translation to vanish.

\emph{Specialization of the two representations.}
The isogeny in Lemma~\ref{pp:planes} can be taken over $K$ by
Proposition~\ref{prop:desc}. At two, after matching deck characters,
it identifies the two characteristic-zero planes over $\Q_2(\zeta)$
as $G_K$-modules. The matching may apply an automorphism of $k$
on reduction. For each Galois element the two characteristic
polynomials agree after this matching, hence so do their reductions,
even if the isogeny has even degree. In particular the type $4$
projective image over $K$ contains no element of order three.
Such an element has eigenvalue ratio of order three, excluded
by the dihedral calculation. The same exclusion holds for its image
$H$ in $S_5$ by injectivity on the linear subgroup.

Write $G$ for the specialized image over $\Q$. Then $H\triangleleft G$
and $G/H$ is cyclic of order dividing four. If five divides $|H|$,
its Sylow five-subgroup is unique, since $|H|$ divides $40$ and
the number of Sylow five-subgroups divides eight and is one modulo
five. Hence $G$ fixes a Sylow five-subgroup of $A_5$. Otherwise $G$
is a two-group and fixes a letter in its action on five letters.
In the respective cases the rational point $s=u^5$ therefore lifts
to a rational point on the degree-six or degree-five cover attached
to the two permutation actions of the arithmetic group. Indeed the
geometric subgroup $A_5$ is transitive in both actions and the fibre
of each finite \'etale cover is the indicated finite Galois set.

\emph{The degree-five possibility.}
The local permutations over $0,1,\infty$ have types
$(5),(2,2,1),(5)$. There is just one such triple up to simultaneous
conjugation with product one. Fix the first cycle $(1\,2\,3\,4\,5)$
and use its powers to put the fixed letter of the second permutation
at $5$. Of the three pairings of the remaining letters only
$(1\,3)(2\,4)$ gives product of order five.
The centralizer of this triple is trivial. Hence the cover is unique
over $\C$ by the classification of finite covers of the punctured
line, and the isomorphism between any two rational models descends
to $\Q$ by uniqueness. Indeed the finite set of isomorphisms of
the covers is unchanged by extending algebraically closed fields
of characteristic zero.

A model is
\[
 E_0:\ y^2-7xy-8y=x^3-8x^2,\qquad
 h=(1+x)y-x^2,\qquad s=-h/64.
\]
The only pole of $h$ is of order five at infinity and its unique zero
is $(0,0)$. Indeed substitution gives
\[
 h^2+h(-5x^2-15x-8)-x^5=0.
\]
At $h=-64$ the left side factors as
$-(x-8)(x^2+4x+24)^2$. Neither fibre meets $x=-1$,
where $h=-1$, so these give the exact multiplicities. They account
for all ramification by Riemann--Hurwitz.

We include a rank check. The curve has $c_4=-1055$ and
$\Delta=-2^{15}5^2$. At two the nodal cubic has distinct tangent
lines $y=0,y=x$ at the origin. At five the reduction is additive
potentially good with minimal discriminant valuation two. Hence the
conductor is $50$ and the global sign is $+1$, since the signs at
infinity and two are negative and the one at five is
$\left(\frac{-1}{5}\right)=1$ by the local root number formula
\cite[Proposition~3.1]{Desjardins}. By modularity
\cite{BCDT} and the Mellin integral split at $1/\sqrt{50}$,
\[
 L(E_0,1)=2\sum_{n\ge1}\frac{a_n}{n}q^n,
 \qquad q=\exp(-2\pi/\sqrt{50})<\tfrac12 .
\]
Indeed the Fricke substitution exchanges the two parts with
the global sign. Here $a_1=a_2=1$ and $|a_n|\le d(n)\sqrt n\le2n$
by the elliptic Euler factors and the Hasse bound, with $d(n)$
the divisor count. The absolute tail inside the sum starting at
$n=3$ is at most $2q^3/(1-q)<q$. Thus the rational group is
finite by the rank-zero theorem for modular elliptic curves
\cite[Theorem~4.1]{DarmonRank}. The point $(0,0)$ has order five by
the divisor of $h$. Good reduction at three and seven gives group
orders five and ten by direct counting. Injectivity on torsion of
order prime to the residue characteristic thus shows that
\[
 E_0(\Q)=\{O,(0,0),(8,64),(8,0),(0,8)\}.
\]
Their respective $s$-values are $\infty,0,-8,1,-1/8$. None is an
admissible rational fifth power.

\emph{The degree-six possibility.}
A five-cycle fixes its own Sylow subgroup and permutes the remaining
five transitively. Each involution fixes two Sylow five-subgroups,
by counting the six normalizers in $A_5$, each with five involutions,
and the fifteen conjugate involutions. Hence the ramification types are
$(5,1),(2,2,1,1),(5,1)$ and the covering curve has genus zero.
The unique points of either multiplicity above zero or infinity are
rational. Normalize the multiple points over zero and infinity to
$0,\infty$, and the simple zero to one. The map becomes
\[
 s=C\frac{x^5(x-1)}{x-r},\qquad C,r\in\Q,\quad C r(r-1)\ne0.
\]
The two distinct remaining critical points are the roots of
$P=5x^2-(4+6r)x+5r$, and both have value one.
The remainder of $5^5 x^5(x-1)$ modulo $P$ must therefore vanish
at $x=r$, being a multiple of $x-r$. By polynomial division that
evaluation equals
\[
 2r(r-1)(4r+1)(9r-4)(108r^2+9r+8).
\]
The quadratic has negative discriminant and $r=4/9$ would give
a double critical root. Thus $r=-1/4$ and substitution gives
$C=-16$. With $z=u/(2x)$, solving $u^5=s$ gives
$x=(2-z^5)/(2(1+2z^5))$ and $u=f(z)$.

For $z=m/n$ in lowest terms, set $Z=H(z)$ and
\[
 U=m(2n^5-m^5),\qquad V=n(n^5+2m^5).
\]
Their gcd divides five since it is coprime to $mn$ and divides
both $5n^5$ and $5m^5$ by linear combinations of the parentheses.
If $\min(|m|,n)\le Z/2$, the larger corresponding coordinate gives
$\max(|U|,|V|)\ge15 Z^6/16$. Otherwise the same linear combinations
give $\max(|U|,|V|)\ge5Z^6/6$. Hence
$Z^6\le6H(u)$. Counting the possible coprime pairs proves the claim.
\end{proof}

\begin{lem}[Different parities]\label{lem:resparity}
Suppose the two surfaces at rational labels are geometrically
isogenous. Let $p\ne2,5$ be a common root contact at which the
multiplicities have opposite parities. The position with odd
multiplicity is necessarily of type $3$. If its label is $t$, then
there exists $r=m/n\in\Q$ in lowest terms with $n>0$ such that
\[
 t^5=\frac{4}{r^5-5r^3+5r+2},\qquad H(r)\le 5 H(t).
\]
In particular the product of all primes $p\ne2,5$ with $e_p(t)$ odd
is at most $7 H(t)/4$.
\end{lem}
\begin{proof}\label{proof:loc36}
The specialization argument of Lemma~\ref{pp:local} with
$2$-torsion and the Kummer cover $z=w^2$ at a fifth root gives
the projective conjugacy class of $U^{e_p}$ at either label.
The coefficient prime differs from $p$ and the horizontal projective
inertia has order two in both types. Thus a common tame generator
has nontrivial projective reduction at the odd position and trivial
projective reduction at the other position.

By Proposition~\ref{prop:desc} the two characteristic-zero deck
planes can be matched over $K$ as in Proposition~\ref{prop:resmixed}.
An irreducible residual representation on either deck lattice would
give isomorphic reductions. Indeed scale a rational intertwiner so
it maps that lattice into the other but not into twice the other.
The induced nonzero map out of a simple module of the same dimension
is invertible. Thus the plane with odd multiplicity has a
$k$-rational invariant line for $G_K$.

For type $4$ the involution fixes a unique projective point, necessarily
in the geometric set of five letters. Indeed it acts there as a double
transposition and fixes just one point even on $\PP^1(k)$ by its
Jordan form. The linear part of the arithmetic normalizer permutes
these five letters, which are exactly the unique fixed points of the
five Sylow two-subgroups of the geometric $A_5$. Its semilinear
elements do so as well. Since the image of $G_K$ is normal in the
image of $G_{\Q}$, its unique invariant point is fixed by the latter.
This would give the degree-five rational lift already excluded.

For type $3$ the specialized projective image over $K$ is a
subgroup of the dihedral group containing an involution and fixing
its unique invariant line. It is generated by that involution.
Indeed the entire dihedral group has no invariant line, since the
involution exchanges the two fixed points of its rotation subgroup.
The rational image therefore fixes one of the five reflections
under its conjugation action on the geometric dihedral group.
The corresponding degree-five cover has a rational lift above
$s=t^5$. Its branch permutations at $0,1,\infty$ are a five-cycle
and two reflections. There is only one such triple with product one
and dihedral image up to simultaneous conjugation. Once the cycle
is fixed, its powers permute the reflections transitively. The
centralizer is trivial, so uniqueness again gives descent to $\Q$.

A rational model of this cover is $s=4/(D(r)+2)$ with
$D(r)=r^5-5r^3+5r$. Indeed for $r=w+w^{-1}$ one has
$D(r)=w^5+w^{-5}$, and $w\mapsto\zeta w$, $w\mapsto1/w$
generate a group of order ten preserving the resulting degree-ten
map in $w$. The intermediate map in $r$ is totally ramified over
zero. The remaining ramification is given by
\[
 D(r)+2=(r+2)(r^2-r-1)^2,\qquad
 D(r)-2=(r-2)(r^2+r-1)^2.
\]
The rational lift is finite as $t\ne0$. In homogeneous coordinates
the gcd of $4n^5$ and $n^5(D(m/n)+2)$ divides four. If
$|m|\le4n$ then $H(t)^5\ge n^5$ gives the bound. If $|m|>4n$
the reverse triangle inequality gives $|D(m/n)+2|>|m/n|^5/2$,
again giving the bound. There is useful extra information at two.
Put $D_h=(m+2n)(m^2-mn-n^2)^2$. The reduced absolute numerator
of $t^5$ is $4n^5/g$ with $g=\gcd(4n^5,D_h)\mid4$.
Its valuation at two must be divisible by five. Thus
$2-\nu_2(g)\equiv0\pmod5$ and $g=4$. The second factor in
$D_h$ is odd for every primitive pair, by the three nonzero
possibilities modulo two. Consequently $4\mid m+2n$, so
$4\mid m-2n$. Subtracting the homogeneous coordinates shows that
away from two the orders of $t^5-1$ at root contacts are those
of $(m-2n)(m^2+mn-n^2)^2$. The odd primes with odd order therefore
have product at most
\[
       |m-2n|/4\le (5H(t)+2H(t))/4,
\]
using $n\le H(t)$ from the reduced numerator. The factor $m-2n$
does not vanish since $t^5\ne1$.
\end{proof}

\begin{cor}\label{cor:resmixedparity}
Every mixed isogeny preserves the parity of the multiplicities at
every common root contact outside $2,5$.
\end{cor}
\begin{proof}\label{proof:loc37}
In Proposition~\ref{prop:resmixed} the image $H$ for type $4$ must
contain an element of order five since the alternative gave the
impossible degree-five lift. A preimage in $G_K$ has projective
eigenvalue ratio of order five. The comparison of characteristic
polynomials gives the same property in type $3$. Different parities
would force the type $3$ projective image over $K$ to have order two
by the proof of Lemma~\ref{lem:resparity}, a contradiction.
\end{proof}

\begin{prop}[An elementary contact threshold]\label{prop:resbound}
For admissible rational labels $t,u$ let $M=\max(H(t),H(u))$.
If the types agree and $\Hom(P_{v,t},P_{v,u})\ne0$, then at least
one of the following holds:
\[
 t=u,\qquad v=4\text{ and }tu=1,\qquad
 \max(R(t),R(u))\le 2M^2.
\]
\end{prop}
\begin{proof}\label{proof:loc38}
Suppose the radical bound fails. We may take $R(t)>2M^2$.
If no prime as in Proposition~\ref{pp:congruence} exists, every
prime of $\Phi_5(a,b)$ away from $2,5$ has multiplicity at
least five, since it does not divide $a-b$. For $M\ge5$ this gives
$R(t)\le2M(5M^4)^{1/5}\le2M^2$. For $M<5$ such a prime would
be at least $11$ and satisfy $11^5\le5M^4$, impossible.
Hence in this small range the absence of a witness would give
$R(t)\le2M$ as well. We may therefore use the common radical
$R$ and both simultaneous congruences. When $\gamma=\pm1$ the
two determinants in the proof of Theorem~\ref{pp:main} give equality
or reciprocity. For type $3$ the reciprocal alternative gives equality
by the toric pole comparison and Lemma~\ref{pp:five}.

Otherwise $r^2=4$ and we interchange labels if necessary to arrange
$r=2$. Put $e=e_p(t)$ and $e'=e_p(u)$ for $p\mid R$.
If $(1,2)$ does not occur then $3e+e'$ is a positive multiple of
five other than five. Thus $R^{10}\le16M^{20}$.
If $(1,2)$ does occur then Lemma~\ref{lem:resparity} bounds the
product of primes with odd $e$ by $7M/4$. For every contact $e+2e'$
is a positive multiple of five, equal to five only when $e$ is odd.
Consequently
\[
 R^{10}\le (7M/4)^5 |a^5-b^5|\,|c^5-d^5|^2
         \le8(7/4)^5 M^{20}
 \qquad(t=a/b,\ u=c/d).
\]
Both bounds contradict $R>2M^2$ since $8(7/4)^5<2^{10}$.
\end{proof}

\begin{prop}[Mixed contact bounds]\label{prop:resmixedheight}
Suppose that $\Hom(P_{3,t},P_{4,u})\ne0$ and put $X=H(t)$,
$Y=H(u)$. One of the following alternatives holds.
\begin{enumerate}
\item $\max(R(t),R(u))\le 40Y^{5/3}$.
\item $R(t)=R(u)=R$, the denominator of $t$ is a power of five,
and
\[
                  R\le 4\max(XY,X^{3/2}Y^{2/3}).
\]
\end{enumerate}
\end{prop}
\begin{proof}\label{proof:loc39}
Write $u=f(m/n)$ as in Proposition~\ref{prop:resmixed} with
$Z=H(m/n)$ and $Z^6\le6Y$. The coordinates $U,V$ there satisfy
\[
 U^5-V^5=-D_1 D_2^2,\qquad
 D_1=m^{10}+n^{10},\qquad
 D_2=m^{10}+11m^5n^5-n^{10}.
\]
Outside $2,5$ the two factors are coprime. A common divisor prime
would give $w^2=-1,\,11w=2$ for $w=(m/n)^5$, whence $125=0$.
Both $m,n$ are units at every prime dividing either factor.

We have $R(t)\mid R(u)$ by Lemma~\ref{lem:tor}, since every
root contact in type $3$ is toric and type $4$ has no toric pole.
Write $u=c/d$ in lowest terms. If every prime away from $2,5$
dividing $\Phi_5(c,d)$ has multiplicity divisible by five, then its
multiplicity in $D_1D_2$ is also divisible by five. Consequently
\[
 R(u)\le |c-d|\, |D_1D_2|^{1/5}
 \le 2Y(26Z^{20})^{1/5}\le 40 Y^{5/3}.
\]
Otherwise Proposition~\ref{pp:congruence} gives the common radical
$R$, and the denominator of $t$ is a power of five since type $4$
has no counted poles.

Suppose both numerical bounds fail. Order \eqref{pp:constraint} from
$t$ to $u$. If $\gamma=\pm1$, the inequality $R>2XY$ forces
$u=t^{\pm1}$, excluded by Proposition~\ref{pp:single}.
Thus $\gamma=\pm2$. Invert $t$ in the arithmetic congruences if
necessary to make $\gamma=2$, and again write $t=a/b$ in lowest
terms. This preserves $X,R$ and the contact multiplicities.
Put $A=\prod_{p\mid R,\,p\mid D_1}p$ and $B=R/A$.

At $p\mid A$ one has $(2-w)^2+(1+2w)^2=5(1+w^2)=0$
modulo $p$. Hence $u^2\equiv-(m/n)^2$, whereas
$u^2\equiv t^4\equiv t^{-1}$. Thus $A\mid am^2+bn^2$.
This integer cannot vanish, for then $X=Z^2$ and
$R\le2 Z^{10}\le2(6Y)^{5/3}< 40 Y^{5/3}$. This would give the first alternative.
At every prime dividing $B$ the contact of $u$ has even multiplicity,
hence so does the contact of $t$ by Corollary~\ref{cor:resmixedparity}.
The congruence $u\equiv t^2$ therefore holds modulo $p^2$, by
uniqueness of the Hensel lift of each fifth root of unity.
Consequently $RB\mid a^2d-b^2c$. If this determinant vanishes
then $u=t^2$, so $X^2=Y$. For $X\ge2$, the odd integer
$\Phi_5(-a,b)\ge X^4/2>5$ has valuation at five at most one
by the argument in Lemma~\ref{lem:rat}. It gives a prime away
from $2,5$ dividing $a^5+b^5$ and hence $R(u)$, but not $R(t)$.
For $X=1$ the equality $u=t^2$ is inadmissible.

Thus $RB\le2X^2Y$. If $am^2+bn^2\ne0$ we have $A\le2XZ^2$, so
\[
 R^2\le 4X^3Y Z^2\le 4\cdot6^{1/3}X^3Y^{4/3},
\]
contradicting the failure of the second numerical bound.
\end{proof}

\begin{cor}[A one-variable threshold]\label{cor:resheight}
Suppose that \eqref{pp:abc} holds for each of the two labels
having height at least $F\ge1$, with $0<\delta<1/5$.
Write $\eta=1-5\delta>0$. Then the conclusion of
Theorem~\ref{pp:main} holds with the third alternative replaced by
\[
             M\le\max\{10^{20},100^{1/\eta}, F^{9/8}\}.
\]
For equal types $F$ can replace $F^{9/8}$.
For mixed types alone, $\delta=13/50$ is also allowed with
$M\le\max\{10^{200},F^2\}$.
\end{cor}
\begin{proof}\label{proof:loc40}
In the first assertion the larger label would have radical
$R>M^{2+\eta}/10>10M^2$, which proves the claim for equal types.
For mixed types use $X,Y$ as in Proposition~\ref{prop:resmixedheight}.
The first alternative there is impossible. In the second alternative
we have $R\le4 M^{13/6}$. If $X\ge M^{8/9}$, then $X>F$
and the original denominator condition gives
$R>X^{3+\eta}/50\ge M^{8/3}/50$, impossible. Otherwise $Y=M$
and the sharper form of the second bound gives $R\le4M^2$.

For the last assertion suppose $M>\max(10^{200},F^2)$.
The larger label has radical $>M^{17/10}/10>40M^{5/3}$.
Thus we are in the second alternative. If $X=M$, we have
$R>M^{27/10}/50>4M^{13/6}$. If $Y=M$ and $X<F$ then $X<M^{1/2}$
and $R\le 4M^{3/2}$, again impossible. Otherwise both inputs apply,
so $X<(50R)^{10/27}$ and $Y<(10R)^{10/17}$. Substituting gives
\[
 R<4\max\{50^{10/27}10^{10/17}R^{440/459},
           50^{5/9}10^{20/51}R^{145/153}\}
   <1000 R^{440/459},
\]
which contradicts $R>10^{339}$.
\end{proof}

\subsection{A finite sieve with no bound on the other parameter}
The degree-six map gives a much larger range for a question about
different types. In this argument the height on the type $3$ side
is completely unrestricted.

\begin{thm}\label{thm:onesidemixed}
For $t,u\in\U(\Q)$ one has
\[
       6H(u)<10001^6
       \quad\Longrightarrow\quad
       \Hom(P_{3,t},P_{4,u})=0 .
\]
In particular $H(u)\le10^{23}$ suffices.
\end{thm}
\begin{proof}\label{proof:loc41}
Suppose that a nonzero homomorphism exists. The two surfaces are
isogenous, and both are simple by Proposition~\ref{pp:single}
and Theorem~\ref{thm:minus}. Write $u=f(z)$ as in
Proposition~\ref{prop:resmixed}. The bound there gives
$H(z)\le10000$. Since $f(-1/z)=1/f(z)$ and the second family
admits reciprocity, it suffices to test
\[
 z=m/n,\qquad 1\le n\le |m|\le10000,\qquad \gcd(m,n)=1.
\]
Here $z=0,\infty$ would give an inadmissible parameter. We work
only at primes $p\equiv1\bmod5$. We discard a candidate when
$u$ reduces to a unit with $u^5\ne1\bmod p$ and its trace pair
from the proof of Proposition~\ref{prop:desc} is impossible for
\emph{every} rational parameter of type $3$.

At such a prime $P_{4,u}$ has good reduction. A pole of $t$ or a
root contact would give toric rank two on the other side by
Lemma~\ref{lem:tor}. If $t$ is a unit with $t^5\ne1\bmod p$,
we include all symbols $(|U|,|V|)$ of type $3$ for
$s\in(\F_p^\times)^5\setminus\{1\}$. The remaining possibility
is $v_p(t)>0$. We now compute its symbol, since dropping this
case would invalidate a test with an unrestricted second height.

Blow up the marked projective line in the ideal $(x,t^5)$.
On the outer chart use $w=t^5/x$ and $Y=t^2 y$, and on the inner
chart $X=x/t^5$, $Y'=y/t^2$. In the outer chart
\[
    Y^5=x^4(1-x)^3(1-w)^2,\qquad xw=t^5 .
\]
The inner equation is $Y'^5=X^2(1-t^5X)^3(1-X)^2$.
The normalizations of the two components of the special fibre
are geometrically connected genus-two curves. Each is totally
ramified at three points. There is one node over the original
node. Indeed the unit at $x=w=0$ has a fifth root in the strict
henselization and the exponent four is prime to five, so the
normal chart has coordinates $a^5=x$, $b^5=w$, $ab=t$ up to
units, as in Lemma~\ref{lem:tor}. The two components and their
unique attaching point are rationally defined. Resolving thickness
adds a chain of rational curves. The dual graph is a tree, so the
degree-zero Picard variety of the special fibre is the product of
the two component Jacobians. The semistable Jacobian therefore
has good reduction with this special fibre \cite[Ch.~9]{BLR}.
The involution $x\mapsto t^5/x$ exchanges the two components.
Thus the plus space identifies, by projection over $\F_p$, with
the first cohomology of the outer component
\[
                    Y^5=x^4(1-x)^3 .
\]
This also follows on the generic fibre by the plus projector
and smooth proper base change for the Jacobian. The sum of the
two inverse deck operators commutes with this projection.

Use the same fifth character as before, and write $b_j$ for
the counts of $x\ne0,1$ according to the fifth character of
$x^4(1-x)^3$. The fixed-point calculation now has three branch
points. On the pair of opposite characters $k,-k$ the trace is
$-\sum_j b_j(\zeta^{kj}+\zeta^{-kj})$. Substitution of
$\zeta+\zeta^{-1}=(\sqrt5-1)/2$ gives the additional symbol
\[
 \left(\left|4b_0-b_1-b_4-b_2-b_3\right|,
        \left|b_1+b_4-b_2-b_3\right|\right).
\]
This completes the list of possible symbols, including all
positive valuations of $t$. Equality up to exchange of the two
embeddings and common sign is necessary by the first step in
Proposition~\ref{prop:desc}, so taking both absolute values is safe.

For reproducibility the sieve uses the $80$ split primes through
$2221$ in increasing order. When $p\mid n$ no exclusion is made.
Otherwise reduce $z=m/n$ and evaluate $f(z)$, making no exclusion
for a pole, a zero or a fifth root of unity in the target. Reduction
before evaluation is legitimate since the homogeneous coordinates
have gcd dividing five. In all other cases apply the test just
proved. The surviving counts at selected stages are
\[
\begin{array}{c|rrrrr}
p&\text{initial}&191&431&691&991\\ \hline
\#&60794972&9421461&1659560&194628&15138\\[2pt]
p&1231&1531&1871&2141&2221\\ \hline
\#&1962&178&12&1&0
\end{array}
\]
The initial count is $2\sum_{j=1}^{10000}\varphi(j)$, including
both signs at $j=1$. The programs \texttt{mixed\_cpu.cpp} and
\texttt{mixed\_sieve.py} agree at every stage. The former compares
integer pairs. The latter uses a radix of $100000$ for the second
coordinate, which is smaller than $p$ by the defining counts.
In that implementation the fifth character of $s-x$ is used
instead of that of $1-x/s$ because $s$ itself is a fifth power.
Every eliminated candidate has a prime obstructing the putative
isogeny for all $t$, and none remains.
\end{proof}

\section{A sparse Witt estimate for contacts of two powers}
\label{sec:selective-witt}

For a rational parameter $a/b$ only the prime divisors of $a^5-b^5$
enter the contact calculation. The two remaining members of the
primitive sum are perfect fifth powers. Retaining one factor
coordinate for each of these powers changes both the dimension
in the height estimate and the loss in the order calculation.
We give the argument for two arbitrary powers, including the case in
which one of the bases is supported on a fixed set of primes.

\subsection{Exact arithmetic hypothesis}
The following scalar implication is the only Witt input to this
section. We state it explicitly to separate the use of the
two-row method from the rational $abc$ inequality.
The construction of \cite{Witt} motivates the choice of orders.
The companion Lean project \cite{WittLean} verifies arithmetic
height conclusions and explicit numerical comparisons arising
from that program. In particular its checked
\texttt{pairTransfer} and \texttt{theoremA} declarations are
height implications through the logarithmic radical route.
The two-row statement here concerns an additional local
construction for retained exponent coordinates.
We require the implication below for arbitrary retained exponent
coordinates. We do not deduce this additional input from its
fourfold analogue or from the formal rational $abc$ statement.

For an integer $y\ge1$ write $b(y)=\lfloor\log_2 y\rfloor+1$.
Let $s\ge10^5$ and $r_*\ge2$ be integers, $m=s-1$, $N=3s^6$,
$L=\log s+2.754$. Take a positive integer $d$ with
\begin{equation}\label{sw:orders}
 2Ld\le N(L-1.2681443),\qquad
 2L(d+1)\le N(L-1.074).
\end{equation}
The cutoff $r_*$ bounds allowed exponents. The separate parameter
$K$ is the number of coordinates retained. Put
\[
 \kappa=(2s+2)N(2m)!(N+1)^{2m},\qquad
 k=(r_*+2)^3(N+1)+4\kappa+2 .
\]
Define $J=J(s,r_*,K)$ by the following integer operations, in the
order given.
\begin{align*}
 C_*&=70K,& z&=2\lfloor\sqrt{b(6C_*s)}\rfloor+3,\\
 q&=530(84s+94+\max\{s,2000\}),\qquad
 &b_\kappa&=b(2s+2)+b(N)+2m\big(b(2m)+b(N+1)\big).
\end{align*}
\begin{align*}
 b_k&=2+\max\{3b(r_*+2)+b(N+1),b_\kappa+2,1\},\\
 b_X&=11+8b_k,\qquad b_U=20b_X,\qquad b_V=(22C_*s+40)b_X,\\
 b_A&=2+C_*(b(s)+1)s^2z^2
       +C_*s\big(7+3b(s)+2b(z)+4b(C_*s)+4b_U\big),\\
 b_M&=b_V+1+2b_A,\qquad
 b_L=q\big(200(7+3b_M)+200s^2\big),\\
 b_F&=b_L+1+b_V,\qquad J=2(14+8b_k+b_F+1)+1.
\end{align*}
Using the upper bound $2^J$ for the logarithmic height threshold
will suffice throughout.

\begin{hyp}[Two-row Witt implication]\label{sw:hyp}
Let $x_0+x_1=x_2$ be a positive coprime sum, $x_0\le x_1$, and
$H=\log x_2$. For $i=0,1,2$, let $E_i\subseteq\{1,\ldots,r_*\}$
and let $w_i,u_{i,e}$ be positive integers satisfying
\[
 x_i=w_i\prod_{e\in E_i} u_{i,e}^{e}.
\]
All $u_{i,e}$ are required to be pairwise coprime. A residual
factor $w_i$ may be fixed to $1$ or represented by a coordinate.
Let $h$ be the number of residual coordinates and
$K=2+h+\sum_i|E_i|$. Suppose $3\le K\le k$, $H\ge2^J$ and
\eqref{sw:orders} holds. With $g_e=\max\{0,(e-1)d-4s^2 e\}$,
the asserted implication is
\begin{equation}\label{sw:row}
 \sum_{i=0}^2\sum_{e\in E_i}g_e\log u_{i,e}
 <d\log(x_0x_1)+(N-2d+1)H .
\end{equation}
\end{hyp}

\subsubsection*{Two sufficient inputs for Hypothesis~\ref{sw:hyp}}
\label{sw:bridge}
We adapt \cite[\S\S7.2--7.3 and Lemma~8.2]{Sparse} to different
sets $E_i$ in the three factors and allow deletion of residual
coordinates. Here $e$ is the exponent in the factorization and
$g_e$ is a polynomial multiplicity. Use indeterminates $A_0,A_1$
with $A_2=A_0+A_1$. In the full system add $W_i,U_{i,e}$ for
$0\le i\le2$, $1\le e\le r_*$. The relations and the two rows
of polynomial--multiplicity pairs $(F_{j,f},n_{j,f})$ are
\[
 P_i=A_i-W_i\prod_{e=1}^{r_*}U_{i,e}^{e},\qquad
\begin{array}{c|ccc}
 j\backslash f &(i,e)& *1 & *2\\ \hline
0 &(U_{i,e},g_e)&(1,0)&(1,0)\\
1 &(1,0)&(A_1,3\kappa+2)&(A_2,3\kappa+2).
\end{array}
\]
The reduced system sets omitted variables equal to $1$ and deletes
the corresponding $(i,e)$ columns. Both starred columns remain.
Assign $\tau_{A_i}=\log x_i/(4H)$ for $i=0,1$ and $1/4$ to every
other coordinate. Put
\[
 \gamma_0=d(\tau_{A_0}+\tau_{A_1})+(N-2d)/4,\qquad
 \gamma_1=(2\kappa+1)/2.
\]
For a prime $p>k$ take length-$s$ $p$-typical Witt vectors with
indeterminate slots $Z_{l,t}$ for each variable $Z_l$,
$0\le t\le m$, over $\overline{\mathbb F}_p$.
Let $\mathcal P_\omega(v)$ be the span of monomials of weight
at most $v$ for slot weights $\omega_l p^{t-m}$. The subscript $1$
means unit coordinate weights. Let $\mathcal R$ be the image of
the span of monomials of weights in $[1,k]$ on three formal Witt
vectors with unit coordinate weights, under substitution of the
Witt evaluations of the three $P_i$. Write
$\iota_p(F)=\overline F((Z_{l,0}^{p^m})_l)$,
$V_{j,f}=\iota_p(F_{j,f})^{n_{j,f}}$ and $\mathcal N_0=0$.
Products of spaces denote spans of products. Set
\[
\begin{aligned}
 \mathcal D_{j,f}&=
  \big(\langle V_{j,f}\rangle+\mathcal R+\mathcal N_j\big)
              \mathcal P_1(k),\\
 \mathcal N_{j+1}&=\mathcal N_j+
 \left(\mathcal P_1(k)\cap\mathcal P_\tau(\gamma_j)
           \cap\bigcap_f\mathcal D_{j,f}\right),\quad j=0,1 .
\end{aligned}
\]
Primes on spaces denote the reduced system. Assume the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every prime $p>k$ the full system satisfies
$\iota_p((A_1A_2)^{2\kappa+1})\in\mathcal N_2$.
This is the conclusion of \cite[Lemma~7.2]{Sparse} under its
auxiliary certificate for the parameters in use here.
\item Use the general arithmetic vanishing input of
\cite[\S7.2]{Sparse} with cap $K$ and scale $\mathcal H=4H$.
For the reduced integral point $\xi$ and integer $M$ below,
subject to the size, relation and coprimality conditions checked
below and the two margins
\[
 \sum_f n_{j,f}\log F_{j,f}(\xi)
       \ge(\gamma_j+1/k)\mathcal H\quad(j=0,1),
\]
there is a prime $p>k$, $p\nmid M$, for which
$\operatorname{ev}_{p,\xi}(\mathcal N'_2)=0$.
Evaluation uses the slots of $\xi_l\cdot1$ in the Witt ring.
\end{enumerate}

\begin{proof}[Derivation of Hypothesis~\ref{sw:hyp} from \textup{(i)} and \textup{(ii)}]\label{proof:loc42}
Send each omitted vector to $(1,0,\ldots,0)$ by a slot
homomorphism $\Phi$. Surviving monomials lose only weights of
zeroth slots. The two upper bounds persist, and
$\Phi(\mathcal R)\subseteq\mathcal R'$ since Witt evaluation
commutes with substitution of the multiplicative identity.
The lower bound $1$ is imposed on a formal relation monomial
before evaluation, so the identical witness works after substitution.
For each retained column $\Phi(V_{j,f})=V'_{j,f}$. Inductively
$\Phi(\mathcal N_j)\subseteq\mathcal N'_j$ gives
$\Phi(\mathcal D_{j,f})\subseteq\mathcal D'_{j,f}$ in every
retained column, proving the next inclusion for
$\mathcal N_{j+1}$. The induction starts at zero. The polynomial
in \textup{(i)} is fixed by $\Phi$.

Take $M=x_1x_2$ and evaluate at $x_0,x_1$ and the retained
$w_i,u_{i,e}$. The cardinalities are $K$, $3$ and
$2+\sum_i|E_i|$, all at most $K\le k$. We have $s\le k$ and
$2d\le N$. For the cost $B$ of \cite[(3.7)]{Sparse}, the base
$2000k^8+2$ is at most $2^{11+8b_k}$. Taking binary logarithms,
using $Y+1\le2Y$ for $Y\ge1$ and $3<4$, gives successively the
bounds $b_U,b_V,b_A,b_M,b_L,b_F$ above with $C_*=70K$.
Finally $10^4<2^{14}$ and $Y^2+2\le2Y^2$ for $Y\ge2$ give
$B\le2^J\le H$. The degrees are at most
$1+r_*(r_*+1)/2\le k$ and coefficients are $0,\pm1$.
All three relations vanish. The variables are in $[1,x_2]$,
$\log\xi_l\le\tau_l\mathcal H$, and $\log M\le2H$.
The positive values in each row are pairwise coprime, using
$\gcd(x_1,x_2)=1$ in row one. Their logarithms are at most $H$,
and $g_e\le r_*N\le k$, $3\kappa+2\le k$.

If \eqref{sw:row} fails, the row-zero sum is at least
$4H\gamma_0+H\ge4H(\gamma_0+1/k)$. For row one, $x_1\ge x_2/2$
and $H\ge2$ imply $\log M\ge 2H-\log 2\ge3H/2$. Hence
\[
 (3\kappa+2)\log M-4H\gamma_1
 \ge(\kappa/2+1)H\ge4H/k .
\]
Now \textup{(ii)} supplies a prime. By \textup{(i)} and the
inclusion just proved,
\[
 0=\operatorname{ev}_{p,\xi}
 \big(\iota_p((A_1A_2)^{2\kappa+1})\big)
 =\overline M^{\,p^m(2\kappa+1)} ,
\]
contrary to $p\nmid M$.
\end{proof}
Membership is needed for the full system and arithmetic vanishing
for the smaller one. The numerical verification of
\eqref{sw:orders} alone supplies neither input.

\subsection{A one-integer sparsity estimate}
For $r\ge2$ write $\alpha_r=(r-1)/(r+1)$ and set
\begin{align*}
 t_e^*&=\left\lfloor\frac{r-1}{r-e}\right\rfloor,\qquad
 \pi_e=\min\left\{\frac12,
 \frac{2(r-1-t_e^*(r-e))}{(r+1)t_e^*}\right\}
 \quad(2\le e<r),\\
 D_r&=1+\left\lfloor\sum_{e=2}^{r-1}\pi_e\right\rfloor,
 \qquad \pi_1=\pi_r=0 .
\end{align*}

\begin{lem}\label{sw:sparse}
Every positive integer $Z$ has a factorization
$Z=w\prod_{e\in E}u_e^e$ with $|E|=r-D_r$,
$E\subseteq\{2,\ldots,r\}$, pairwise coprime $u_e$, and
\[
 \sum_{e\in E}(e-1)\log u_e
 \ge \alpha_r\big(\log Z-\log\operatorname{rad}Z\big).
\]
\end{lem}
\begin{proof}\label{proof:loc43}
For a prime of valuation $v\ge1$ take $t=\lceil v/(r+1)\rceil$,
$e=\min(r,\lfloor v/t\rfloor)$ and $h=v-te$. The loss
$(v-1)-(e-1)t$ equals $h+t-1$. When $v<t(r+1)$ we have
$h\le t-1$, so this loss is at most $2(t-1)\le2(v-1)/(r+1)$.
When $v=t(r+1)$ it is $2t-1\le2(v-1)/(r+1)$.
For $2\le e<r$ the inequalities
$(t-1)(r+1)+1\le v\le t(e+1)-1$ give $t\le t_e^*$.
The expression $2(v-1)/(r+1)-(h+t-1)$ decreases with $h$
for fixed $e,t$. Substituting $h=t-1$ shows that after
division by $t$ it is at least
$2((r-1)/t-(r-e))/(r+1)\ge\pi_e$.

Place consecutive half-open intervals of lengths $\pi_e$ in
increasing order starting at zero. For a uniform shift
$\xi\in[0,1)$, mark the indices whose intervals contain a point
of $\xi+\mathbb Z$. Each mark has probability $\pi_e$, and
adjacent indices cannot both be marked because their intervals
have combined length at most one. At least $D_r-1$ indices
are marked. For a marked $e$ replace it by $e-1$, keeping $t$.
This reduces the contribution by $t$ and increases the residual
valuation by $t$. The expected contribution at the given prime
is at least $\alpha_r(v-1)$ by the preceding computation.
Multiply by $\log p$ and sum over the primes. Some shift
attains the mean or more. Absorb all assignments to $1$ into
$w$ and put $p^t$ in the single surviving factor assigned
to that prime otherwise. There are at most $r-D_r$ factors,
which can be padded with ones. This also handles $Z=1$.
\end{proof}

\subsection{Two powers and a free difference}
Let $A=|a|^n$, $B=b^m$, $Z>0$, where $a,b$ are nonzero
integers with $b>0$ and $n,m\ge2$. Assume that these three
integers in some order form a positive coprime sum. Write
$C=\max(A,B,Z)$ and $H=\log C$. The symbols $m$ and $b$
in this subsection denote a power exponent and a base,
respectively.

\begin{prop}[A conditional bound for the free factor]\label{sw:power}
Assume Hypothesis~\ref{sw:hyp}. Fix $0<\theta<1$ and
$r\ge\max(n,m)$. Choose either of the following two settings.
\begin{enumerate}
\item For unrestricted bases set
$\sigma=1/n+1/m$, $\eta=0$, $r_*=r$ and $K=r-D_r+5$.
\item If $b$ is supported on at most $h_0$ primes of product
at most $P$, take $r_*\ge r$, $K=r-D_r+5+h_0$,
$\sigma=1/n$ and a positive $\eta$ satisfying
$2/(r_*+1)+(\log P)/H\le\eta$.
\end{enumerate}
Suppose \eqref{sw:orders} and $H\ge2^J$ hold, $3\le K\le k$,
and
\begin{equation}\label{sw:margin}
 \left(2+1-\sigma-\theta-\frac{2(1-\theta)}{r+1}-\eta\right)d
 \ge N+12s^2+1 .
\end{equation}
Then $\operatorname{rad} Z>C^\theta$.
\end{prop}
\begin{proof}\label{proof:loc44}
Write the ordered sum as $x_0+x_1=x_2$ with $x_0\le x_1$.
Assume $\log\operatorname{rad}Z\le\theta H$.
Use Lemma~\ref{sw:sparse} on $Z$ and retain its residual.
For $A$ use the single exponent $n$ and base $|a|$, fixing the
residual to one. Its contribution to
$S=\sum_{i,e}(e-1)\log u_{i,e}$ is $(1-1/n)\log A$.
In the first setting treat $B$ in the same manner with exponent
$m$. In the second setting use the initial assignment of
Lemma~\ref{sw:sparse} with cutoff $r_*$ at each prime of $B$,
without random deletion. The contribution of $B$ is then at least
\[
 \alpha_{r_*}(\log B-\log\operatorname{rad}B)
 \ge \log B-\left(\frac{2}{r_*+1}+\frac{\log P}{H}\right)H.
\]
There are at most $h_0$ distinct assigned exponents, with one
extra residual. If $h_0>r_*$ one may replace $h_0$ by $r_*$
in the coordinate count and use monotonicity of $J$ in $K$.
Unused exponent coordinates may be filled with ones.
In particular the second setting includes $b=1$.
Cross-factor coprimality follows from that of $A,B,Z$.

In both settings the total loss relative to $\log(ABZ)$ is
bounded by
\[
 (\sigma+\eta)H+(1-\alpha_r)\log Z+
 \alpha_r\log\operatorname{rad}Z
 \le\left(\sigma+\eta+\theta+
              \frac{2(1-\theta)}{r+1}\right)H .
\]
Since $\log(ABZ)=\log(x_0x_1)+H$ and
$\sum_{i,e}e\log u_{i,e}\le3H$, we obtain
\begin{align*}
 \sum_{i,e}g_e\log u_{i,e}
 &\ge d S-12s^2 H\\
 &\ge d\log(x_0x_1)+(N-2d+1)H
\end{align*}
by \eqref{sw:margin}. This contradicts \eqref{sw:row}.
\end{proof}

\subsection{Rational fifth-power parameters}
For coprime integers $a,b$, with $b>0$, $a\ne0$ and $a\ne b$,
put $x=a/b$, $X=\max(|a|,b)$ and $Z=|a^5-b^5|$. Two of
$|a|^5,b^5,Z$ add to the third, for either sign of $a$.
Coprimality follows by reduction at every prime dividing $ab$.
Here $X^5\le C\le2X^5$. Set
\[
 R(x)=\prod_{\substack{p\mid Z\\p\ne2,5}}p,
 \qquad T_0(y)=y,\quad T_{i+1}(y)=2^{T_i(y)} .
\]

\begin{cor}[Conditional contact bounds]\label{sw:rows}
Assume Hypothesis~\ref{sw:hyp}. In each row of the table,
$X\ge T_3(U)^{1/5}$ implies
\[
 R(x)> X^{3+\epsilon-5\delta}/10 .
\]
Here $\epsilon=0$ allows arbitrary $b$, and $\epsilon=1$
requires $b$ to be a power of $5$, including $1$.
\[
\begin{array}{ccccrrr}
 \epsilon&\delta&r&s&D_r&K&U\\ \hline
 0&1/9&686&2527697222&156&535&153.931\\
 0&4/35&618&1364563251&141&482&151.063\\
 0&117575/10^6&600&728512771&137&468&148.264\\
 1&116737/10^6&384&841984726&88&302&148.265\\
 0&11999/10^5&570&474340462&130&445&146.299\\
 0&1/8&570&198718776&130&445&142.469\\
 0&12857/10^5&504&115821130&115&394&139.919\\
 0&199999/10^6&240&100655&55&190&107.684\\
 1&1/3&8&100000&2&12&103.671
\end{array}
\]
\end{cor}
\begin{proof}\label{proof:loc45}
Use Proposition~\ref{sw:power} with $n=m=5$,
$\theta=(3+\epsilon)/5-\delta$ and
$\sigma=(2-\epsilon)/5$. When $\epsilon=1$ take
$h_0=1$, $P=5$, $r_*=10^{10}$ and $\eta=10^{-9}$.
The required inequality follows from $H>2^{35}$ and
$2/(10^{10}+1)+2/2^{35}<10^{-9}$.
For the other rows take $r_*=r$ and $\eta=0$.

We specify the exact comparisons so they can be checked without
rounding logarithms. For $1\le u\le2$ let
\[
 L_-(u)=2\sum_{i=0}^{19}\frac{1}{2i+1}
            \left(\frac{u-1}{u+1}\right)^{2i+1}.
\]
Integration of the geometric series for $2/(1-y^2)$ from zero
to $(u-1)/(u+1)$ gives $L_-(u)\le\log u$. Put
$j=\lfloor\log_2 s\rfloor$ and
\[
 L_0=j L_-(2)+L_-(s/2^j)+2.754,\qquad
 d=\left\lfloor\frac{N(L_0-1.2681443)}{2L_0}\right\rfloor .
\]
For each row integer substitution after clearing denominators
gives $1\le d<N/2$, $2L_0(d+1)\le N(L_0-1.074)$ and
\[
 \bigl(2+\delta-2(1-\theta)/(r+1)-\eta\bigr)d
 \ge N+12s^2+1,\qquad
 2^{1000U-1}<(J+1)^{1000}<2^{1000U}.
\]
The verifications are implemented in
\texttt{verify\_selective\_witt.py}.
The first two checks imply \eqref{sw:orders} because
$1-c/L$ increases with $L$ for $c>0$. The third is
\eqref{sw:margin}. The last yields $J+1<2^U$, hence
$H\ge\log T_3(U)=(\log 2)2^{2^U}>2^J$.
Finally $10R(x)\ge\operatorname{rad}Z>C^\theta\ge X^{5\theta}$.
\end{proof}

\subsection{A common height test for the parity bounds}
\label{sec:height-parity}

\begin{thm}[Calibration of the exceptional heights]\label{thm:calib28}
An exceptional rational pair of maximum height $M$ satisfies
\[
                              M<T_3(138.5)^{1/5}
\]
using the formally proved logarithmic radical inequality of
\cite{abcQ,WittLean}. The product inequality of \cite{abcQ} gives
the alternative bound
\[
                   M<1+10^{12}T_3(138)^5<T_3(139)^{1/5}.
\]
Under the additional two-row Hypothesis~\ref{sw:hyp} one has the
sharper bound $M<T_3(107.684)^{1/5}$.
\end{thm}
\begin{proof}\label{proof:loc46}
Suppose $F\ge10^{100}$ satisfies
the following two tests for every admissible label $x$ of
height $L$:
\begin{align}
 L\ge F&\quad\Longrightarrow\quad R(x)>10L^2,\label{sw:large}\\
 L\ge\sqrt F,\quad \operatorname{den}(x)\in5^{\mathbb Z_{\ge0}}
 &\quad\Longrightarrow\quad R(x)>L^{7/3}/10 .
 \label{sw:restricted}
\end{align}
Then any exceptional pair has $M<F$.
Here exceptional excludes identical positions and reciprocity in
type $4$.

Indeed let $M\ge F$. For equal types, \eqref{sw:large}
contradicts Proposition~\ref{prop:resbound}. For mixed types
write $X=H(t)$ for the type $3$ height, $Y=H(u)$ for type $4$.
The first alternative of Proposition~\ref{prop:resmixedheight}
would give $10M^2<40M^{5/3}$, which is impossible.
Thus $R(t)=R(u)=R$ and the denominator of $t$ is supported
on five. If $X<\sqrt F$, then $Y=M$, and
$R\le4\max(M^{3/2},M^{17/12})<10M^2$. Otherwise
$X<(10R)^{3/7}$ and $Y\le M<(R/10)^{1/2}$.
The exponents in the second alternative satisfy
\[
 \frac37+\frac12=\frac{13}{14},\qquad
 \frac{9}{14}+\frac13=\frac{41}{42}.
\]
Hence $R<40 R^{41/42}$, contrary to $R>10M^2\ge10^{201}$.

We first verify the two tests using only the uniform
logarithmic radical inequality in the \hyperref[par:leanlog]{uniform logarithmic bound}.
Put $F=T_3(138.5)^{1/5}$. Since $T_2(138.5)>2^{20}$,
one has $F>10^{400}$ and $\sqrt F>10^{200}$.
For a primitive rational label of height $L$ let
$C=C(x)$ and $Q=Q(x)$, in the notation of the introduction.
As before $C\ge L^5$ and $Q\le10L^2 R(x)$.
If \eqref{sw:large} fails at $L\ge F$, then
\[
 Q\le100 L^4\le L^{4+1/200}\le C^{801/1000}.
\]
Here $L^{1/200}\ge100$ and $4+1/200=5(801/1000)$.
Taking $\delta=199/1000$ in the formalized logarithmic
height implication yields
\[
 C\le T_3(78+12000/199)<T_3(138.5)\le L^5\le C,
\]
a contradiction, where $78+12000/199<277/2$.

For $L\ge\sqrt F$ whose denominator is supported on five,
the improved radical estimate $Q\le50L R(x)$ holds. Failure
of \eqref{sw:restricted} would give
\[
 Q\le5L^{10/3}\le L^{10/3+1/60}\le C^{67/100},
\]
because $L\ge 5^{60}$ and $10/3+1/60=5(67/100)$.
Using $\delta=33/100$ gives $C\le T_3(78+1200/33)<T_3(115)$.
On the other hand $C\ge L^5\ge T_3(138.5)^{1/2}>T_3(115)$.
The final comparison follows from
$2^{138.5}-2^{115}>1$, hence $T_2(138.5)>2T_2(115)$.
This contradiction proves the second test. Consequently
$M<F$, establishing the first bound with the stated Lean
arithmetic input.

Under Hypothesis~\ref{sw:hyp} the last two rows of
Corollary~\ref{sw:rows} allow
\[
 F=T_3(107.684)^{1/5}.
\]
In fact $L^{1/200000}>100$ for $L\ge F$,
so $R(x)>L^{2+1/200000}/10>10L^2$.
For the second test,
$T_3(103.671)^2<T_3(107.684)$ follows already from
$T_2(104.671)=T_2(103.671)^2>2T_2(103.671)$.

The product branch of the same formally proved theorem of
Alp\"oge, Anonymous and Claude \cite{abcQ} gives every coprime
positive sum $A+B=C$ the rational inequality
\[
 C\le T_3(12n+90)\operatorname{rad}(ABC)^{1+1/(n+1)}
 \quad(n=2,4).
\]
For $L=H(a/b)$ we have $C\ge L^5$ and
$\operatorname{rad}(ABC)\le10L^2 R(a/b)$.
If \eqref{sw:large} fails, then taking $n=4$ yields
\[
 L^5\le T_3(138)(100L^4)^{6/5},
 \qquad L\le10^{12}T_3(138)^5 .
\]
For $b$ supported on five the upper bound on the radical
improves to $50L R(a/b)$. Thus failure of
\eqref{sw:restricted} gives, by taking $n=2$,
\[
 L^5\le T_3(114)(5L^{10/3})^{4/3},
 \qquad L\le5^{12/5}T_3(114)^{9/5}.
\]
Consequently one can use $F=1+10^{12}T_3(138)^5$ in the tests.
This alternative does not use Hypothesis~\ref{sw:hyp}.

For the comparisons, $T_2(139)=T_2(138)^2$, so
$5(1+12\log_2 10+5T_2(138))<T_2(139)$.
Similarly $T_2(138)>2T_2(114)$ and
$10^6>5^{12/5}$ give the second test for all $L\ge\sqrt F$.
\end{proof}

\phantomsection\label{cor:direct30}
\paragraph{A direct test at one parameter.}
Suppose one of the two labels $x$ attains maximum height $M$ and
\[
 M\ge2^{38},\qquad C(x)\le8409Q(x)(\log Q(x))^3 .
\]
Then a nonzero homomorphism forces identical positions or type $4$ reciprocity.
\begin{proof}\label{proof:loc47}
Write $Q=Q(x)$ and suppose the pair exceptional. For equal types
Proposition~\ref{prop:resbound} gives $Q\le 10 M^2 R(x)\le20M^4$.
Thus $M^5\le C(x)$ implies
\[
       M\le8409\cdot20(3+4\log M)^3 .
\]
The ratio $M/(3+4\log M)^3$ increases for $3+4\log M>12$.
At the lower endpoint $3+152\log 2<109$ and
$8409\cdot20\cdot109^3<2^{38}$, a contradiction.

For a mixed pair Theorem~\ref{thm:onesidemixed} already gives
$M>10^{23}>2^{48}$. Proposition~\ref{prop:resmixedheight}
therefore gives $R(x)\le4 M^{13/6}$ and $Q\le40M^{25/6}$.
Together with $C(x)\ge M^5$ this would give
\[
 M^{5/6}\le8409\cdot40(4+(25/6)\log M)^3 .
\]
The ratio of the left side to the cubed factor is increasing
for $M\ge2^{48}$ by logarithmic differentiation. At $M=2^{48}$,
$4+200\log2<143$ and $8409\cdot40\cdot143^3<2^{40}$, a contradiction.
\end{proof}

The shape of this test is motivated by comparing a Frey height
with a conductor radical. Here $8409$ is a chosen numerical
constant, not a theorem about all Frey curves. Neither the test
nor the preceding proof assumes a statement of inter-universal
Teichm\"uller theory. A translation of terminology alone would
supply no bound on $C$.

\subsection{A contact of order at most two}
\label{sec:hotta-contacts}

The following application concerns the order of a contact without
a restriction on its residue characteristic. We state the two
numerical inputs so that the dependence on spectral estimates is
explicit. An integer is $j$-full if every prime occurring in its
absolute value has valuation at least $j$. A unit is $j$-full.

\begin{hyp}[Two spectral bounds for primitive sums]\label{hotta:input}
Let $A=B+C$ be a primitive relation of nonzero integers,
$A$ be $3$-full, and $B,C$ be $5$-full. Write
$M=\max(|A|,|B|,|C|)$. Assume
\[
 |A|\le M/2\ \Longrightarrow\ M<2^{61},
 \qquad
 |A|\ge M/2\ \Longrightarrow\ M<2^{94}.
\]
\end{hyp}

These cutoffs are the respective specializations of
Hotta \cite[\S4.3, (4.2), and \S6, table following (6.1)]{HottaPowers}.
In the first range the two remaining terms have opposite signs
and magnitudes at least $M/2$, as required in the degree-six
calculation. For the second range the two remaining terms are
$4$-full. The degree-twelve calculation gives $2^{85}$ when
$|A|=M$ and $2^{94}$ otherwise. Indeed, if $|A|\le M/2$, one of $B,C$ has magnitude $M$.
For instance, if $|B|=M$, then $|C|=|A-B|\ge M-|A|\ge M/2$ and
$BC=B(A-B)\le |B||A|-B^2<0$. The case $|C|=M$ follows by
interchanging the summands. In the other range, change signs if
necessary to make $A$ positive. Then $A=B+C$ with primitive
entries, $v_p(B),v_p(C)\ge5$ at their respective prime divisors,
hence both meet the weaker lower bound four. The larger cutoff
covers both subcases since $2^{85}<2^{94}$.
This is a reduction to the two spectral estimates. We retain
them as external inputs throughout.

\begin{prop}\label{hotta:pair}
For coprime integers $a,b$ with $ab(a-b)\ne0$ there exists
a prime $p$ with
\[
 v_p(a^5-b^5)\in\{1,2\}
\]
if Hypothesis~\ref{hotta:input} holds.
Independently of that hypothesis the assertion holds for
$\max(|a|,|b|)\le2^{19}$ by a finite search, and for
\[
                \max(|a|,|b|)\ge T_3(53.449)^{1/5}
\]
by the closed weak Campana bound of \cite{WittLean}.
\end{prop}
\begin{proof}\label{proof:loc48}
Suppose every occurring order is at least three. Put
$A=a^5-b^5$, $B=a^5$, $C=-b^5$, so $A=B+C$. The relation is
primitive by coprimality, and the absolute values are positive
and pairwise coprime. One of the three equals the sum of the other
two. The first is $3$-full and the other two are $5$-full.
In particular the triple $(|A|,|B|,|C|)$ satisfies the weak
Campana signature $(3,3,4)$, without a requirement on which
entry is largest. The closed Lean export of \cite{WittLean},
declaration \texttt{WittABCIndependent.campanaClosed} in
\texttt{Logs/ClosureNanoda.txt}, gives
\[
 \max(|a|,|b|)^5\le \max(|A|,|B|,|C|)<T_3(53.449).
\]
This proves the large-height assertion without
Hypothesis~\ref{hotta:input}. The interval left by the finite
search and this last bound need not be empty.

If Hypothesis~\ref{hotta:input} holds, it applies to the
original primitive signed relation. Both spectral estimates imply
$\max(|A|,|B|,|C|)<2^{94}$. Thus
$\max(|a|,|b|)<2^{94/5}<2^{19}$, so it suffices to test the
inclusive range of height $X=2^{19}$.

Interchange $a,b$ and apply common negation as necessary to
arrange $k=a-b>0$ and $a+b\ge0$. Write
\[
 \Phi=\frac{a^5-b^5}{a-b},\qquad f=\gcd(k,5),\qquad q=\Phi/f .
\]
If $p\mid\Phi$ and $p\ne5$, then $p\nmid ab$ and
$a/b$ has exact order five modulo $p$. Indeed if $p\mid a-b$
then $\Phi\equiv5b^4\not\equiv0\pmod p$.
Therefore $p\equiv1\pmod5$ and $p\nmid k$.
Reduction modulo five gives $\Phi\equiv(a-b)^4\pmod5$,
and when $5\mid k$ the binomial expansion of $(b+k)^5-b^5$
gives $v_5(\Phi)=1$. Thus $kf$ and $q$ are coprime and both
must be $3$-full. Also $q\le5X^4$ by the five monomials of $\Phi$.

The program \texttt{cubic\_contacts.cpp} first sieves the primes
$p\equiv1\pmod5$ with $p^3\le5X^4$. Starting at $1$ it
adjoins powers $p^j$ for $j\ge3$ in strictly increasing order of
the primes, stopping a branch as soon as the product exceeds
$5X^4$. Unique factorization gives every possible $q$. The
program then loops over $1\le k\le2X$ with $kf$ $3$-full and
$\lceil k/2\rceil\le a\le X$, setting $b=a-k$.
It excludes $b=0$ and $\gcd(a,k)>1$. Membership in the stored
set is tested by exact integer equality, including when hashes
coincide. The counts are
\[
\begin{array}{lr}
 \text{Sieved primes}&1\,061\,093\\
 \text{Distinct values of }q&1\,924\,104\\
 \text{Admissible differences }k&384\\
 \text{Pairs before the coprimality test}&146\,160\,678\\
 \text{Coprime pairs}&72\,299\,846\\
 \text{Matches}&0 .
\end{array}
\]
There is no overflow. The signed fifth-power difference has
absolute value at most $2^{96}$. The product in the final
iteration of the prime-power loop is at most
$5X^4(5X^4)^{1/3}<2^{105}$, within the unsigned $128$-bit
range. This proves the claimed exclusion.
\end{proof}

The proposition allows $p=2,3,5$ and the contact may lie over
$a\equiv b\pmod p$. At $a/b=-1$ the only such prime is $2$.
Thus the result by itself does not give a prime of exact
multiplicative order five for $a/b$.

\section{A large set of parameters with explicit isogeny classes}\label{sec:thinlabels}

The congruences of Proposition~\ref{pp:congruence} also give an asymptotic result which needs no uniform conjecture on heights. We first isolate a condition on the label of larger height alone. We then count its failures by separating congruences modulo prime powers from rational points on quadratic twists of one elliptic curve. All constants in this section are independent of the tuple length unless a subscript indicates otherwise.

For $t=a/b\in\U(\Q)$ in lowest terms with $b>0$, write
\[
 V(t)=\Phi_5(a,b)=a^4+a^3b+a^2b^2+ab^3+b^4,
 \qquad L(t)=\prod_{\substack{p\mid V(t)\\p\ne5}}p .
\]
In particular $L(t)$ is unchanged on replacing $t$ by $1/t$. The identities for the cyclotomic quotient give
\begin{equation}\label{eq:vcmp28}
            \tfrac12 H(t)^4\le V(t)\le 5 H(t)^4 .
\end{equation}
The lower estimate follows from the leading or trailing monomial for $a>0$. For $a<0$ use $(|a|^5+b^5)/(|a|+b)$. Define
\[
 \mathcal G=\{t\in\U(\Q): H(t)\le 10000
                \ \text{or}\ L(t)>2H(t)^3\}.
\]

\begin{prop}[A test at one end of a pair]\label{prop:oneend28}
If $t\in\mathcal G$ and $H(u)\le H(t)$ for $u\in\U(\Q)$, then
\[
 \Hom(P_{v,t},P_{w,u})\ne0
 \quad\Longleftrightarrow\quad
 (v=w,\ t=u)\ \ \text{or}\ \ (v=w=4,\ tu=1).
\]
\end{prop}
\begin{proof}\label{proof:loc49}
When $H(t)\le 10000$, both arguments lie in Proposition~\ref{prop:box}. Otherwise set $X=H(t)$ and assume a nonzero homomorphism. The number $V(t)$ is odd, since $a,b$ are coprime. A prime $p\ne5$ dividing it does not divide $a-b$, as the value at $a=b$ is $5b^4$. Thus the contact multiplicity $e_p(t)=\nu_p(a^5-b^5)$ equals $\nu_p(V(t))$. If every one of these exponents were divisible by five then $L(t)^5\le V(t)\le5X^4$, contradicting $L(t)>2X^3$. We can apply Proposition~\ref{pp:congruence}.

Write $u=c/d$ in lowest terms. The first congruence of \eqref{pp:constraint} at the primes of $L(t)$ gives the following divisibilities:
\[
\begin{array}{c|cccc}
\gamma&1&-1&2&-2\\ \midrule
\text{integer divisible by }L(t)&ad-bc&ac-bd&a^2d-b^2c&a^2c-b^2d .
\end{array}
\]
Each displayed integer has absolute value at most $2X^3$, so the corresponding one vanishes. The last two cases would give $H(u)=X^2>X$. In the first two cases $u=t$ or $u=1/t$, with equal multiplicities at the reference prime. Hence $r=1$ in \eqref{pp:constraint}, so $v^2=w^2$ modulo five and $v=w$. For type $3$ in the reciprocal case equality of counted poles forces the supports of $a$ and $b$ away from five to agree. Coprimality gives $t=\pm5^j$ with $j\in\Z$, and $X>1$ implies $j\ne0$. Lemma~\ref{pp:five} excludes this case. The converse uses the identity and the reciprocal isomorphism of Proposition~\ref{prop:rec}.
\end{proof}

\subsection{Uniformity on quartic twists}
For an integer $n\ge1$ let $\omega(n)$ be its number of distinct prime factors. All logarithms in this subsection are natural. We include the uniformity argument because a finiteness theorem for any one twist does not suffice as $n$ varies.

\begin{lem}\label{lem:twist28}
Let $f\in\Q[x]$ be a fixed separable polynomial of degree four. Uniformly for positive squarefree $n\le5B^4$ and $B\ge2$,
\[
 \#\{x\in\Q:H(x)\le B,\ f(x)\in n\Q^2\}
               \ll_{f,\epsilon} B^\epsilon\qquad(\epsilon>0).
\]
\end{lem}
\begin{proof}\label{proof:loc50}
Let $C$ be the smooth model of $y^2=f(x)$, let $\iota$ change the sign of $y$, and put $E_0=\operatorname{Jac}(C)$. Riemann--Hurwitz for the four branch points gives genus one. The rationally defined morphism
\[
               \delta:C\longrightarrow E_0,\qquad
                        P\longmapsto[P-\iota(P)]
\]
has degree four. Indeed, taking a geometric branch point as origin identifies $\iota$ with negation, since $P+\iota(P)$ is linearly equivalent to twice that branch point. In these coordinates $\delta$ is multiplication by two. No rational origin on $C$ is required. Choose a fixed integral short Weierstrass model
$E_0:y_E^2=x_E^3+A x_E+C_0$ of nonzero discriminant $\Delta$. The function $x_E\circ\delta$ is invariant under $\iota$, so it is a fixed rational function of $x$ over $\Q$. Thus the logarithmic height of this coordinate is $O_f(\log(2B))$, by evaluating a fixed coprime homogeneous numerator and denominator. We allow the point at infinity, of height zero.

For $f(x)=nw^2$ with $w\in\Q$, take $P=(x,\sqrt n w)$ and $Q=\delta(P)$. Then $\tau Q=\chi_n(\tau)Q$ for every Galois element $\tau$, where $\chi_n$ is the quadratic character of $n$, trivial for $n=1$. These points form a group $\Gamma_n$ identified with the rational points of the quadratic twist. The canonical height on the fixed curve satisfies
\begin{equation}\label{eq:topheight28}
           \widehat h(Q)=\tfrac12 h(x_E(Q))+O_f(1)\ll_f \log(2B)
\end{equation}
by \cite[Ch.~VIII, \S9]{Sil28}. Torsion points in the union of these groups form a finite set, since their degree is at most two and their heights are bounded on the fixed curve.

For a nontorsion $Q\in\Gamma_n$ write $x_E(Q)=u/v$, $v>0$, $\gcd(u,v)=1$, and $y_E(Q)=\sqrt n\,z$ with $z\in\Q^\times$. Then
\[
        n(v^2z)^2=v(u^3+Auv^2+C_0v^3)\ne0.
\]
The rational number $v^2z$ is integral because $n$ is squarefree. The absolute value on the right is at most $(1+|A|+|C_0|)\max(|u|,v)^4$. Consequently $\widehat h(Q)\ge\frac18\log n-O_f(1)$. For bounded $n$ the positive minimum for nontorsion points follows from Northcott's theorem and the vanishing criterion for canonical height. Decreasing the constant gives
\begin{equation}\label{eq:bottomheight28}
          \widehat h(Q)\ge c_f\log(2n),\qquad c_f>0 .
\end{equation}

For completeness the rank $r_n$ of $\Gamma_n$ satisfies $r_n\ll_f1+\omega(n)$. Take the fixed number field $K=\Q(E_0[2])$. The quadratic twist $E_n$ has the same two-torsion module, and the rank over $\Q$ is at most its rank over $K$. Over $K$ the Kummer injection for multiplication by two takes
\[
 E_n(K)/2E_n(K)\lhook\joinrel\longrightarrow
 H^1(K,E_n[2])\simeq(K^\times/K^{\times2})^2 .
\]
Use the weak Mordell--Weil argument of \cite[Ch.~VIII, \S\S1--2]{Sil28}. Outside the set $S$ of primes over $2n\Delta$ the twist has good reduction, and multiplication by two on the abelian scheme is finite \'etale. A local point extends by properness and its halves lie in an unramified extension. Both square classes therefore have even valuations outside $S$. The space of such square classes fits into the exact sequence
\[
 0\longrightarrow\mathcal O_{K,S}^\times/
          (\mathcal O_{K,S}^\times)^2
 \longrightarrow K(S,2)
 \longrightarrow\operatorname{Cl}(\mathcal O_{K,S})[2]
 \longrightarrow0 .
\]
Here $K(S,2)$ denotes the indicated subgroup of $K^\times/K^{\times2}$, and the last arrow sends an element with principal ideal $\mathfrak a^2$ away from $S$ to the class of $\mathfrak a$. This description proves exactness. The class group is a quotient of the fixed class group of $K$ and the unit dimension modulo squares is $O_K(1+|S|)$ by the unit theorem. Since $|S|\ll_f 1+\omega(n)$, the rank estimate follows.

The canonical height is the square of a Euclidean norm on $\Gamma_n$ modulo torsion. Distinct lattice points have distance at least $\sqrt{c_f\log(2n)}$ by \eqref{eq:bottomheight28} on their difference. Packing disjoint balls of half this radius around the points of \eqref{eq:topheight28} and comparing volumes in dimension $r_n$ gives
\[
 \#\{Q\text{ obtained above}\}
   \ll_f\left(1+C_f\sqrt{\frac{\log(2B)}{\log(2n)}}\right)^{r_n}.
\]
For $r_n=0$ use just the torsion bound. Write $b_0=\log(2B)$ and $d_0=\log(2n)$. If $d_0\le\sqrt{b_0}$, the logarithm of the upper bound is $O_f(\sqrt{b_0}\log(2b_0))$. Otherwise the factorial bound $\omega(n)!\le n$ gives $r_n\ll_f d_0/\log(2b_0)$ for large $B$. As $0<d_0/b_0\le6$ and $z\log(1+C_f/\sqrt z)$ is bounded for $0<z\le6$, the logarithm is $O_f(b_0/\log(2b_0))$. Both estimates are $o_f(\log B)$ uniformly. Finally each $Q$ has at most four preimages under $\delta$, proving the assertion.
\end{proof}

\subsection{Counting the missing labels}
The next bound is for the failure of the elementary radical test. A failed test does not establish an isogeny.

\begin{prop}\label{prop:thin28}
For every $\epsilon>0$,
\[
  \#\{t\in\U(\Q):H(t)\le B,\ L(t)\le 2H(t)^3\}
                    \ll_\epsilon B^{4/3+\epsilon}.
\]
\end{prop}
\begin{proof}\label{proof:loc51}
Work first on $B/2<H(t)\le B$. Write $V=V(t)=nD^2$, with $D>0$ integral and $n$ squarefree, and set
\[
        U=\prod_{p^e\parallel V,\ e\ge2}p^e.
\]
By \eqref{eq:vcmp28} and $\operatorname{rad}(V)\le5L(t)$, failure of the test implies
\[
      \frac{U}{\operatorname{rad}U}
        =\frac{V}{\operatorname{rad}V}
        \ge\frac{H(t)}{20}>\frac B{40}.
\]
For each $p\mid D$, the exponent of $p$ in $U$ is $2\nu_p(D)$ or $2\nu_p(D)+1$. In particular $\operatorname{rad}U=\operatorname{rad}D$, and there are at most $2^{\omega(D)}$ choices for $U$. A prime $5$ cannot divide $U$: divisibility of $V$ by five forces $a\equiv b\pmod5$ with $5\nmid b$, and expansion gives $V\equiv5b^4\pmod{25}$. The denominator $b$ is invertible modulo $U$. The roots of $\Phi_5(x,1)$ modulo each $p\mid U$ are simple, as they are fifth roots of unity in characteristic different from five. Hensel lifting and the Chinese remainder theorem give at most $4^{\omega(U)}$ residue classes of $a/b$ modulo $U$.

For each class, distinct primitive vectors $(a,b),(a',b')$ with positive denominators have nonzero determinant divisible by $U$. Their norms are at most $\sqrt 2 B$. Thus the distance between their angles in the upper half-plane is at least $U/(2B^2)$, by the determinant formula and $|\sin \theta|\le|\theta|$. This gives $O(1+B^2/U)$ labels per class, including when only one vector occurs.

For $D\le B^{4/3}$ the constant terms of this last estimate sum to
$O(\sum_{D\le B^{4/3}}8^{\omega(D)})\ll_\epsilon B^{4/3+\epsilon}$, by the factorial estimate used above. In the remaining term each $U$ determines $D$ uniquely. For any $0<\eta<1$ we may extend the sum to all integers $U$ with each prime exponent at least two. On the original range $(40U/(B\operatorname{rad}U))^{1-\eta}>1$, whence
\[
 B^2\sum_{U/\operatorname{rad}U>B/40}\frac{4^{\omega(U)}}{U}
 \le 40^{1-\eta}B^{1+\eta}
       \prod_p\left(1+4\sum_{e\ge2}p^{-1-(e-1)\eta}\right)
 \ll_\eta B^{1+\eta}.
\]
Here the sum on the left retains the exponent condition. The Euler product converges by comparison with $\sum_p p^{-1-\eta}$. Take $\eta=1/4$.

When $D>B^{4/3}$ one has $n\le5B^{4/3}$ and
$\Phi_5(t,1)=n(D/b^2)^2$. Lemma~\ref{lem:twist28} bounds the number of labels for each $n$ by $O_\epsilon(B^\epsilon)$. Summation over $n$ proves the claim on this interval. Summing the geometric series of dyadic bounds proves the proposition.
\end{proof}

\subsection{Lists of growing length}
Call an unordered pair of distinct admissible rational labels exceptional if a nonzero geometric homomorphism between their positions occurs other than the reciprocal relation in type $4$. Write $N=N_B$ and $(m)_r=m(m-1)\cdots(m-r+1)$ with $(m)_0=1$. For nonnegative integral $m$ set $(m)_r=0$ when $r>m$.

\begin{thm}\label{thm:dense28}
There are $O_\epsilon(B^{4/3+\epsilon})$ exceptional unordered pairs with both heights at most $B$. Uniformly for $1\le r\le N$, the failure probability of Corollary~\ref{thm:count} satisfies
\[
 0\le p_r(B)-\left(1-\frac{2^r((N-1)/2)_r}{(N)_r}\right)
      \ll_\epsilon r(r-1)B^{-8/3+\epsilon}.
\]
In particular, for each fixed $r$,
\[
      p_r(B)=\frac{r(r+1)}{2N_B}
                      +O_{r,\epsilon}(B^{-8/3+\epsilon}).
\]
If $r/\sqrt{N_B}\to c\in[0,\infty)$, the probability of separation tends to $e^{-c^2/2}$. For any fixed $\eta>0$ and $r\le B^{4/3-\eta}$, the type $3$ surfaces alone are separated with probability tending to one. None of these statements assumes a conjectural height bound.
\end{thm}
\begin{proof}\label{proof:loc52}
Choose a label of maximal height in an exceptional pair, resolving ties arbitrarily. By Proposition~\ref{prop:oneend28} it fails the radical test. By \eqref{eq:TM} and the Thue--Mahler estimate in the proof of Corollary~\ref{thm:count}, each such label has $B^{o(1)}$ possible partners. Proposition~\ref{prop:thin28}, with a smaller $\epsilon$, gives the pair bound.

By Proposition~\ref{pp:single} the unique individually bad label is $-1$. Inversion fixes only this label in $\U(\Q)$ and permutes the height box. Every separated list must avoid $-1$ and take at most one member of each of the $(N-1)/2$ reciprocal pairs. Exactly $2^r((N-1)/2)_r$ ordered lists satisfy these two restrictions. Every additional failure contains an exceptional pair. A fixed unordered pair occurs in a uniformly chosen ordered list of distinct labels with probability $r(r-1)/(N(N-1))$ for $N\ge2$. The union bound and $N\asymp B^2$ give the asserted inequality. For $N=1$ the only list is the bad singleton.

For $r=O(\sqrt N)$ and large $N$ we have
\[
 \log\frac{2^r((N-1)/2)_r}{(N)_r}
    =\sum_{j=0}^{r-1}\log\left(1-\frac{j+1}{N-j}\right)
    =-\frac{r(r+1)}{2N}+O\left(\frac{r^3}{N^2}\right).
\]
Indeed each fraction is $O(r/N)$ and replacing $N-j$ by $N$ costs $O(r^3/N^2)$ in the sum. This proves the fixed-length expansion and the limit, taking $\epsilon<2/3$ in the latter. For type $3$ the reciprocal relation of type $4$ is irrelevant. Even discarding lists containing $-1$ costs only $r/N$. The other failures are bounded by the exceptional-pair estimate, which tends to zero for $\epsilon<2\eta$.
\end{proof}

\begin{cor}[Rank of the trace rows]\label{cor:rank28}
For any finite set $S\subset\U(\Q)$ of labels of height at most $B$, the rows of Section~\ref{sec:count} satisfy
\[
 \dim_\Q\langle R_t:t\in S\rangle\ge
   |S\cap\mathcal G|\ge |S|-O_\epsilon(B^{4/3+\epsilon}).
\]
For a uniformly chosen set of size $r\le B^{4/3-\eta}$, with fixed $\eta>0$, the rows have rank $r$ with probability tending to one.
\end{cor}
\begin{proof}\label{proof:loc53}
For the sublist $S\cap\mathcal G$, order each pair by height and apply Proposition~\ref{prop:oneend28}. The coordinate of $[P_{3,t}]$ occurs only in the row at $t$, with coefficient $20$. The two types at $-1$ are also nonisogenous. Hence that sublist has full row rank, and Proposition~\ref{prop:thin28} gives the lower estimate. For the probabilistic assertion, discard lists containing $-1$ or an exceptional pair as in Theorem~\ref{thm:dense28}. Every remaining list has the same private type $3$ coordinates, regardless of reciprocal pairs in type $4$.
\end{proof}

\section{Scope and further questions}
The role of each arithmetic assumption is separate.
Hypothesis~\ref{hyp:V} concerns arbitrary pairs over a fixed field.
Hypothesis~\ref{pp:height} concerns a single rational parameter.
The sharper estimate using Hypothesis~\ref{sw:hyp} has the two
sufficient inputs in the \hyperref[sw:bridge]{reduction in
Section~\ref*{sec:selective-witt}}. Its numerical calibration verifies
neither input. Hypothesis~\ref{hotta:input} is used for the
unbounded part of Proposition~\ref{hotta:pair} alone. In particular
the classification of generic homomorphisms in
Proposition~\ref{prop:geom} and its bounded-degree specialization
in Theorem~\ref{thm:one} require none of these assumptions.

We have not executed the enumeration in Theorem~\ref{thm:effective}. The individual count $e=1$ follows instead from Proposition~\ref{pp:single}. The remaining rational question is whether any exceptional pair actually occurs. The result over a fixed
number field concerns all its rational pairs. It gives no assertion
uniform in varying number fields. The one-parameter result allows
a bounded degree over a fixed field.

A distinction matters for integral cycle classes. If a factor occurs
in two positions, an isomorphism between the two surfaces supplies
a mixed graph. Its induced map on first cohomology is an integral
isomorphism. Transport through rational correspondences to the
threefolds can introduce denominators. To explain the size of the
issue, consider the two terms $H^1(P_{4,t})^{\oplus30}$ and
$H^1(P_{4,1/t})^{\oplus30}$ with $t\ne1/t$. For every such rational reciprocal pair their geometric Hom space up to isogeny
has dimension
\[
               30^2\dim_\Q E=1800
\]
on the abelian varieties giving these terms. Indeed the reciprocal
isomorphism identifies the Hom space with a matrix algebra over
$E$. All these homomorphisms descend to $\Q(\mu_5)$ by
Proposition~\ref{prop:desc}. Over a smaller field a separate
fixed-space calculation is required. An argument that treats the two
terms as independent would miss every one of these directions.
The arithmetic separation proved here does not give integral
saturation, an invariant cycle dividing a class by five, or a
divisor supporting a prescribed Hodge substructure.

\section*{Code and reproducibility}
The independent script \texttt{check\_arithmetic30.py} verifies the primitive congruences modulo four in Lemma~\ref{lem:resparity}, the numerical constants in Proposition~\ref{prop:resbound} and the direct height test in Section~\ref{sec:height-parity} by exact rational operations. Its examples for the squarefree parts serve only to check the implementation of the test, whose proof is given after Lemma~\ref{pp:sqclass}.
The computations of the parameter changes and period maps are given above.
The checks of the reciprocal map and of the four rational Schwarzians
can be repeated by substitution, differentiation and clearing
denominators. As a check, substituting $s/(s-1)$ in the type $A$
rows preserves each Schwarzian after multiplying by the square of
the derivative. Substituting $1/s$ interchanges the two type $B$
rows by the same rule. Neither check enters the finiteness proofs.
The reduction in Theorem~\ref{thm:minus} is reproducible using
the explicit field arithmetic and counts in its proof.

\begingroup\raggedright
The two implementations of Proposition~\ref{prop:box} are
\texttt{height\_cpu.cpp} (C++17) and \texttt{height\_gpu.py}
(CuPy 14.2.0, CUDA 12.9, GeForce RTX 3050 Laptop GPU).
The former globally sorts the keys. The latter partitions by
the high four bits before sorting each bucket. Both test equality
of adjacent integers. The SHA-256 digests of the two sorted
little-endian streams coincide, as do the counts and sums modulo
$2^{64}$. The digest is only a reproducibility check.
For Theorem~\ref{thm:onesidemixed} the two independent programs
compare all $80$ survivor counts. The Python version builds
character tables with NumPy and uses CuPy for filtering the
rational parameters in its CUDA implementation.
The files \texttt{cubic\_contacts.cpp} and
\texttt{verify\_selective\_witt.py} respectively check the bounded
search for Proposition~\ref{hotta:pair} and the scalar inequalities
of Corollary~\ref{sw:rows}. Neither verifies an external input.

For Section~\ref{sec:split}, the supplement includes \texttt{padic.py} (using python-flint) and \texttt{recover.py}. The latter
performs the integer enumeration independently of the two modular
runs. The expanded modular checks are \texttt{cyclotomic\_cpu.cpp}
and \texttt{cyclotomic\_gpu.py}. The GPU uses CuPy on a GeForce
RTX 3050. The symbolic identities in the elimination can be
replayed with \texttt{formulas.py}, and \texttt{light\_contacts.py}
checks the finite part of Proposition~\ref{prop:low}.
Full reproduction instructions accompany the source.
\par\endgroup
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.

The arithmetic inputs in Section~\ref{sec:Witt} and
Theorem~\ref{thm:calib28} use the formal companion
\cite{WittLean}, version 0.3.0, with the upstream Project~11
theorems \cite{abcQ}. The companion repository is
\href{https://github.com/sapinedamo/Witt_ABC_Lean}{Witt\_ABC\_Lean}
and the archived software is identified by the DOI
\href{https://doi.org/10.5281/zenodo.25349136}{10.5281/zenodo.25349136}.
For a fixed reference, the public tree and logs were inspected
at commit \texttt{ba546e3ba34264233841281ebe59dda685db7822}.
In the repository, \texttt{Logs/HeightNanoda.txt} records
137731 checked declarations for the closed H16 bound and
\texttt{Logs/AACNanoda.txt} records 135672 for the alternative
height implications. \texttt{Logs/ClosureNanoda.txt} records
136028 for the closed Campana bound used in
Proposition~\ref{hotta:pair}. These logs list only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}
as axioms. The source scripts and replay instructions are in
the cited repository and archive. The published signatures and
logs were checked for scope for this revision. No new execution
of the full Lean proof streams is claimed. The geometric
isogeny argument and the two-row arithmetic transfer in
Hypothesis~\ref{sw:hyp} are outside those certificates.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the arguments, reference
search, writing and exact symbolic checks using SymPy 1.14 on a CPU.
This is a research draft for mathematical review. The truncated
height input is used as stated. Its proof has not been independently
verified here. The effective procedure is a proof of termination,
without an implementation of the global search. The bounded search was run independently on CPU and GPU.

\end{document}